\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs,longtable,tikz}
\usepackage[a4paper,margin=1.15in]{geometry}
\usepackage[section]{placeins}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={Every 60 points contain a convex heptagon},pdfauthor={Mack Grenfell, Wilhelm Klopp, James Robert Brisbourne, Dave Askey, Leo Ubbiali, Josh McStay, Johann Klopp, Lorenz K\"obis, Lukas Koebis}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}

\newcommand{\ES}{\operatorname{ES}}
\newcommand{\key}[1]{\texttt{#1}}
\newcommand{\rev}[1]{\overline{#1}}
\newcommand{\rV}{\rev{V}}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cR}{\mathcal R}
\newcommand{\hash}[1]{{\scriptsize\texttt{#1}}}
\newcommand{\piecesJames}{1{,}229}
\newcommand{\stepsJames}{1{,}797{,}994{,}176}
\newcommand{\piecesDave}{444}
\newcommand{\stepsDave}{1{,}187{,}395{,}632}
\newcommand{\piecesLeo}{176}

\newcommand{\piecesJosh}{65}

\newcommand{\piecesMack}{2{,}630}
\newcommand{\stepsMack}{2{,}416{,}279{,}030}
\newcommand{\runsAll}{6{,}579}
\newcommand{\stepsAll}{5{,}672{,}909{,}102}
\newcommand{\runsBorrowed}{112}
\newcommand{\runsShort}{67}
\newcommand{\cutlargest}{3{,}942}
\newcommand{\cutsmallest}{853}
\newcommand{\cutfixed}{728}

\numberwithin{equation}{section}
\title{Every 60 points contain a convex heptagon}
\author{Mack Grenfell}
\author{Wilhelm Klopp}
\author{James Robert Brisbourne}
\author{Dave Askey}
\author{Leo Ubbiali}
\author{Josh McStay}
\author{Johann Klopp}
\author{Lorenz K\"obis}
\author{Lukas Koebis}
\date{26 December 2026}


\begin{document}
\begin{abstract}
We prove that every $60$ points in the plane, no three on a line, contain the vertices of a convex heptagon, so that $\ES(7)\le60$. The best bound so far was our $63$. The proof has two parts. A signed order is an abstract version of a finite set of points without a convex heptagon, seen from a vertex of its hull. Let $b\ge28$ be an integer such that every signed order without six-cups has at most $b$ points. In the first part we show $\ES(7)\le b+18$. In the second part we show that $b=42$ has this property. The known value $b=44$ gives $\ES(7)\le62$. For the first part we compare three orders of the same set of names with one another. In an order with more than $b+16$ points at least $17$ points are needed to meet all six-cups. After a normalization $10$ points are enough for the six-cups whose labels at both ends are positive, three less than follows from the labels alone. The proof uses the $168$ formulas of our theorem on families of six-cups, $196$ further formulas for the first part and $4{,}682$ formulas for the second part. All of them were refuted with a SAT solver, some of them in several parts that together cover all cases. Lean has checked that the bound $42$ follows if its formulas are unsatisfiable. It has not checked the refutations, and it has not checked the first part as a whole. AI systems found the proof and checked it. No person has checked it, and it has not been peer reviewed.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Let $\ES(n)$ be the least number such that every $\ES(n)$ points in the plane, no three on a line, contain the vertices of a convex $n$-gon. Erd\H{o}s and Szekeres \cite{ES35,ES60} proved that $\ES(n)$ exists and is at least $2^{n-2}+1$, and they conjectured equality. For $n=7$ the conjectured value is $33$. Rey Gonz\'alez \cite{RG} proved $\ES(7)\le69$. We lowered this to $68$ in \cite{G}, to $67$ in \cite{H}, to $66$ in \cite{I}, to $65$ in \cite{J} and to $63$ in \cite{K}. Here we prove $\ES(7)\le60$.

\begin{theorem}\label{main}
Every $60$ points in the plane, no three on a line, contain the vertices of a convex heptagon. So $\ES(7)\le60$.
\end{theorem}

As in \cite{J} and \cite{K} the proof is about \emph{signed orders}. These are finite ordered sets with a sign for each triple that satisfies three rules (Section~\ref{basic}). If $P$ is a set of points in the plane, no three on a line, without a convex heptagon, and $\alpha$ is a vertex of its hull, then the other points of $P$ in clockwise order around $\alpha$ are a signed order. We do not ask that a signed order comes from points. We say that an integer $b$ is a \emph{bound for signed orders without six-cups} if every signed order without a six-cup has at most $b$ points.

\begin{theorem}\label{general}
Let $b\ge28$ be a bound for signed orders without six-cups. Then every signed order has at most $b+16$ points, and $\ES(7)\le b+18$.
\end{theorem}

By Theorem~\ref{ft:main}, $b=42$ is such a bound. This gives Theorem~\ref{main}. By \cite[Proposition~5]{J}, $b=44$ is one. So Theorem~\ref{general} gives $\ES(7)\le62$ without the new formulas of Section~\ref{bound42}. A smaller $b$ would give a smaller bound without any change in the proof, as long as $b\ge28$. We do not claim that a bound smaller than $42$ is known.

\subsection*{What is new}
All six-cups of a signed order can be met by $21$ points. More precisely, for a family of six-cups that uses $N$ of $20$ possible labels, $N+1$ points are enough \cite[Theorem~1]{I}. Suppose that $b+18$ points contain no convex heptagon. Then each projection from a hull vertex has $b+17$ points, and we only know that at least $17$ points are needed to meet all its six-cups. Eight of the twenty labels are \emph{low}, and each of them occurs at no more than one point. The other twelve are \emph{positive}. The labels alone give $13$ points for the six-cups with positive labels, and $13+8=21$. We proceed as follows.
\begin{itemize}
\item We show that, after a suitable normalization, $10$ points meet all six-cups with positive labels. In \cite{K} this number was $11$. So $10+8=18$ points are enough for all six-cups. As at least $17$ are needed, two further savings are a contradiction, and one saving leaves no slack.
\item As in \cite{K} we remove first and last points of a family of six-cups again and again, and we choose them such that a certain rank condition holds. In \cite{K} six points are removed before a formula is used, and here only five. So the formulas have to exclude more. For the hardest cases we choose the six remaining six-cups as the solution of an extremal problem and use the conditions that it gives.
\item Roughly speaking, a point $y$ near the beginning of a view is a \emph{witness} if all pairs before it turn positively into it and some earlier point is positive (Section~\ref{marks}). A witness saves one point in its view. This also holds for a view read backwards, whose witnesses are near the end of the view, but a view cannot have witnesses for both directions. This single notion replaces the discussion of four-cups near the end of a view in \cite{K}. It also shows that the arrangement around the triangle is cyclic.
\item The bound $b=42$ in place of $44$ is new. Its proof is independent of the other parts of the paper.
\end{itemize}

\subsection*{Relation to our earlier papers}
The definitions, the three views, the choice of the system, the moves and the treatment of the last four cases are those of \cite{K}, which proves $\ES(7)\le b+19$ for $b\ge27$. We repeat them here, with the numbers for one point less, so that the paper can be read without \cite{K}. Proposition~\ref{oneside} and its formula are from \cite{J}. We cite \cite{J}, \cite{H} and \cite{I} for facts on signed orders whose proofs use no formula, and \cite{I} for the family theorem. The companion paper \cite{N} treats another question, the largest size of a set of points without a five-cap and without a convex heptagon. It is not used here.

\subsection*{Outline}
Let $n=b+17$. We assume that there is a signed order with $n$ points and derive a contradiction.
\begin{enumerate}
\item Sections~\ref{basic} and~\ref{formulastatements} collect the facts on signed orders and the statements that rest on the formulas $1$ to $107$. They also contain the choice of protected points.
\item From the signed order we construct $n+1$ names, three of them called $A,B,C$, with an orientation of all triples, such that the views $X$, $V$, $T$ from $A$, $C$, $B$ are signed orders with $n$ points (Section~\ref{three}). The order $X$ runs from $B$ to $C$, the order $V$ from $A$ to $B$ and the order $T$ from $C$ to $A$. So two views begin or end at each corner (Figure~\ref{triangle}). We choose the system such that the common beginnings are as long as possible.
\item We change single triples until no move of a certain kind is possible. The common beginnings do not become shorter. In the final system every family of six-cups that needs at least $7$ points lies below the chord of its first and last point, and at most $10$ points meet all six-cups with positive labels (Section~\ref{normal}).
\item The three common beginnings have at least four points, and one of them contains a cup or a cap with four points (Sections~\ref{short} and~\ref{nochain}).
\item A witness saves one point. The count has room for only one such saving, so there are no witnesses at both ends of a view. We find that each of the three corners sends one witness to one of its two views, and that this arrangement is cyclic (Sections~\ref{marks} and~\ref{around}).
\item At each corner the fifth low point $H$ of one view has a restricted position in the next one. There are two types, R and L (Section~\ref{pivot}). Type R is excluded in an auxiliary order in which $H$ is moved (Section~\ref{right}). In type L the point $H$ is the second or the third point of the next view.
\item If all corners have type L, the common beginnings have at least six points, and certain six-cups exist in all three views. Four formulas show that this is impossible (Section~\ref{left}).
\end{enumerate}
Section~\ref{formulas} describes the $197$ formulas and gives the reason for every group of clauses. Section~\ref{bound42} proves the bound $b=42$. It is independent of the Sections~\ref{formulastatements} to~\ref{formulas}. Section~\ref{remarks} lists the places where the count has no slack.

\subsection*{What the result rests on}
The theorems rest on the arguments in this paper and on the following.
\begin{enumerate}
\item[(a)] The family theorem \cite[Theorem~1]{I}, stated here as Theorem~\ref{family}. Its proof uses $168$ unsatisfiable formulas.
\item[(b)] For $b=42$, the bound for signed orders without six-cups of Section~\ref{bound42}. It rests on the unsatisfiability of $4{,}682$ formulas: $4{,}670$ new ones in two families, one for the bound $25$, and eleven from the preprints \cite{RG,U}. Of the new ones, $129$ were refuted in parts that cover all cases (Appendix~\ref{ft:app}). The deduction of the bound from these formulas has been checked in Lean. That the formulas are unsatisfiable is an assumption of the Lean theorem (Section~\ref{ft:lean}). For $b=44$ and the weaker result $62$ one can use \cite[Proposition~5]{J} instead, with $62$ formulas from \cite{RG,U}.
\item[(c)] The formulas of Section~\ref{formulas}, all but formula $4$. That each clause of them is true in the situation in which it is used is proved there.
\item[(d)] The refutations. The solver CaDiCaL \cite{Cad} found them, and other programs replayed its certificates. These programs and the records of the runs have to be trusted, the solver does not. In the first run of the formulas of (b) one replay program was used, and for those of (c) two.
\end{enumerate}
Theorem~\ref{family} and the bound in (b) are applied to orders that no set of points need have. In several places the count has no slack, so an error of $1$ in (a) or (b) would invalidate the proof. If only $b=44$ holds, the same proof gives $62$.

The proof was found by AI systems. No person has checked it, and it has not been peer reviewed. The same holds for \cite{G}, \cite{H}, \cite{I}, \cite{J} and \cite{K}.

\section{Signed orders}\label{basic}

We recall the definitions and facts that we need from \cite[Section~2]{J}. Let $Q$ be a finite ordered set in which every triple $x<y<z$ has a sign $[x,y,z]\in\{+,-\}$. We call the elements of $Q$ points or names. A set of at least two points is a \emph{cup} if all its triples are positive and a \emph{cap} if all its triples are negative. A $k$-cup and a $k$-cap have $k$ points. We write a cup or a cap as a list in increasing order. A \emph{four-chain} is a four-cup or a four-cap.

\begin{definition}
A \emph{signed order} is a finite ordered set with a sign for each triple $x<y<z$ such that
\begin{enumerate}
\item[(S1)] for $i<j<k<l$ the sequence $[i,j,k],[i,j,l],[i,k,l],[j,k,l]$ changes sign at most once,
\item[(S2)] there is no seven-cup, and a cup and a cap with the same two ends have together at most $8$ points, where the ends are counted twice,
\item[(S3)] there is no six-cap.
\end{enumerate}
\end{definition}
Every subset of a signed order is a signed order. The \emph{reversal} $\rev Q$ of $Q$ has the reverse order and the same sign for every triple. It is again a signed order, with the same cups and caps. Every statement below has a mirror statement, which we get by applying it to $\rev Q$. When several orders are in use, we write $i<_Qj$ and $[i,j,k]_Q$.

In the rest of this section $Q$ is a signed order.

\smallskip\noindent\textbf{Four signs.} We call (S1) the \emph{four-sign rule}. If two of the four signs are known and equal, the signs between them are the same. If two are known and different, the signs before the first one are equal to the first one, and those after the second one are equal to the second one. In particular, if $[i,j,k]=[j,k,l]$, all four signs agree. So a set of at least two points is a cup or a cap if and only if its consecutive triples have the corresponding sign. We often \emph{replace a point}: if a cup begins with $s,t,u$, if $s<x<t$ and $[s,x,t]=-$, then $[x,t,u]=+$ and $x$ can replace $s$. The corresponding statements hold at the other end and with the signs exchanged.

\smallskip\noindent\textbf{Starts and ends.} A \emph{start} is the first point of a six-cup of $Q$ and an \emph{end} is the last point of one. Let a six-cup begin with $s,t$ and end with $z,e$. The following is proved in \cite[Section~2]{J}.
\begin{itemize}
\item \emph{Chord property.} If $s<i<e$, then $[s,i,e]=+$. This holds for all points $i$ of $Q$ between $s$ and $e$.
\item \emph{Nonextension.} If $i<s$, then $[i,s,t]=-$. If $j>e$, then $[z,e,j]=-$.
\item No start is the last point of a five-cap, and no end is the first point of a five-cap.
\end{itemize}

\smallskip\noindent\textbf{Ranks.} For $x<y$ let $I(x,y)$ and $D(x,y)$ be the largest numbers of edges in a cup and in a cap whose last edge is $xy$, and let $O(x,y)$ and $W(x,y)$ be the same numbers for cups and caps whose first edge is $xy$. A chain with $k$ points has $k-1$ edges. All four are at least $1$, and
\begin{equation}\label{sums}
I(x,y)+O(x,y)\le6,\qquad D(x,y)+W(x,y)\le5 .
\end{equation}
If $[x,y,z]=+$, then
\begin{equation}\label{grow}
\begin{gathered}
I(y,z)\ge I(x,y)+1,\qquad O(x,y)\ge O(y,z)+1,\\
I(x,z)\ge I(x,y),\qquad O(x,z)\ge O(y,z),\qquad D(x,z)\le D(x,y),\qquad W(x,z)\le W(y,z).
\end{gathered}
\end{equation}
If $[x,y,z]=-$, the same holds with $I,O$ and $D,W$ exchanged.

\smallskip\noindent\textbf{Labels.} Let $h(y)$, the \emph{height} of $y$, be the maximum of $D(x,y)$ over $x<y$, and let $A(y)$ be the maximum of $D(x,y)$ over those $x<y$ with $I(x,y)\ge2$. An empty maximum is $0$. Let $g(y)$ and $B(y)$ be the same numbers in $\rev Q$. The \emph{start label} of $y$ is $L(y)=h(y)A(y)$ and its \emph{end label} is $R(y)=g(y)B(y)$, written as two digits. If $s$ is a start, then $0\le A(s)\le h(s)\le3$, and if $e$ is an end, then $0\le B(e)\le g(e)\le3$. We write $L\le L'$ if both digits of $L$ are at most those of $L'$. \emph{Labels and ranks are always taken in the whole signed order, also when we consider only some of its six-cups.} We use the letters $A$ and $B$ also for two names. The digits always have an argument. In Section~\ref{bound42} we also use ranks inside a subset, and then the subset is written as an index.

\smallskip\noindent\textbf{Low points.} A point $y$ is \emph{low} if $[i,j,y]=-$ for all $i<j<y$. Otherwise it is \emph{positive}. A point is \emph{right-low} or \emph{right-positive} if it is low or positive in $\rev Q$. The following facts are immediate, see \cite[Section~2]{J}.
\begin{itemize}
\item $y$ is low if and only if $A(y)=0$, and positive if and only if $h(y)\ge A(y)\ge1$.
\item If $y$ is low, every cap that ends before $y$ can be extended by $y$. So $h(y)>h(x)$ for all $x<y$, and a cap with $r$ points before $y$ gives $h(y)\ge r$. So there is at most one low point of each height, and the heights of the low points increase from left to right. All heights are at most $4$. A point of height $4$ is not a start.
\item If $Q$ has at least two points, the first two are low, with heights $0$ and $1$.
\item A right-low point is not a start, and a low point is not an end.
\end{itemize}
So each of the start labels $00,10,20,30$ occurs at no more than one point, and the same holds for each of the end labels $00,10,20,30$. We call these eight labels \emph{low} and the other twelve, $11,21,22,31,32,33$ for starts and for ends, \emph{positive}. The point with a low label is its \emph{carrier}.

\begin{lemma}\label{equal}
Let $s<t$ be points of $Q$. If $h(s)\ge h(t)$, then $I(s,t)\ge2$. If $L(s)\ge L(t)$ and $t$ is positive, then $I(s,t)\ge3$. In $\rev Q$ this reads: if $q<p$ and $g(q)\le g(p)$, then $O(q,p)\ge2$, and if $R(q)\le R(p)$ and $q$ is right-positive, then $O(q,p)\ge3$.
\end{lemma}
\begin{lemma}\label{mixed}
\textup{(i)} Let $x<y<w$ with $[x,y,w]=+$ and $I(x,y)\ge3$. Then $O(j,w)\le2$ for every $j$ with $y\le j<w$ and $[x,j,w]=+$.

\noindent\textup{(ii)} Let $x<i,j<w$ with $[x,i,w]=[x,j,w]=+$, $I(x,i)\ge3$ and $O(j,w)\ge3$. Then $j<i$, and $x,j,i,w$ is a cup.
\end{lemma}
These are \cite[Lemmas~2 and~3]{J} and \cite[Lemma~7]{I}. We call Lemma~\ref{mixed}(i) the \emph{mixed chord rule}.

\smallskip\noindent\textbf{Cups and caps.} A set of points of $Q$ without an $a$-cup and without a $b$-cap has at most $\binom{a+b-4}{a-2}$ points, since the proof in \cite{ES35} uses only the four-sign rule. We use the cases $(3,4)$, $(4,4)$, $(4,5)$ and $(5,4)$, and $(7,4)$, with $3$, $6$, $10$ and $21$ points.

\smallskip\noindent\textbf{Slopes.} By \cite[Lemma~9]{I} one can assign different integers $\mu(i,j)$ to the pairs $i<j$ of $Q$ such that for $i<j<k$
\begin{equation}\label{slopes}
\begin{aligned}
\mu(i,j)<\mu(i,k)<\mu(j,k)&\quad\text{if $[i,j,k]=+$,}\\
\mu(i,j)>\mu(i,k)>\mu(j,k)&\quad\text{if $[i,j,k]=-$.}
\end{aligned}
\end{equation}

\smallskip\noindent\textbf{Inner upper points.} Let $M$ be a set of points of $Q$. A point $H\in M$ is an \emph{inner upper point} of $M$ if it is neither the first nor the last point of $M$ and $[i,H,j]=-$ for all $i<H<j$ in $M$. By \cite[Lemma~10(i)]{I}, \emph{if $M$ has at least two points, first point $u$ and last point $v$, and no inner upper point, then $[u,i,v]=+$ for all $i\in M$ with $u<i<v$.} If $H$ is an inner upper point of $M$, then by the chord property a six-cup inside $M$ lies \emph{strictly before} $H$, or \emph{strictly after} $H$, or it ends at $H$, or it starts at $H$.

\smallskip\noindent\textbf{Transversals.} Let $F$ be a family of six-cups of $Q$. A \emph{transversal} of $F$ is a set of points that meets every member of $F$, and $\tau(F)$ is the least size of a transversal. We also call $\tau(F)$ the \emph{cost} of $F$, and the points of a transversal its \emph{hits}. If $M$ is a set of points, the cost of $M$ is the cost of the family of six-cups inside $M$. We write $\tau(Q)$ for the cost of all six-cups of $Q$, and a transversal of $Q$ is one of this family. A point is \emph{live} for $F$ if it lies on a member of $F$. Let $N(F)$ be the number of different start labels at the starts of members of $F$ plus the number of different end labels at their ends. A label \emph{occurs} in $F$, in one of the two roles, if it is counted here. If the points of a set $S$ are \emph{omitted} by a transversal, they are not in it.

\begin{theorem}[{\cite[Theorem~1]{I}}]\label{family}
Every nonempty family $F$ of six-cups of a signed order satisfies $\tau(F)\le N(F)+1$.
\end{theorem}
This holds for all signed orders, also for those that do not come from points \cite[Section~15]{I}.

\begin{lemma}[{\cite[Lemma~14]{J}}]\label{cleanup}
Let $S$ be a transversal of $Q$ that omits at least one point. Let $u$ be the first omitted point, and let $i<r<u$ with $[i,r,u]=+$. Then $S\setminus\{r\}$ is also a transversal of $Q$.
\end{lemma}
If the first omitted point $u$ is positive, there are such $i$ and $r$. We say that we \emph{clean up} when we replace $S$ by $S\setminus\{r\}$. This saves one hit, which lies strictly between the first point of $Q$ and $u$. In particular \emph{the first omitted point of a transversal of $Q$ with $\tau(Q)$ points is low.} By reflection we can clean up at the last omitted point if it is right-positive.

A \emph{private cup} of a hit $r\in S$ is a six-cup, of the family under consideration, that meets $S$ only in $r$. If $S$ has the least possible size, every hit has private cups.

\begin{lemma}\label{twoprivate}
Let $S$ be a transversal of $Q$ with $\tau(Q)$ points, let $u$ be its first omitted point and $r<u$ a positive point. Then all private cups of $r$ start at $r$, their other points are $\ge u$, and no point other than $r$ lies on all of them. In particular two different second points and two different last points occur.
\end{lemma}
\begin{proof}
All points before $u$ are hits. This gives the first two claims. If a point $y\ne r$ lies on all private cups of $r$, then $(S\setminus\{r\})\cup\{y\}$ is a transversal with at most $\tau(Q)$ points. Its first omitted point is $r$, which is positive, and we can clean up, a contradiction.
\end{proof}

\smallskip\noindent\textbf{Heptagons.} Let $\chi$ be an alternating orientation on a finite set of names. So $\chi(x,y,z)\in\{+,-\}$ for distinct names, and $\chi$ changes its sign when two arguments are exchanged. In particular $\chi(x,y,z)=\chi(y,z,x)$.

\begin{lemma}\label{heptagon}
Let a linear order on a finite set $Q$ of names be given such that the signs $[i,j,k]=\chi(i,j,k)$ for $i<j<k$ satisfy \textup{(S1)}. Then $Q$ is a signed order if and only if it has no six-cap and there are no seven distinct names $z_1,\dots,z_7$ in $Q$ such that all $\chi(z_i,z_j,z_k)$ with $i<j<k$ are equal. The same holds for the signs $-\chi(i,j,k)$.
\end{lemma}
\begin{proof}
If there is no six-cap and there are no such seven names, $Q$ is a signed order by \cite[Lemma~11]{J}. The proof given there uses only these two assumptions and (S1). Now let $Q$ be a signed order and suppose that there are such names. The condition does not change if the list $z_1,\dots,z_7$ is rotated, or if it is reversed, which changes all signs. So we may assume that all signs are $+$ and that $z_1=x$ is the first of the seven names in $Q$. Let $z_m=p$ be the last one. We claim $z_1<z_2<\dots<z_m$. Otherwise there are consecutive names $a=z_i$, $c=z_{i+1}$ with $1<i$, $i+1<m$ and $a>c$. From $\chi(x,a,c)=\chi(x,a,p)=\chi(x,c,p)=\chi(a,c,p)=+$ we get
\[
[x,c,a]=-,\quad[x,c,p]=+,\quad[x,a,p]=+,\quad[c,a,p]=- .
\]
These are the four signs of $x<c<a<p$, a contradiction. So $z_1,\dots,z_m$ is a cup. In the list $x,z_7,z_6,\dots,z_{m+1},p$ all orientations are $-$. The same argument with the signs exchanged shows that it is increasing, and so it is a cap. The cup and the cap have the same ends and $m+(9-m)=9$ points in total. For $m=7$ there is a seven-cup, for $m=2$ a seven-cap, and otherwise (S2) is violated. The last claim holds because the condition does not change when $\chi$ is replaced by $-\chi$.
\end{proof}

\smallskip\noindent\textbf{The numbers.} \emph{From now on $b\ge28$ is a fixed integer that is a bound for signed orders without six-cups, and $n=b+17$. So $n\ge45$.} In lists of points like $B,b,p,q$ or $s,b,c,d,p,e$ the letter $b$ is a point. If a signed order with $n$ points has a transversal with $16$ points, the other $b+1$ points form a signed order without six-cups. So
\begin{equation}\label{seventeen}
\tau(Q)\ge17\qquad\text{for every signed order $Q$ with $n$ points.}
\end{equation}

\section{Statements that rest on the formulas}\label{formulastatements}

This section lists the statements for which we use the formulas $1$ to $107$, and it contains one argument by hand, the choice of protected payments. The $197$ formulas are numbered $1$ to $197$. The reductions to the formulas and the reasons for all clauses are in Section~\ref{formulas}. In this section $Q$ is any signed order, and there is no assumption on the number of its points unless it is stated.

\subsection*{Six-cups on one side and on both sides of a point}

\begin{proposition}[formula 14, {\cite[Proposition~7]{J}}]\label{oneside}
Let $H<u<v$ be points of $Q$ with $[H,u,v]=-$, and let $M$ be a set of points before $H$ with $[i,H,u]=-$ for all $i\in M$. Then the cost of $M$ is at most $6$.

The mirror statement: let $u<v<H$ with $[u,v,H]=-$, and let $M$ be a set of points after $H$ with $[v,H,j]=-$ for all $j\in M$. Then the cost of $M$ is at most $6$.
\end{proposition}

\begin{proposition}[formulas 1 to 3]\label{twosides}
Let $H$ be a point of $Q$, let $F$ be a nonempty family of six-cups strictly before $H$, and $G$ a nonempty family of six-cups strictly after $H$. Suppose that $[i,H,j]=-$ whenever $i$ lies on a member of $F$ and $j$ on a member of $G$. Then $\tau(F)+\tau(G)\le6$.
\end{proposition}

\begin{proposition}[formulas 8 to 12]\label{closedside}
Let $Q$ have at least $45$ points. Let $H$ and $F$ be as in Proposition~\textup{\ref{twosides}}, and let $G$ be a family of six-cups that start at $H$ or after $H$. Suppose that some member of $G$ lies strictly after $H$, and that $[i,H,j]=-$ whenever $i$ lies on a member of $F$ and $j>H$ on a member of $G$. Then $\tau(F)+\tau(G)\le6$. The mirror statement also holds.
\end{proposition}

\begin{proposition}[formulas 5 and 6]\label{middle}
Let a six-cup run from $h$ to $v$, and let $f_1<\dots<f_5=v$ be its points after $h$. Let $F$ be a family of six-cups strictly before $h$ and $G$ a family of six-cups strictly after $v$ such that
\begin{enumerate}
\item[(i)] $[i,h,f_j]=-$ for all live points $i$ of $F$ and all $j$,
\item[(ii)] $[h,f_j,z]=+$ for all $j$ and all points $z>f_j$ of $Q$,
\item[(iii)] the end label $00$ does not occur in $G$.
\end{enumerate}
Then $\tau(F)\le5$ or $\tau(G)\le4$.
\end{proposition}

\begin{proposition}[formula 7]\label{obstruction}
Let a six-cup run from $h$ to $v$. Let $u,j$ be points with $h<u\le v$, $u<j$ and $[h,u,j]=-$, and let $F$ be a family of six-cups strictly before $h$ such that $[i,h,y]=-$ for all live points $i$ of $F$, for $y=u$ and for all points $y\neq h$ of the six-cup. Then $\tau(F)\le5$. The mirror statement also holds.
\end{proposition}

\subsection*{Payments}
Let $G$ be a nonempty family of six-cups of $Q$, let $x$ be its first and $y$ its last live point. So $x$ is the first point of every member that contains it, and $y$ is the last point of every member that contains it.

\begin{definition}
We say that $G$ \emph{lies below its chord} if $[x,j,y]=+$ for every point $j$ of $Q$ with $x<j<y$, whether it is live or not. The point $x$ is \emph{removable} in $G$ if no other start $s$ of a member of $G$ has $L(s)\le L(x)$. The point $y$ is \emph{removable} in $G$ if no other last point $e$ of a member of $G$ has $R(e)\le R(y)$.
\end{definition}

If $x$ is removable, then $L(x)$ occurs in $G$ only at $x$. So this label does not occur any more in the family of those members of $G$ that avoid $x$.

\begin{proposition}[formula 13]\label{removable}
Let $G$ be a family of six-cups of $Q$ with $\tau(G)\ge7$ that lies below its chord. Then its first or its last live point is removable in $G$.
\end{proposition}
No assumption is made here on the labels that occur in $G$ or on the number of points of $Q$.

\begin{definition}
Let $J_0$ be a family of six-cups of $Q$. A \emph{run} of length $t$ from $J_0$ is a sequence $J_0,J_1,\dots,J_t$ of families together with points $z_1,\dots,z_t$ such that, for each $i$, the family $J_{i-1}$ is not empty and lies below its chord, $z_i$ is its first or its last live point and removable in $J_{i-1}$, and $J_i$ consists of the members of $J_{i-1}$ that avoid $z_i$. We call $z_i$ a \emph{payment}, on the left if it is the first and on the right if it is the last live point of $J_{i-1}$.
\end{definition}

In a run the payments on the left increase and those on the right decrease. The family $J_i$ consists of the members of $J_0$ that start after the last payment made on the left and end before the last payment made on the right. Each payment removes at least one label, namely its own in its role. Let two payments $z,z'$ be made on the left, $z$ first. As $z$ is removable, $L(z')\le L(z)$ does not hold. More generally, when $z$ is paid, no label $\lambda\le L(z)$ except $L(z)$ itself occurs at a start in the current family.

\subsection*{Protected payments}
Let $G$ be a nonempty family of six-cups of $Q$ that lies below its chord, and suppose that all start labels and all end labels that occur in $G$ are positive. Let $x$ be its first and $y$ its last live point.

\begin{definition}
The point $x$ is \emph{obstructed} if there is a point $j>x$ of $Q$ with $A(j)\le1$ and $I(x,j)\ge2$. The point $y$ is \emph{obstructed} if there is a point $j<y$ of $Q$ with $B(j)\le1$ and $O(j,y)\ge2$. We call $x$ or $y$ \emph{protected} in $G$ if it is removable in $G$ and not obstructed. A run is \emph{protected} if each payment is protected in the family from which it is paid.
\end{definition}
The points $j$ need not be live, and they need not lie between $x$ and $y$. So if $x$ is protected, then
\begin{equation}\label{protect}
I(x,j)=1\qquad\text{for all points $j>x$ of $Q$ with $A(j)\le1$.}
\end{equation}

\begin{lemma}\label{obstructed}
Let $G$, $x$ and $y$ be as above.
\begin{enumerate}
\item[(i)] Let $x$ be obstructed. Then there is a point $w$ with $x<w\le y$ and $I(x,w)\ge3$ such that $[i,i',w]=+$ for all $i<i'$ with $x\le i'<w$, and such that all last points of members of $G$ are $\ge w$. Moreover $y$ is removable in $G$.
\item[(ii)] Let $\tau(G)\ge7$. Then $x$ and $y$ are not both obstructed.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $j>x$ with $A(j)\le1$ and $I(x,j)\ge2$. Let $w$ be the first point with $x<w<j$ and $I(w,j)=1$, or $w=j$ if there is none. Let $x\le i'<w$. Then $I(i',j)\ge2$, so $D(i',j)\le A(j)\le 1$, and $[i,i',j]=+$ for all $i<i'$. If $w<j$, then $[i',w,j]=-$ because $I(w,j)=1$, and the four signs of $i<i'<w<j$ give $[i,i',w]=+$. This is the claim on the signs. As $x$ is positive, a positive triple ends at $x$, and with $[i,x,w]=+$ we get $I(x,w)\ge3$. Let $e$ be the last point of a member of $G$ and $z$ the point before it. Then $e>x$. If $e<w$, then $[z,e,w]=+$, against nonextension. So $e\ge w$, and in particular $w\le y$. Let $e\ne y$ be the last point of a member. Then $x<w\le e<y$, and $[x,w,y]=[x,e,y]=+$ since $G$ lies below its chord. By the mixed chord rule $O(e,y)\le2$. As $e$ is right-positive, Lemma~\ref{equal} shows that $R(e)\le R(y)$ does not hold. So $y$ is removable.

(ii) Suppose that both are obstructed. Let $w$ be as in (i), and let $z$ be the point that we get from the mirror statement. So $x\le z<y$, $O(z,y)\ge3$, all starts of members of $G$ are $\le z$, and $[z,v,v']=+$ for all $v<v'$ with $z<v\le y$. The starts of the members are a transversal of $G$, and so are their last points. So there are at least seven starts and at least seven last points. Hence $x<z$ and $w<y$. By the chord $[x,w,y]=[x,z,y]=+$, and Lemma~\ref{mixed}(ii) gives $z<w$.

Let $s$ be a start of a member and $t$ the last point of a member, possibly of another one. Then $x\le s\le z<w\le t\le y$. We claim that
\begin{equation}\label{through}
[i,s,t]=+\ \text{ for all $i<s$,}\qquad [s,t,v]=+\ \text{ for all $v>t$.}
\end{equation}
By (i) $[i,s,w]=+$, and $[s,z,w]=+$ if $s<z$. By the mirror statement $[z,t,v]=+$, and $[z,w,t]=+$ if $w<t$. So the points $s,z,w,t$, without repetitions, are a cup, since its consecutive triples are positive. If $w=t$, the first claim is clear. If $w<t$, then $[i,s,w]=[s,w,t]=+$, and all four signs of $i<s<w<t$ are positive. The second claim is the mirror statement.

Now let $s$ be a start of a member and suppose that a four-cup ends at $s$. Take the last point $t$ of any member. It is right-positive, so a three-cup begins at $t$. By \eqref{through} the four-cup, $t$ and the other two points of the three-cup form a seven-cup, since consecutive triples are positive. This is a contradiction. So $I(i,s)\le2$ for all $i<s$. If two starts $s<s'$ of members have the same label, then $I(s,s')\ge3$ by Lemma~\ref{equal}, a contradiction. So there are at most six starts, because there are six positive labels. But there are at least seven.
\end{proof}

\begin{proposition}\label{protected}
Let $G$ be a family of six-cups of $Q$ with $\tau(G)\ge7$ that lies below its chord and in which only positive labels occur. Then its first or its last live point is protected in $G$. If one of these two points is obstructed, the other one is protected.
\end{proposition}
\begin{proof}
If one of them is obstructed, the other one is removable by Lemma~\ref{obstructed}(i) and its mirror statement, and it is not obstructed by~(ii). If none is obstructed, one of them is removable by Proposition~\ref{removable}.
\end{proof}
Here $G$ may be any family. It need not contain all six-cups of an interval, and $Q$ need not be a view of a normal system. We shall use this in Section~\ref{right}.

\begin{proposition}[formulas 15 to 107]\label{fivepayments}
Let $J_0$ be a family of six-cups of $Q$ in which only positive labels occur. There is no protected run $J_0,\dots,J_5$ with the following properties.
\begin{enumerate}
\item[(i)] $\tau(J_5)\ge6$.
\item[(ii)] If there are payments on the left and on the right, then every six-cup of $Q$ with positive start and end labels all of whose points are payments or live points of $J_5$ is a member of $J_0$.
\end{enumerate}
\end{proposition}
There is one more statement of this kind, Proposition~\ref{fourmoved}, for the formulas $112$ to $197$. It is about a special order and is stated in Section~\ref{right}. The formulas $108$ to $111$ are about three orders and are used in Section~\ref{left}.

\section{Three views}\label{three}

\subsection*{A positive chord}

We need the change of an order that moves one point past its neighbour.

\begin{lemma}[{\cite[Lemma~18]{J}}]\label{swap}
Let a linear order with signs satisfy \textup{(S1)}. Let $j,k$ be consecutive, $j<k$, let $c\in\{+,-\}$, and suppose that $[i,j,k]=c$ for all $i<j$ and $[j,k,z]=-c$ for all $z>k$. Exchange $j$ and $k$ in the order, and reverse the signs of all triples that contain both. The new order satisfies \textup{(S1)}.
\end{lemma}
If the signs come from an alternating orientation $\chi$, then after the exchange they are again given by $\chi$ for the new order. We say that \emph{the triples keep their orientations}.

\begin{lemma}\label{chordorder}
If there is a signed order with $n$ points, there is one with $n$ points, first point $u$ and last point $v$, such that $[u,i,v]=+$ for all points $i$ with $u<i<v$.
\end{lemma}
\begin{proof}
Let $Q$ be a signed order with $n$ points. If $Q$ has no inner upper point, we are done by \cite[Lemma~10(i)]{I}. Let $H$ be an inner upper point of $Q$. Paying $H$ and using Proposition~\ref{twosides}, we see that there are no six-cups strictly on both sides of $H$, since otherwise $\tau(Q)\le7$. There are some on one side, since otherwise $\tau(Q)\le1$. By reflection let them lie strictly before $H$. Their cost is at least $16$. If $[H,u',v']=-$ for some $H<u'<v'$, the cost of the points before $H$ is at most $6$ by Proposition~\ref{oneside}. So
\begin{equation}\label{fromh}
[H,u',v']=+\qquad\text{for all }H<u'<v' .
\end{equation}
Let $\chi$ be the alternating orientation with $\chi(i,j,k)=[i,j,k]$ for $i<j<k$ in $Q$. We move $H$ to the end of the order, past one point $t$ at a time, and the triples keep their orientations. Consider the step from $H,t$ to $t,H$. For every earlier point $i$ we have $[i,H,t]=-$: if $i<H$ in $Q$, because $H$ is an inner upper point, and otherwise $i$ has been passed, and $[H,i,t]=+$ was reversed. For every later point $z$ we have $[H,t,z]=+$ by \eqref{fromh}. So Lemma~\ref{swap} applies with $c=-$, and (S1) holds after each step. Suppose that a new six-cap appears in this step. It contains $t$ and $H$, which are consecutive now. After the step $[i,t,H]=+$ for all earlier $i$, so $t$ and $H$ are its first two points, and its last five points are a five-cap that begins with $H$. But all $[H,u',v']$ with later $u'<v'$ are positive. So there is no six-cap. The orientation has not changed, and by Lemma~\ref{heptagon} we have a signed order after each step.

In the final order $H$ is the last point. We claim that it has fewer inner upper points than $Q$. The point $H$ is not one any more. Let $o$ be the first point of $Q$, which is also the first point of the new order. If $H$ has passed $t$, then $[o,t,H]=+$ in the new order, so $t$ is not an inner upper point. Finally let $d<H$ in $Q$ be an inner upper point of the new order. For $i<d<j$ the order of the three points and the sign are the same in both orders. So $d$ is an inner upper point of $Q$. We repeat the procedure until there is no inner upper point.
\end{proof}

\subsection*{Systems}

\begin{definition}
An \emph{admissible system} is a set of $n+1$ names, three of which are called $A,B,C$, with an alternating orientation $\chi$ such that the following holds.
\begin{enumerate}
\item[(A1)] For each $D\in\{A,B,C\}$ the relation ``$i$ comes before $j$ if and only if $\chi(D,i,j)=-$'' is a linear order on the $n$ names other than $D$. The order for $D=A$ is called $X$. Its first name is $B$ and its last name is $C$. The order for $D=C$ is called $V$. It runs from $A$ to $B$. The order for $D=B$ is called $T$. It runs from $C$ to $A$.
\item[(A2)] Each of $X,V,T$, with the sign $[i,j,k]=\chi(i,j,k)$ for $i<j<k$ in this order, satisfies \textup{(S1)}.
\item[(A3)] There are no seven distinct names $z_1,\dots,z_7$ such that all $\chi(z_i,z_j,z_k)$ with $i<j<k$ are equal.
\end{enumerate}
\end{definition}
This is the definition of \cite[Section~4]{J}, with $n+1$ in place of $65$. We call $X$, $V$ and $T$ the \emph{views}, $A,B,C$ the \emph{corners}, and the other names \emph{interior}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.92,>=stealth,line width=.5pt,every node/.style={font=\small}]
\coordinate (A) at (0,4.6);\coordinate (B) at (-3.3,0);\coordinate (C) at (3.3,0);
\begin{scope}
\draw[->] (-2.75,-.12)--node[below=2pt]{$X$, seen from $A$}(2.75,-.12);
\draw[->] (2.98,.62)--node[right=4pt,align=left]{$T$, seen from $B$}(.42,4.18);
\draw[->] (-.42,4.18)--node[left=4pt,align=right]{$V$, seen from $C$}(-2.98,.62);
\end{scope}
\fill (A) circle(1.6pt) node[above=2pt]{$A$};
\fill (B) circle(1.6pt) node[below left=1pt]{$B$};
\fill (C) circle(1.6pt) node[below right=1pt]{$C$};
\begin{scope}[line width=3.2pt,black!28,line cap=round]
\draw (-2.62,.12)--(-1.55,.12);\draw (-2.80,.36)--(-2.16,1.25);
\draw (2.62,.12)--(1.55,.12);\draw (2.80,.36)--(2.16,1.25);
\draw (-.34,3.86)--(-.98,2.97);\draw (.34,3.86)--(.98,2.97);
\end{scope}
\node at (-1.35,.72) {$D_B$};\node at (1.35,.72) {$D_C$};\node at (0,2.95) {$D_A$};
\end{tikzpicture}
\caption{The three views. The two orders that begin at a corner agree on the opening there (grey).}\label{triangle}
\end{figure}

\begin{lemma}\label{views}
In an admissible system $X$, $V$ and $T$ are signed orders with $n$ points. So $\tau(X),\tau(V),\tau(T)\ge17$.
\end{lemma}
\begin{proof}
If $z_1,\dots,z_6$ is a six-cap of $X$, all triples of $A,z_1,\dots,z_6$ are negative, against (A3). So there is no six-cap in $X$, and in the same way none in $V$ and $T$. Now use Lemma~\ref{heptagon} and \eqref{seventeen}.
\end{proof}

\begin{lemma}\label{pole}
Let $\chi$ be an alternating orientation on a finite set $E$. For $D\in E$ let $R_D$ be the relation $\chi(D,i,j)=-$ on $E\setminus\{D\}$. Let $A,D\in E$ be distinct and suppose that $R_A$ and $R_D$ are linear orders. If the signs $\chi(i,j,k)$, $i<j<k$, satisfy \textup{(S1)} in the order $R_A$, they do so in the order $R_D$.
\end{lemma}
\begin{proof}
For five distinct names $a;c_1,c_2,c_3,c_4$ consider the condition
\begin{equation}\label{gp}
\begin{gathered}
\chi(a,c_1,c_2)\chi(a,c_3,c_4),\quad-\chi(a,c_1,c_3)\chi(a,c_2,c_4),\quad\chi(a,c_1,c_4)\chi(a,c_2,c_3)\\
\text{are not all equal.}
\end{gathered}
\end{equation}
If two neighbouring names $c_i,c_{i+1}$ are exchanged, the three products are permuted and all change their sign. So \eqref{gp} does not depend on the order of the $c_i$. If we replace $\chi(a,c_i,\cdot)$ by its negative for one $i$, each product changes its sign, since it contains $c_i$ once. So \eqref{gp} is not affected by this either.

Let $p<q<r<s$ be four names in the order $R_D$, where $D$ is any name for which $R_D$ is a linear order. \emph{The four-sign rule for $p,q,r,s$ is equivalent to \eqref{gp} for all five choices of $a$ in $\{D,p,q,r,s\}$, with the other four names as $c_i$.} For $a=D$ the products are $+,-,+$, and there is no condition. For $a=p$ and $(c_i)=(D,q,r,s)$ we have $\chi(p,D,\cdot)=+$, and the products are $[p,r,s],-[p,q,s],[p,q,r]$. For $a=q$ and $(D,p,r,s)$ we have $\chi(q,D,p)=-$ and $\chi(q,D,r)=\chi(q,D,s)=+$, and the products are $-[q,r,s],[p,q,s],-[p,q,r]$. For $a=r$ and $(D,p,q,s)$ we have $\chi(r,D,p)=\chi(r,D,q)=-$ and $\chi(r,D,s)=+$, and the products are $[q,r,s],-[p,r,s],[p,q,r]$. For $a=s$ and $(D,p,q,r)$ we have $\chi(s,D,\cdot)=-$, and the products are $-[q,r,s],[p,r,s],-[p,q,s]$. So in each of the four cases the condition says that three of the four signs, in their order in (S1), are not alternating. A sequence of four signs changes at most once if and only if no three of its terms alternate.

Now let $R_A$ satisfy (S1). We claim that \eqref{gp} holds for all five distinct names $a;c_1,\dots,c_4$. If $A$ is one of them, this is what we have just shown, with $D=A$. Otherwise the condition holds for $a$ and $A,c_i,c_j,c_k$ for all $i<j<k$. Replace $\chi(a,c_i,\cdot)$ by its negative for some of the $c_i$, such that $\chi(a,A,c_i)=+$ for all $i$. Then \eqref{gp} for $A,c_i,c_j,c_k$ says that $\chi(a,c_j,c_k),-\chi(a,c_i,c_k),\chi(a,c_i,c_j)$ are not all equal, that is, the relation $\chi(a,\cdot,\cdot)=+$ has no directed triangle on $c_i,c_j,c_k$. So it is a linear order on the four names, and we may number them such that $\chi(a,c_i,c_j)=+$ for $i<j$. Then the products in \eqref{gp} are $+,-,+$. This proves the claim, and with it (S1) in the order $R_D$.
\end{proof}

\begin{proposition}\label{exists}
If there is a signed order with $n$ points, there is an admissible system.
\end{proposition}
\begin{proof}
Take the order $X$ in Lemma~\ref{chordorder}, call its first point $B$ and its last point $C$, and let $\chi$ be the orientation given by its signs. Add a name $A$ with $\chi(A,i,j)=-$ for $i<j$ in $X$. We check the three conditions.

(A1) For $D=A$ this is clear. Let $D=C$. For interior $i<j$ in $X$, $i$ comes before $j$ if and only if $[i,j,C]=-$. For $i<j<k$ the signs $[i,j,C],[i,k,C],[j,k,C]$ are the last three of four signs, so they do not alternate, and the relation has no directed triangle. We have $\chi(C,A,i)=\chi(A,i,C)=-$, so $A$ comes before all other names, and $\chi(C,i,B)=-[B,i,C]=-$, so all interior names come before $B$. Also $\chi(C,A,B)=\chi(A,B,C)=-$. So we have a linear order from $A$ to $B$. Let $D=B$. For interior $i<j$ in $X$, $i$ comes before $j$ if and only if $[B,i,j]=-$, and there is no directed triangle for the same reason. Here $\chi(B,C,i)=-[B,i,C]=-$ and $\chi(B,i,A)=\chi(A,B,i)=-$, $\chi(B,C,A)=\chi(A,B,C)=-$. So the order runs from $C$ to $A$.

(A2) follows from Lemma~\ref{pole}.

(A3) Suppose that there are seven such names. If $A$ is not one of them, this contradicts Lemma~\ref{heptagon} for $X$. Otherwise we reverse the list if necessary, so that all orientations are $-$, and then rotate it so that it begins with $A$. Then the other six names are in the order of $X$ and form a six-cap, a contradiction.
\end{proof}

\begin{proof}[Reduction of Theorem~\textup{\ref{general}}]
We shall show that there is no admissible system. Then by Proposition~\ref{exists} there is no signed order with $n=b+17$ points. As subsets of signed orders are signed orders, every signed order has at most $b+16$ points. Let $P$ be a set of $b+18$ points in the plane, no three on a line, without a convex heptagon, and let $\alpha$ be a vertex of its hull. Then $P\setminus\{\alpha\}$ in clockwise order around $\alpha$, with the orientations of its triples as signs, is a signed order with $b+17$ points \cite[Section~2]{H}, a contradiction. So $\ES(7)\le b+18$.
\end{proof}
From here to the end of Section~\ref{left} we work in admissible systems. Points in the plane are not used any more.

\subsection*{Reading one view in another}
By (A1) we have for interior names $i<_Xj$
\begin{equation}\label{readx}
[i,j,C]_X=-\iff i<_Vj,\qquad [B,i,j]_X=-\iff i<_Tj,\qquad [B,i,C]_X=+ .
\end{equation}
In the same way, for interior names $i<_Vj$ and $i<_Tj$, respectively,
\begin{align}
[i,j,B]_V=-&\iff i<_Tj,& [A,i,j]_V=-&\iff i<_Xj,& [A,i,B]_V&=+ ,\label{readv}\\
[i,j,A]_T=-&\iff i<_Xj,& [C,i,j]_T=-&\iff i<_Vj,& [C,i,A]_T&=+ .\label{readt}
\end{align}
If three names occur in the same order in two views, their signs agree. If they occur in the opposite order, the signs are opposite. At the corner $B$ the view $X$ begins and the view $V$ ends. So $X$ and $\rV$ both begin with $B$, and
\begin{equation}\label{opposite}
[x,y,z]_{\rV}=-[x,y,z]_X\qquad\text{if $x<y<z$ in $X$ and in $\rV$.}
\end{equation}
In the same way $V$ and $\rev T$ begin with $A$, and $T$ and $\rev X$ begin with $C$. In $\rV$ we have for interior $i<_{\rV}j$
\begin{equation}\label{readrv}
[i,j,A]_{\rV}=+\iff i<_Xj,\qquad [B,i,j]_{\rV}=+\iff i<_Tj,\qquad [B,i,A]_{\rV}=+ .
\end{equation}
Indeed $[i,j,A]_{\rV}=[A,j,i]_V$ and $[B,i,j]_{\rV}=[j,i,B]_V$, and we use \eqref{readv}.

\subsection*{Symmetries}
The renaming $A\to C\to B\to A$ takes $X\to V\to T\to X$. We call it \emph{rotation}. Every statement on $X$ and the corner $B$ also holds for $V$ and $A$, and for $T$ and $C$. Next, replace $\chi$ by $-\chi$ and exchange the names of two corners. Then all three orders are reversed, and we get an admissible system again. If we exchange $B$ and $C$, its views are $\rev X,\rev T,\rV$ in the places of $X,V,T$. If we exchange $A$ and $C$, they are $\rV,\rev X,\rev T$ in the places of $X,V,T$. The signs of sorted triples do not change. We call this \emph{reflection}. So a \emph{direction}, that is, one of the six orders $X,\rev X,V,\rV,T,\rev T$, can be taken to any other direction by these symmetries, and the order that begins at the same corner goes to the order that begins at the same corner.

\subsection*{Openings}
\begin{definition}
The \emph{opening} $D_B$ at $B$ is the longest common beginning of $X$ and $\rV$. That is, it is the largest set that consists of the first $|D_B|$ points of $X$ and of the first $|D_B|$ points of $\rV$, in the same order. The openings $D_A$, for $V$ and $\rev T$, and $D_C$, for $T$ and $\rev X$, are defined by rotation. We write $m_A,m_B,m_C$ for their sizes.
\end{definition}
The opening $D_B$ contains $B$. By \eqref{opposite} a cup of $X$ in $D_B$ is a cap of $\rV$ and conversely. So
\begin{equation}\label{nosix}
\text{no six-cup of $X$ or of $\rV$ lies inside $D_B$.}
\end{equation}
If $i\in D_B$ and $j\notin D_B$, then $i$ comes before $j$ in $X$ if $j$ belongs to $X$, and in $\rV$ if $j$ belongs to $\rV$. So for interior names $i\in D_B$ and $j\notin D_B$, which belong to both orders, we have $j<_Vi$ and
\begin{equation}\label{inside}
[i,j,C]_X=+ .
\end{equation}

\subsection*{Mutations}
\begin{lemma}[{\cite[Lemma~46]{J}}]\label{mutation}
Let $h<_Xr$ be interior names that are consecutive in $X$, with
\[
[i,h,r]_X=-\ \text{ for all }i<h,\qquad [h,r,j]_X=+\ \text{ for all }j>r .
\]
Suppose that $h$ is not the first point of a five-cap in $X$. Reverse the sign of $\chi$ on the triple $\{A,h,r\}$ and change nothing else. The result is an admissible system. In $X$ the names $h$ and $r$ are exchanged. The orders $V$ and $T$ do not change.

The mirror statement: if $[i,h,r]_X=+$ for all $i<h$, $[h,r,j]_X=-$ for all $j>r$, and $r$ is not the last point of a five-cap in $X$, the same holds. The rotated statements hold for $V$ with the triple $\{C,h,r\}$ and for $T$ with $\{B,h,r\}$.
\end{lemma}
The proof in \cite{J} is for systems with $65$ names, but the number of names is not used. We call such a change a \emph{mutation}. Orientations of triples of interior names never change under mutations. After a mutation all three views are signed orders with $n$ points, so \eqref{seventeen} and Theorem~\ref{family} hold in them, with ranks and labels taken in the new orders. That the cost of the new view is again at least $17$ does not follow from the old system. It follows from \eqref{seventeen} for the new one. This is the reason why we need the bound $b$ for signed orders.

\subsection*{The choice of a system}
Suppose that there is an admissible system. There are finitely many on $n+1$ given names. A \emph{best} system is one for which the pair
\begin{equation}\label{best}
\bigl(\min(m_A,7)+\min(m_B,7)+\min(m_C,7),\ m_A+m_B+m_C\bigr)
\end{equation}
is as large as possible in the lexicographic order. Rotations and reflections of best systems are best.

\section{Normal systems}\label{normal}

\subsection*{Moves}
In an admissible system we allow the following \emph{moves} in each of the views $X,V,T$. We describe them for $X$.

\begin{definition}
\emph{Forward move.} Let $h<r$ be consecutive interior names of $X$, let a six-cup of $X$ run from $h$ to $v$, and let $F$ be a family of six-cups of $X$ strictly before $h$ with $\tau(F)\ge6$ such that
\begin{enumerate}
\item[(F1)] $[i,h,j]=-$ for all live points $i$ of $F$ and all $j$ with $h<j\le v$,
\item[(F2)] $[h,u,j]=+$ for all $u,j$ with $h<u\le v$ and $j>u$.
\end{enumerate}
Exchange $h$ and $r$ as in Lemma~\ref{mutation}. A \emph{backward move} is the mirror image. There a six-cup runs from $v$ to $r$, the family $F$ lies strictly after $r$, and $[j,r,i]=-$ for $v\le j<r$ and live points $i$ of $F$, and $[j,u,r]=+$ for $v\le u<r$ and $j<u$.
\end{definition}

\begin{lemma}\label{legal}
A move is a mutation. The openings do not become smaller.
\end{lemma}
\begin{proof}
By reflection we consider a forward move in $X$. As five points of the six-cup follow $h$, we have $r\le v$, and (F2) gives $[h,r,j]=+$ for $j>r$. Let $i<h$ and let $t$ be the second point of the six-cup. By nonextension $[i,h,t]=-$. If $t\ne r$, then $[h,r,t]=+$, and the four signs of $i<h<r<t$ give $[i,h,r]=-$. Suppose that a five-cap begins with $h,t_1,t_2$. By (F2) $t_1>v$ and $[h,v,t_1]=[h,v,t_2]=+$. As $[h,t_1,t_2]=-$, the four signs of $h<v<t_1<t_2$ give $[v,t_1,t_2]=-$. So $v$ is the first point of a five-cap, but it is an end, a contradiction. So the assumptions of Lemma~\ref{mutation} hold.

The orders $V$ and $T$ do not change, so $D_A$ does not change. If $h\in D_B$, then all members of $F$ lie inside $D_B$, against \eqref{nosix}. So $h,r\notin D_B$, and the first $m_B$ points of $X$ stay the same. Suppose that $r\in D_C$ or $h\in D_C$. As $D_C$ consists of the last points of $X$, $r\in D_C$ in both cases. In $\rev X$ the point $h$ comes after $r$. As $D_C$ is a common beginning of $\rev X$ and $T$ and contains $r$, $h$ comes after $r$ in $T$ too, whether or not $h\in D_C$. But $[B,h,r]=-$ gives $h<_Tr$, a contradiction. So $D_B$ and $D_C$ are still common beginnings.
\end{proof}

\begin{proposition}\label{terminates}
There is no infinite sequence of moves.
\end{proposition}
\begin{proof}
Otherwise there is a sequence of moves that begins and ends with the same system. We consider it as a cycle. By rotation let $X$ change in it. Let $k$ be the largest number such that the points at the places $k$ and $k+1$ of $X$ are exchanged at some time. The points at the places after $k+1$ never change. At a forward move at the places $k,k+1$ at least four points follow $r$, and at a backward move a family of six-cups lies strictly after $r$. So there is an interior name $z$ among the points at the places after $k+1$.

For interior names $i,j$ that are before $z$ in $X$ write $i\prec j$ if $\chi(i,j,z)=+$. By the four signs this relation has no directed triangle, so it is a linear order, and it is the same at all times. When a forward move exchanges $h$ and $r$ at the places $k,k+1$, then $[h,r,z]=+$ and $h\prec r$, so the point at the place $k+1$ is replaced by a smaller one. At a backward move $[h,r,z]=-$, and it is replaced by a larger one. No other move changes the point at this place. So both kinds of moves occur at the places $k$ and $k+1$.

Take a backward move there, let $G$ be its family, and let $G'$ be the family of those members of $G$ that do not contain $C$. As $\tau(G)\ge6$, $\tau(G')\ge5$. The members of $G'$ consist of interior names at places after $k+1$. So they are six-cups of $X$ at all times.

Now take a forward move at the places $k,k+1$, with $h,r,v,F$ as in the definition. We consider the system before this move. Let $f_1<\dots<f_5=v$ be the points of the six-cup after $h$. Let $s,t$ be the first two points of a member of $G'$. Then $s>r>h$. If $s\le v$, then $[h,s,t]=+$ by (F2), and $h$ can be put in front of this member, which gives a seven-cup. So $G'$ lies strictly after $v$. The end label $00$ does not occur in $G'$, because its carrier is $C$. By (F1) and (F2) the assumptions (i) to (iii) of Proposition~\ref{middle} hold for $F$ and $G'$. But $\tau(F)\ge6$ and $\tau(G')\ge5$, a contradiction.
\end{proof}

\begin{definition}
A \emph{normal} system is a best admissible system in which no move is possible.
\end{definition}
If there is an admissible system, there is a best one. By Lemma~\ref{legal} it stays best under moves, and by Proposition~\ref{terminates} we arrive at a normal one. Rotations and reflections of normal systems are normal.

\begin{proposition}\label{chordseven}
Let $Q$ be a view of a normal system or the reversal of a view, and let $G$ be a family of six-cups of $Q$ with $\tau(G)\ge7$. Then $G$ lies below its chord, and its first or its last live point is removable in $G$.
\end{proposition}
\begin{proof}
The second claim follows from the first one by Proposition~\ref{removable}. Let $x$ be the first and $y$ the last live point of $G$, and let $M=\{j:x\le j\le y\}$. If $G$ does not lie below its chord, $M$ has an inner upper point $h$. No member of $G$ has points strictly on both sides of $h$. So every member that contains $h$ begins or ends there. As $\{h\}$ meets all members that contain $h$ and $\tau(G)\ge7$, some members lie strictly before $h$ or strictly after $h$.

\emph{There are members strictly on both sides.} Let $G_1$ be the family of members strictly before $h$ or ending at $h$, and $G_2$ the family of members strictly after $h$ or starting at $h$. Let $l$ and $r$ be the costs of the members strictly before and strictly after $h$. Then $l+r+1\ge7$. By Proposition~\ref{twosides} $l+r=6$. As $\tau(G_1)+\tau(G_2)\ge7$, one of the two families costs more than its strict part. By reflection let $\tau(G_2)>r$. Then the members strictly before $h$ and the family $G_2$ contradict Proposition~\ref{closedside}, because $n\ge45$.

\emph{There are members strictly before $h$ and none strictly after $h$.} The members strictly before $h$ form a family $F$ with $\tau(F)\ge6$. Since $y>h$ is live, some member runs from $h$ to $v=y$. For all live points $i$ of $F$ and $h<j\le v$ we have $[i,h,j]=-$. Suppose that $[h,u,j]=-$ for some $h<u\le v$ and $j>u$. This contradicts Proposition~\ref{obstruction}. So (F1) and (F2) hold. The point $h$ is interior, since $x<h$ and since it starts a six-cup, and so is the next point. So a forward move in $Q$ is possible. If $Q$ is the reversal of a view, this is a backward move in the view. In both cases we have a contradiction. The remaining case is the reflection of this one.
\end{proof}

\subsection*{Ten points for the positive labels}
\begin{definition}
Let $\cJ_Q$ be the family of all six-cups of $Q$ whose start label and whose end label are positive.
\end{definition}
The six-cups in $\cJ_Q$ may contain low points in their interior. We have $\cJ_{\rev Q}=\cJ_Q$.

\begin{proposition}\label{ten}
Let $Q$ be a view of a normal system or the reversal of a view, and let $J_0=\cJ_Q,J_1,\dots,J_t$ be a protected run with $0\le t\le5$. Then $\tau(J_t)\le10-t$. In particular $\tau(\cJ_Q)\le10$.
\end{proposition}
\begin{proof}
Suppose $\tau(J_t)\ge11-t$. If $t<5$, the cost is at least $7$. Then by Propositions~\ref{chordseven} and~\ref{protected} there is another protected payment, and the cost decreases by at most $1$. So we can continue the run up to $J_5$, because the cost before the payment number $i$ with $t<i\le5$ is at least $11-(i-1)\ge7$. We get $\tau(J_5)\ge6$. The family $\cJ_Q$ contains all six-cups of $Q$ with positive labels, so (ii) in Proposition~\ref{fivepayments} holds. This is a contradiction.
\end{proof}
There is no slack here: before the fifth payment the cost may be exactly $7$. Theorem~\ref{family} alone gives $13-t$. The proposition holds for every protected run. It is not necessary that the payments are chosen in a special way.

\subsection*{Low points and the count}
Let $Z_Q$ be the set of all points of $Q$ that are low with height at most $3$ or right-low with $g\le3$. So $|Z_Q|\le8$ and $Z_{\rev Q}=Z_Q$. \emph{These points belong to $Z_Q$ whether or not a six-cup starts or ends there.} If $S'$ is a transversal of $\cJ_Q$, then $S'\cup Z_Q$ is a transversal of $Q$, because every six-cup that is not in $\cJ_Q$ starts or ends at a point of $Z_Q$. It is enough to take those points of $Z_Q$ whose low label occurs at a start or at an end of $Q$.

We say that $Q$ is \emph{full} if it has low points of heights $0,1,2$ and $3$. If $|Z_Q|=8$, then $Q$ and $\rev Q$ are full. If $|Z_Q|\ge7$, then $Q$ or $\rev Q$ is full.

\begin{lemma}\label{sevenlow}
Let $Q$ be a view of a normal system or the reversal of a view.
\begin{enumerate}
\item[(i)] At least seven of the eight low labels occur in $Q$, at seven different points. In particular $|Z_Q|\ge7$, and at least three low start labels and three low end labels occur.
\item[(ii)] None of the first eleven points of $Q$ is right-low with $g\le3$.
\item[(iii)] $\tau(\cJ_Q)\ge9$. If $|Z_Q|=7$ or if only seven low labels occur, then $\tau(\cJ_Q)=10$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) and (iii) follow from $17\le\tau(Q)\le z+\tau(\cJ_Q)\le z+10$, where $z$ is $|Z_Q|$ or the number of different carriers of low labels that occur.

(ii) Let $y$ be one of the first eleven points. At least $n-11\ge34>21$ points come after the first eleven. As there is no seven-cup, there is a four-cap among them. If $y$ is right-low, $y$ can be put in front of it, and $g(y)\ge4$.
\end{proof}

\section{Short openings}\label{short}

From now on we work in a normal system. In this section we consider the corner $B$ and the two orders $X$ and $\rV$ that begin there. By symmetry the results hold in every direction. We write $D=D_B$ and $m=|D|$. There are interior names outside $D$, since otherwise all six-cups of $X$ contain $C$ by \eqref{nosix}, against $\tau(X)\ge17$. Let $U$ be the first point of $X$ outside $D$ and $J$ the first point of $\rV$ outside $D$.

\begin{lemma}\label{outside}
$U$ and $J$ are interior and $U<_XJ$. In $X$ we have $[i,J,j]=-$ for all $i<J<j$ outside $D$, and $[d,j,J]=+$ for $d\in D$ and $U\le j<J$. In particular $[i,J,C]_X=-$ for $U\le_Xi<_XJ$.
\end{lemma}
\begin{proof}
This is \cite[Lemma~32]{J}. For completeness we repeat the proof. $C$ is the last point of $X$ and $A$ the last point of $\rV$, so $U$ and $J$ are interior, and they are different because $D$ is longest. Every interior name outside $D\cup\{J\}$ comes before $J$ in $V$. Let $i<J<j$ be outside $D$ in $X$. By \eqref{readx} $[i,J,C]=-$. If $j\neq C$, then $[J,j,C]=+$, and the four signs of $i<J<j<C$ give $[i,J,j]=-$. Let $d\in D$ and $U\le j<J$. Then $[j,J,C]=-$ and $[d,j,C]=+$, by \eqref{inside} or, for $d=B$, by \eqref{readx}. The four signs of $d<j<J<C$ give $[d,j,J]=+$.
\end{proof}

This lemma holds for every size of $D$. \emph{In the rest of this section we suppose $m\le6$.} Let $F$ be the family of six-cups of $X$ that avoid $D$. By \eqref{seventeen} $\tau(F)\ge17-m\ge11$. By Proposition~\ref{chordseven} $F$ lies below its chord. So by Lemma~\ref{outside} the first and the last live point of $F$ are not on different sides of $J$. So one of the following holds.
\begin{itemize}
\item \emph{$X$ is on the left at $B$}: all members of $F$ end at or before $J$.
\item \emph{$X$ is on the right at $B$}: all members of $F$ start at or after $J$.
\end{itemize}
The members of $F$ that avoid $J$ have cost at least $16-m\ge10$. For $\rV$ we use the same words, with $U$ in the place of $J$.

\begin{lemma}\label{leftside}
Let $X$ be on the left at $B$. Then $g_X(J)=1$, and $g_X(e)\ge2$ for the last point $e\neq J$ of every member of $F$.
\end{lemma}
\begin{proof}
If $[J,u,v]=-$ for some $J<u<v$, the points outside $D$ before $J$ have cost at most $6$ by Lemma~\ref{outside} and Proposition~\ref{oneside}, a contradiction. As $J\ne C$, $g(J)=1$. For $e$ use $[e,J,C]=-$.
\end{proof}

\begin{lemma}\label{rightside}
Let $X$ be on the right at $B$. Then $D$ contains a four-cap of $X$, so $m\ge4$. All points $w$ with $U\le_Xw\le_XJ$ are last points of five-caps.
\end{lemma}
\begin{proof}
\emph{$[i,j,J]=+$ for all $i<j<J$ with $j\ge U$.} For $i\in D$ this is Lemma~\ref{outside}. For $i\ge U$ suppose $[i,j,J]=-$. By Lemma~\ref{outside} $[j,J,z]=-$ for all $z>J$, and by the mirror statement in Proposition~\ref{oneside} the points after $J$ have cost at most $6$, a contradiction.

\emph{$J$ is the last point of a five-cap.} Suppose not. We move $J$ to the left in $X$, past the points $j$ with $U\le j<J$, one at a time. Consider the step from $j,J$ to $J,j$. For every earlier $i$ we have $[i,j,J]=+$. For every later $z$ we have $[j,J,z]=-$, by Lemma~\ref{outside} if $z>J$ in the original order, and otherwise because $J$ has passed $z$ and $[j,z,J]=+$ was reversed. No five-cap ends at $J$, since the triples before $J$ have not changed. So each step is a mutation. In the end the first $m+1$ points of $X$ are $D$ and $J$, in the order of $\rV$. So $m_B$ has become larger, and as $m\le6$, so has $\min(m_B,7)$. The orders $V$ and $T$ and hence $D_A$ have not changed. The opening $D_C$ consists of the last $m_C$ points of $X$. If it contained $J$, it would contain the members of $F$ that avoid $J$, against \eqref{nosix}. So it lies strictly after $J$ and has not changed either. This contradicts the choice of a best system.

Let $c_1,c_2,c_3,c_4,J$ be a five-cap. As $[c_3,c_4,J]=-$, we have $c_4\in D$ by the first claim. So $c_1,\dots,c_4$ is a four-cap in $D$. Let $U\le w<J$. In the four signs of $c_3<c_4<w<J$ the second is $-$ and the third is $+$, so $[c_3,c_4,w]=-$. So $c_1,c_2,c_3,c_4,w$ is a five-cap for all $w$ with $U\le w\le J$.
\end{proof}

\begin{proposition}\label{fourlong}
$m\ge4$.
\end{proposition}
\begin{proof}
Suppose that $m\le3$. Then $D$ is a cup or a cap of $X$, or it has at most two points. By \eqref{opposite} and by the reflection that exchanges $X$ and $\rV$ we may assume that $D$ is a cap of $X$ and a cup of $\rV$ if $m=3$. By Lemma~\ref{rightside} $X$ is on the left at $B$. All points of $D$ are low in $X$, with heights $0,\dots,m-1$.

\emph{The end label of $J$ in $X$ is $11$.} By Lemma~\ref{leftside} $g_X(J)=1$. We have to find an interior point after $J$ in $X$. As $D$ is a cup of $\rV$ or has at most two points, at most two points of $D$ are low in $\rV$. By Lemma~\ref{sevenlow}(i) at least three low start labels occur in $\rV$. So there is a low point $r\notin D$ of $\rV$ that is a start, and $J\le_{\rV}r$. If $J<_{\rV}r$, then $[B,J,r]_{\rV}=-$. If $r=J$, let $f$ be the second point of a six-cup that starts at $J$. Then $[B,J,f]_{\rV}=-$ by nonextension. So in both cases $[B,J,j]_{\rV}=-$ for some point $j$ after $J$ in $\rV$. As $[B,J,A]_{\rV}=+$, $j$ is interior, and the four signs of $B<J<j<A$ give $[J,j,A]_{\rV}=+$, that is, $J<_Xj$ by \eqref{readrv}. As $g_X(J)=1$, $[J,j,C]_X=+$, and $J$ is right-positive.

Now pay the $m$ points of $D$, the carriers of the other low start labels, the carriers of the end labels $20$ and $30$, and a transversal of $\cJ_X$ with at most $10$ points. There are at most $4-m$ other low start labels. We claim that this is a transversal of $X$. A six-cup that avoids $D$ is in $F$. If its start label is low, its start is paid. Its last point is $J$, with label $11$, or it has $g\ge2$ by Lemma~\ref{leftside}. So if its end label is low, it is $20$ or $30$. The transversal has at most $m+(4-m)+2+10=16$ points, a contradiction.
\end{proof}

\subsection*{A low point that belongs to the next opening}
\begin{lemma}\label{slide}
Suppose that $D$ contains no four-chain. Then $X$ and $\rV$ are both on the left at $B$. If $U$ is low in $X$, then $U\in D_A$. If $J$ is low in $\rV$, then $J\in D_C$.
\end{lemma}
\begin{proof}
The first claim follows from Lemma~\ref{rightside} for $X$ and for $\rV$. The last two claims are reflections of each other. Let $U$ be low in $X$. By Lemma~\ref{leftside} for $\rV$ we have $g_{\rV}(U)=1$, and by Lemma~\ref{outside} for $\rV$ we have $[i,U,j]_{\rV}=-$ for all $i<U<j$ in $\rV$ with $i\notin D$.

\emph{All interior points before $U$ in $\rV$ are before $U$ in $T$.} For $d\in D\setminus\{B\}$ this holds because $[B,d,U]_X=-$. Let $i\notin D$ and $i<_{\rV}U$. Then $U<_Xi$, and $[U,i,C]_X=-$ since $U<_Vi$. The four signs of $B<U<i<C$ in $X$ are $[B,U,i],+,+,-$. So $[B,U,i]_X=+$ and $i<_TU$.

\emph{Interior points after $U$ in $\rV$.} Let $y$ be such a point. Then $U<_Ty$ if and only if $[B,U,y]_{\rV}=+$, by \eqref{readrv}. Let $U<y<z$ in $\rV$, with $z$ interior. Then $[U,y,z]_{\rV}=+$. If $U<_Ty$, then all four signs of $B<U<y<z$ in $\rV$ are positive. So $U<_Tz$, and $[B,y,z]_{\rV}=+$ gives $y<_Tz$. Let $\Sigma$ be the set of all interior points after $U$ in $T$. We have shown that $\Sigma\cup\{A\}$ consists of the last points of $\rV$ and of the last points of $T$, in the same order.

If $\Sigma\cup\{A\}$ consists of all points after $U$ in $\rV$, then $\{U\}\cup\Sigma\cup\{A\}$ is a common end of $\rV$ and $T$, so $U\in D_A$. Suppose that this is not the case. Then the points $y$ after $U$ in $\rV$ that are not in $\Sigma\cup\{A\}$ follow immediately after $U$, and $[B,U,y]_{\rV}=-$. In particular $U\notin D_A$. As $D_A$ consists of last points of $T$, no such $y$ is in $D_A$ either, because $y<_TU$. We move $U$ to the right in $\rV$, past these points $y$, one at a time. Consider the step from $U,y$ to $y,U$. For every later point $z$ we have $[U,y,z]_{\rV}=+$. For every earlier $i$ we have $[i,U,y]=-$. This is clear for $i=B$. For $i=d\in D\setminus\{B\}$ we have $[B,d,U]_{\rV}=+$, because $U$ is low in $X$, and $[B,U,y]_{\rV}=-$. So the four signs of $B<d<U<y$ give $[d,U,y]_{\rV}=-$. For $i\notin D$ with $i<_{\rV}U$ in the original order it is one of the signs above, and if $U$ has passed $i$, it is the reversal of $[U,i,y]=+$. No five-cap begins with $U$, since all triples that begin with $U$ are positive. So each step is a mutation in $V$. In the end $U$ comes immediately before $\Sigma\cup\{A\}$ in $\rV$. So $D_A$ now contains $\{U\}\cup\Sigma\cup\{A\}$ and has become larger. The opening $D_C$ has not changed, because $X$ and $T$ have not changed, and $D_B$ has not become smaller, because the first $m$ points of $\rV$ are the same. So the first number in \eqref{best} has not become smaller, and the second one has become larger, a contradiction.
\end{proof}

\section{Some opening contains a four-chain}\label{nochain}

\begin{theorem}\label{fourchain}
In a normal system at least one of the three openings contains a four-chain.
\end{theorem}
A four-cup of $X$ in $D_B$ is a four-cap of $\rV$, so it does not matter in which of the two orders we read the opening. The proof fills this section. \emph{Suppose that no opening contains a four-chain.} Then each has at most $6$ points, by the bound for $(4,4)$, and at least $4$ points, by Proposition~\ref{fourlong}. By Lemma~\ref{slide} all six directions are on the left at the corner where they begin. We note two consequences. As an opening contains neither a four-cup nor a four-cap, it contains three-cups and three-caps, in each of its two orders. And its low points, in each of the two orders, have height at most $2$, since a four-cap ends at a low point of height $3$.

\subsection*{All directions are present}
We describe the direction from $B$ to $C$, that is, the order $X$. Let $D=D_B$, $m$, $U$, $J$ and $F$ be as in Section~\ref{short}. We say that the direction is \emph{present} if $J\in D_C$. For the other five directions the notion is defined by symmetry.

\begin{lemma}\label{present}
All six directions are present.
\end{lemma}
\begin{proof}
By symmetry suppose that $J\notin D_C$. As $D_C$ consists of the last points of $X$, all points $\le_XJ$ come before $D_C$. The members of $F$ avoid $D$ and end at or before $J$. So all their points are in the interval from $U$ to $J$ in $X$.

\emph{Transversals of $\cJ_X$.} A low start of a member of $F$ comes after a three-cap in $D$, so it has height $3$. In the same way a right-low last point of a member of $F$ has $g=3$, because a three-cap in $D_C$ comes after it. So two points meet all members of $F$ with a low label, and the family $F'$ of the other members satisfies
\[
\tau(F')\ge\tau(F)-2\ge(17-m)-2=15-m .
\]
Let $S'$ be a transversal of $\cJ_X$ with at most $10$ points. As $F'\subseteq\cJ_X$, at least $15-m$ points of $S'$ are between $U$ and $J$. So at most $m-5$ points of $S'$ are in $D\cup D_C$. In particular $m\ge5$. At most three points of $D$ are low, so $D$ has at least $m-3$ positive points, and one of them is not in $S'$. By Lemma~\ref{sevenlow}(ii) positive points of $D$ are not in $Z_X$, and the low points of $D$ are in $Z_X$ because their heights are at most $2$. So the first omitted point of the transversal $S'\cup Z_X$ is a positive point of $D$. This set has at most $10+8=18$ points, and we can clean up. As $\tau(X)\ge17$, we have $|S'|=10$, and $S'\cup Z_X$ has exactly $18$ points. By reflection the right-low points of $D_C$ are in $Z_X$ and the right-positive ones are not. If a right-positive point of $D_C$ is not in $S'$, then the last omitted point is right-positive and lies in $D_C$, and we can also clean up there. This gives $16$ points, a contradiction. So $S'$ contains all right-positive points of $D_C$. There is at least one, since $D_C$ has at least four points and at most three right-low ones. Hence $m-5\ge1$. So $m=6$, and exactly one point of $S'$ is in $D\cup D_C$. We have shown: \emph{every transversal of $\cJ_X$ with at most $10$ points has $10$ points, meets $D_C$ and does not meet $D$.} In particular $\tau(\cJ_X)=10$.

\emph{The contradiction.} There is a transversal of $\cJ_X$ with $10$ points that are all live for $\cJ_X$. So some member of $\cJ_X$ meets $D_C$. It ends in $D_C$, so it is not in $F$ and starts in $D$. Hence the first live point $x$ of the whole family $\cJ_X$ is in $D$, and its last live point $y$ is in $D_C$. By Proposition~\ref{chordseven} $\cJ_X$ lies below its chord, which goes from $x$ to $y$. We have $J<_Xy$. As $y$ is right-positive, there are $v<v'$ after $y$ with $[y,v,v']=+$. By Lemma~\ref{leftside} $g_X(J)=1$, so $[J,y,v]=+$. This gives $O(J,y)\ge3$. As $B(J)\le g(J)=1$, the point $y$ is obstructed. By Proposition~\ref{protected} $x$ is protected in $\cJ_X$. We pay $x$. By Proposition~\ref{ten} the remaining family has a transversal with at most $9$ points. With $x$ we get a transversal of $\cJ_X$ with at most $10$ points that meets $D$, a contradiction.
\end{proof}

\subsection*{Seven low labels}
\begin{lemma}\label{thirty}
In every view at least one of the two low labels $30$, for starts and for ends, does not occur.
\end{lemma}
\begin{proof}
By rotation we consider $X$. Let $U$ be the first point of $X$ outside $D_B$ and $Z$ the last point of $X$ outside $D_C$. In the direction from $B$ to $A$, the order $\rV$, the point $U$ is the first point of the other order $X$ outside $D_B$. As this direction is present, $U\in D_A$. In the same way $Z\in D_A$, because the direction from $C$ to $A$ is present. These points are different as $n\ge45$.

\emph{$U$ and $Z$ are among the first three interior points of $D_A$.} By Lemma~\ref{leftside} for $\rV$ we have $g_{\rV}(U)=1$. So all pairs before $U$ in $V$ turn positively into $U$. If four points come before $U$ in $V$, they are in $D_A$ and contain a three-cup, because $D_A$ has no four-cap, and with $U$ we get a four-cup in $D_A$, a contradiction. So at most three points come before $U$ in $V$, and one of them is $A$. For $Z$ we argue in $\rev T$.

Suppose now that both labels $30$ occur in $X$. Let $r$ be the low point of height $3$, and let $r,f,x_3,\dots,x_6$ be a six-cup of $X$. As $D_B$ has no four-cap, $r\notin D_B$ and $U\le_Xr$. If $U\neq r$, then $[B,U,r]_X=-$ and $[B,r,C]_X=+$, so the four signs of $B<U<r<C$ give $[U,r,C]_X=+$. By nonextension $[B,r,f]_X=-$, and in the same way $[r,f,C]_X=+$. So $f<_Vr\le_VU$. Hence $r$ and $f$ are among the first three interior points of $V$, which are those of $D_A$. If $f\ge_XZ$, then $x_3,\dots,x_6$ are in $D_C$, which has no four-cup. So $r<_Xf<_XZ$. So neither $r$ nor $f$ is $Z$, and one of them is $U$. As $U\le_Xr<_Xf$, $r=U$, and $f$ is the remaining one of the three points. In particular $f<_VU$.

By reflection the carrier of the end label $30$ is $Z$, a six-cup of $X$ ends with $f,Z$, where $f$ is again the one of the three points that is not $U$ or $Z$, and $f$ comes before $Z$ in $\rev T$. As $f$ comes before $U$ and before $Z$ in $D_A$, it is the second point of $V$.

So every interior point other than $f$ comes after $f$ in $V$. For $i<f<j$ in $X$ we get $[i,f,C]_X=+$, for $i=B$ by \eqref{readx}, and $[f,j,C]_X=-$ if $j\neq C$. The four signs of $i<f<j<C$ give $[i,f,j]_X=+$. So all triples with middle point $f$ are positive. Now $f,x_3,\dots,x_6$ is a five-cup that begins with $f$, and there is a five-cup that ends at $f$. Together they form a nine-cup, a contradiction.
\end{proof}

\begin{lemma}\label{fullypaid}
In every view exactly seven low labels occur, among them $00$, $10$ and $20$ for starts and for ends. Let $S'$ be a transversal of $\cJ_X$ with at most $10$ points, and let $Z'$ be the set of the carriers of the seven low labels that occur in $X$. Then $S'\cup Z'$ is a transversal of $X$ with exactly $17$ points, and it contains $D_B$ and $D_C$.
\end{lemma}
\begin{proof}
The first claim follows from Lemmas~\ref{sevenlow}(i) and~\ref{thirty}. The set $S'\cup Z'$ is a transversal of $X$ with at most $17$ points, so it has exactly $17=\tau(X)$ points. The low points of $D_B$ have heights at most $2$, so they are in $Z'$. If a positive point of $D_B$ is not in $S'\cup Z'$, then the first omitted point is positive, and we can clean up, a contradiction. For $D_C$ we use the reflection.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{fourchain}}]
Let $B,b,p,d$ be the first four points of $D_B$. By the reflection that exchanges $X$ and $\rV$ we may assume that $B,b,p$ is a cap of $X$ and a cup of $\rV$.

\emph{$d<_Tb$.} As $D_B$ has no four-cup of $\rV$, a three-cap of $\rV$ lies in $\{B,b,p,d\}$. So all low points of $\rV$ after $d$ have height at least $3$. By Lemma~\ref{fullypaid} for the view $V$ the start label $20$ occurs in $\rV$. Its carrier is not $B$ or $b$, and it is not $p$, since $[B,b,p]_{\rV}=+$. So it is $d$. Hence $[B,b,d]_{\rV}=-$ and $[B,b,d]_X=+$, that is, $d<_Tb$.

\emph{A private cup at $p$.} The point $p$ is low in $X$ with height $2$. Let $S'\cup Z'$ be as in Lemma~\ref{fullypaid}. It has $\tau(X)$ points, so there is a six-cup $K$ of $X$ that meets it only in $p$. As $D_B$ and $D_C$ are contained in $S'\cup Z'$, the first point of $K$ is $p$, and $K$ avoids $D_C$. Let $W$ be the first point of $T$ outside $D_C$. The order $\rev X$ is on the left at $C$. So all six-cups of $X$ that avoid $D_C$ start at or after $W$ in $X$, and $W\le_Xp$. By Lemma~\ref{leftside}, for the direction $\rev X$ at $C$, $h_X(W)=1$. But $h_X(B)=0$ and $h_X(p)=2$. So $W=b$. On the other hand $d\in D_B$ is not in $D_C$, since $n\ge45$, and $d<_Tb=W$. This contradicts the choice of $W$.
\end{proof}

\section{Points with only positive turns}\label{marks}

In this section a \emph{direction} is one of the six orders $X,\rev X,V,\rV,T,\rev T$, and $D$ is the opening at the corner where it begins. The \emph{front} at a corner consists of the first $\min(|D|,11)$ points of the opening there, and the \emph{piece} of the first $\min(|D|,7)$ points. As $n\ge45$, the fronts at the two ends of a view are disjoint. By \eqref{nosix} no six-cup of a direction $Q$ lies inside its opening, so \emph{all ends of $Q$ come after the front at its beginning}. By Lemma~\ref{sevenlow}(ii) a positive point of $Q$ in this front is not in $Z_Q$.

\begin{definition}
A \emph{witness} for a direction $Q$ is a point $y$ in the front at the beginning of $Q$ such that $h(y)=1$, some positive point comes before $y$, and no low point of height $4$ comes before $y$.
\end{definition}
The condition $h(y)=1$ means that $y$ is not the first point and that $[i,j,y]=+$ for all $i<j<y$. So a witness is positive. If $a<y$ is positive, then $[i,j,a]=[j,a,y]=+$ for some $i<j<a$, and so
\begin{equation}\label{threeedges}
I(a,y)\ge3 ,\qquad\text{while}\qquad A(y)\le h(y)=1 .
\end{equation}

\begin{lemma}\label{release}
Let $y$ be a witness for the direction $Q$. Then $\cJ_Q$ has a transversal with at most $10$ points that are live for $\cJ_Q$ and that omits some positive point $\le y$.
\end{lemma}
\begin{proof}
Let $x$ be the first positive point of $Q$. So $x<y$. If $x$ is live for a subfamily of $\cJ_Q$, it is the first live point there, because all starts are positive. Then it is obstructed by \eqref{threeedges}.

We construct a protected run $J_0=\cJ_Q,J_1,\dots$ in which all payments are made on the right. We stop at $J_i$ if $x$ is not live for $J_i$ or if $\tau(J_i)\le6$. Otherwise $x$ is obstructed, and by Propositions~\ref{chordseven} and~\ref{protected} the last live point is protected. We pay it. By Proposition~\ref{ten} $\tau(J_i)\le10-i$, so we stop at some $J_t$ with $t\le4$. All payments are ends, so they come after $y$.

\emph{$x$ is not live for $J_t$.} We take a transversal of $J_t$ with at most $10-t$ live points, or the empty set if $J_t$ is empty, and add the $t$ payments. This set does not contain $x$.

\emph{$x$ is live for $J_t$.} Then $k=\tau(J_t)\le6$. Let $s=10-t-k\ge0$, let $S_0$ be a transversal of $J_t$ with $k$ live points, and let $S_1$ consist of $S_0$ and the $t$ payments. So $S_1$ is a transversal of $\cJ_Q$ with $10-s$ points. If it omits a positive point $\le y$, we are done. Otherwise all positive points $\le y$ are in $S_0$, in particular $x$ and $y$. Let $E$ be the set of the last points of those members of $J_t$ that meet $S_0$ only in $x$. Such a member starts at $x$, and its last point comes after $y$. Let $e\in E$, and let $w>y$ be another point such that $R(w)=R(e)$ and $w$ is the last point of a member of $J_t$. We claim:
\begin{equation}\label{onlyx}
\text{no member of $J_t$ runs from $x$ to $w$.}
\end{equation}
If there is one, let $f$ be the larger and $f'$ the smaller one of $e$ and $w$. A six-cup runs from $x$ to $f$, so $[x,y,f]=[x,f',f]=+$ by the chord property. By \eqref{threeedges} and the mixed chord rule $O(f',f)\le2$. As $f'$ is right-positive, this contradicts Lemma~\ref{equal}. So \eqref{onlyx} holds. In particular the points of $E$ have different end labels. The $t$ payments have removed different end labels, so
\[
|E|\le6-t=k+s-4\le2+s .
\]

Let $|E|\le1+s$. Then $S=(S_1\setminus\{x\})\cup E$ has at most $10$ points. A member of $\cJ_Q$ that avoids $S$ avoids the payments, so it is in $J_t$. So it meets $S_0$ only in $x$ and ends in $E$, a contradiction. So $S$ is a transversal, and it omits $x$.

Let $|E|=2+s$. Then $|E|=6-t$, and every end label that occurs in $J_t$ is the label of a point of $E$. Put $S=(S_1\setminus\{x,y\})\cup E$. This set has at most $10$ points, and it omits $x$. Suppose that a member $K$ of $\cJ_Q$ avoids $S$. As before $K\in J_t$, and $K$ contains $x$ or $y$. All positive points $\le y$ other than $x$ and $y$ are in $S$. So $K$ starts at $x$ or at $y$, because its start is positive. Let $w$ be its last point. Then $w\notin E$, and there is $e\in E$ with $R(e)=R(w)$. By \eqref{onlyx} $K$ does not start at $x$. So it starts at $y$. If $w<e$, then $[x,y,e]=[x,w,e]=+$, since a six-cup runs from $x$ to $e$, and $O(w,e)\le2$ as above. If $e<w$, then $[x,y,e]=+$ and $[y,e,w]=+$ by the chord property. As $I(x,y)\ge3$ by \eqref{threeedges}, $I(e,w)\ge5$ and $O(e,w)\le1$. Both contradict Lemma~\ref{equal}. So $S$ is a transversal of $\cJ_Q$. In all cases the points of $S$ are live for $\cJ_Q$.
\end{proof}
The set in this lemma meets every member of $\cJ_Q$ without the help of the points of $Z_Q$. A member of $\cJ_Q$ may contain $x$, then a low point and then $y$. This case is covered by \eqref{onlyx}. There is no slack in the count: $t+(k-2)+(2+s)=10$.

\begin{corollary}\label{witness}
Let $y$ be a witness for the direction $Q$, let $S$ be a transversal as in Lemma~\textup{\ref{release}}, and let $S^+=S\cup Z_Q$. Let $\ell$ be the first point of $Q$ that is not in $S^+$.
\begin{enumerate}
\item[(i)] $\ell$ is positive and $\ell\le y$. Moreover $|S|=10$, $|Z_Q|=8$ and $S\cap Z_Q=\emptyset$. If $i<r<\ell$ and $[i,r,\ell]=+$, then $S^+\setminus\{r\}$ is a transversal of $Q$ with $17=\tau(Q)$ points.
\item[(ii)] If $z\in S^+$ and $z>\ell$, there is a six-cup of $Q$ that meets $S^+$ only in $z$. If moreover $z$ is low with height at most $3$, the cup starts at $z$. If $z$ is right-low with $g(z)\le3$, it ends at $z$.
\item[(iii)] There is no witness for $\rev Q$.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) Some positive point $\le y$ is not in $S$, and it is not in $Z_Q$. The low points before $y$ have height at most $3$, so they are in $Z_Q$. So $\ell$ is positive and $\ell\le y$. The set $S^+$ is a transversal of $Q$ with at most $18$ points, and $S^+\setminus\{r\}$ is one by Lemma~\ref{cleanup}. Such an $r$ exists. As $\tau(Q)\ge17$, all numbers are as stated.

(ii) If $S^+\setminus\{z\}$ is a transversal, its first omitted point is still $\ell$, and we clean up and get a transversal with $16$ points, a contradiction. So there is a six-cup $K$ that meets $S^+$ only in $z$. Let $z\in Z_Q$. Then $z\notin S$, so $K\notin\cJ_Q$. So $K$ starts or ends at a point of $Z_Q$, and this point is $z$. A low point is not an end, and a right-low point is not a start.

(iii) Suppose that $y'$ is a witness for $\rev Q$. Let $x$ be the first positive and $x'$ the last right-positive point of $Q$. If both are live for $\cJ_Q$, they are its first and its last live point, and both are obstructed. But $\tau(\cJ_Q)\ge9$ by Lemma~\ref{sevenlow}(iii), and $\cJ_Q$ lies below its chord by Proposition~\ref{chordseven}. This contradicts Lemma~\ref{obstructed}(ii). So one of them is not live, and by reflection we may assume that $x'$ is not. We take $S$ for $Q$ and $y$. It consists of live points, so $x'\notin S$. The point $x'$ is in the front at the end of $Q$, so it is not in $Z_Q$, and all points after $x'$ are right-low with $g\le3$ and are in $Z_Q$. So $x'$ is the last omitted point of $S^+$, and it is right-positive. We clean up at $\ell$ and at $x'$. The two points that we remove are in different fronts. We get a transversal of $Q$ with $16$ points, a contradiction.
\end{proof}
So a view $Q$ with $|Z_Q|=7$ has no witness, neither for $Q$ nor for $\rev Q$. We call such a view \emph{deficient}.

\begin{lemma}\label{sends}
Let $Q$ and $Q'$ be the two directions that begin at a corner. Suppose that the front there contains a point that is low of height $3$ or $4$ in $Q$ or in $Q'$. Let $y$ be the first such point, and let it be low in $Q$. Then $y$ is a witness for $Q'$.
\end{lemma}
\begin{proof}
All pairs before $y$ turn negatively into $y$ in $Q$. By \eqref{opposite} they turn positively in $Q'$, and $h_{Q'}(y)=1$. A cap of $Q$ with at least four points ends at $y$. Its first three points are a cup of $Q'$, so the third one is positive in $Q'$, and it comes before $y$. By the choice of $y$ no low point of height $4$ of $Q'$ comes before $y$.
\end{proof}
In this situation we say that the corner \emph{sends a witness} to the view of $Q'$. A corner sends at most one witness, and by Corollary~\ref{witness}(i) and~(iii) a view receives at most one, and none if it is deficient. If a corner sends no witness, all low points of $Q$ and of $Q'$ in the front have height at most $2$.

\section{Around the triangle}\label{around}

\begin{lemma}\label{nothirty}
Let $Q$ and $Q'$ begin at a corner that sends no witness. If the front there contains a four-cap of $Q$, then $Q$ has no low point of height $3$, and $Q$ is deficient. If it contains a four-cup of $Q$, then $Q'$ has no low point of height $3$, and $Q'$ is deficient.
\end{lemma}
\begin{proof}
A low point of $Q$ of height $3$ is not in the front. If it comes after a four-cap, its height is at least $4$. This proves the first claim, since $|Z_Q|\ge7$. The second one is the first one for $Q'$.
\end{proof}

\begin{lemma}\label{allpaid}
Let the direction $Q$ begin at a corner that sends no witness, and suppose that $Q$ is deficient or that there is a witness for $\rev Q$. Let $D$ be the opening at this corner.
\begin{enumerate}
\item[(i)] There is a transversal $S$ of $Q$ with $17$ points that contains the whole front at this corner and the last point of $Q$.
\item[(ii)] The front contains no five-cap of $Q$.
\item[(iii)] If $|D|\le10$, then $D$ contains a four-cap of $Q$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) If $Q$ is deficient, let $S$ consist of $Z_Q$ and a transversal of $\cJ_Q$ with at most $10$ points. Then $S$ is a transversal of $Q$ with at most $17$ points, so it has $17=\tau(Q)$ points. If there is a witness for $\rev Q$, we use Corollary~\ref{witness}(i) for $\rev Q$. It gives a transversal $S=S^+\setminus\{r\}$ of $Q$ with $17$ points, where $r$ is in the front at the end of $Q$ and is not the last point of $Q$. In both cases $S$ contains the last point of $Q$ and all points of $Z_Q$ that are not in the front at the end of $Q$. As $S$ has $\tau(Q)$ points, its first omitted point is low. The low points in the front at the beginning have height at most $2$, so they are in $S$. So the whole front is in $S$.

(ii) Suppose that a five-cap of $Q$ in the front ends at $z$. As $S$ has the least possible size, there is a six-cup that meets $S$ only in $z$. All points before $z$ are in $S$, so the six-cup starts at $z$. But the last point of a five-cap is not a start.

(iii) Now $D$ is the front. Suppose that it contains no four-cap of $Q$. Let $U$ be the first point of $Q$ outside $D$ and $J$ the first point outside $D$ of the other direction $Q'$ that begins at this corner. If $U\notin S$, it is the first omitted point of $S$, so it is low. A cap with more than four points that ends at $U$ would give a four-cap in $D$. So $U$ has height at most $3$ and is in $Z_Q$. As $U$ is one of the first eleven points, it is not in the front at the end of $Q$, so $U\in S$, a contradiction. So $U\in S$. As in (ii) there is a six-cup of $Q$ that starts at $U$ and meets $S$ only in $U$. Let $c$ be the last point of $Q$. There is also a six-cup that meets $S$ only in $c$, and it ends at $c$. As $D\subseteq S$, both avoid $D$. So $U$ and $c$ are the first and the last live point of the family of all six-cups of $Q$ that avoid $D$. The cost of this family is at least $17-|D|\ge7$, and by Proposition~\ref{chordseven} $[U,J,c]_Q=+$. But $[U,J,c]_Q=-$ by Lemma~\ref{outside}, a contradiction.
\end{proof}
There is no slack in (iii): for $|D|=10$ the cost may be exactly $7$.

\begin{lemma}\label{nochainfront}
Let $Q$ and $Q'$ begin at a corner that sends no witness, and suppose that neither of them is deficient. Then there is no witness for $\rev Q$ or for $\rev{Q'}$. The front at this corner is the whole opening, and it contains no four-chain.
\end{lemma}
\begin{proof}
By Lemma~\ref{nothirty} the front contains no four-chain. By the bound for $(4,4)$ it has at most six points, so it is the whole opening. If there were a witness for $\rev Q$ or for $\rev{Q'}$, there would be a four-chain in the opening by Lemma~\ref{allpaid}(iii).
\end{proof}

\begin{theorem}\label{cycle}
In a normal system $|Z_X|=|Z_V|=|Z_T|=8$. Up to reflection the corners $B$, $C$, $A$ send witnesses to $\rV$, $\rev X$, $\rev T$, respectively. Moreover, let $q$ be the witness that $B$ sends to $\rV$. Then $q$ is one of the first seven points of $X$, it is the low point of $X$ of height $3$, and no point before $q$ is low of height $3$ in $\rV$. The rotated statements hold at $C$ for $T$ and $\rev X$ and at $A$ for $V$ and $\rev T$.
\end{theorem}
\begin{proof}
We distinguish the number of deficient views.

\emph{All three views are deficient.} Then no corner sends a witness. Consider a corner with the directions $Q$ and $Q'$ and the opening $D$. Lemma~\ref{allpaid} holds for both. We claim that the front contains a four-cap of $Q$ and one of $Q'$. If $|D|\le10$, this is part (iii). If $|D|\ge11$, the front has $11$ points and contains no five-cap of $Q'$, that is, no five-cup of $Q$. By the bound for $(5,4)$ it contains a four-cap of $Q$. The same holds for $Q'$. By Lemma~\ref{nothirty} neither $Q$ nor $Q'$ has a low point of height $3$. As this holds at all corners, no view and no reversal of a view has a low point of height $3$, and $|Z_X|\le6$, a contradiction.

\emph{Two views are deficient.} By rotation let these be $X$ and $V$. The corner $B$, with $X$ and $\rV$, sends no witness, and as before neither $X$ nor $\rV$ has a low point of height $3$. As $|Z_X|=|Z_V|=7$, $\rev X$ and $V$ have one. Suppose that $C$, with $T$ and $\rev X$, sends no witness. By Lemma~\ref{allpaid}(iii) for $\rev X$, or by the bound for $(4,4)$ if the opening has more than ten points, the front at $C$ contains a four-chain. By Lemma~\ref{nothirty} $\rev X$ has no low point of height $3$, or $T$ is deficient. Both are false. So $C$ sends a witness, and as $X$ is deficient, it goes to $T$. In the same way $A$, with $V$ and $\rev T$, sends a witness, and it goes to $\rev T$. This contradicts Corollary~\ref{witness}(iii).

\emph{Exactly one view is deficient.} By rotation let it be $X$. One of $X$ and $\rev X$ has a low point of height $3$. By the reflection that exchanges $B$ and $C$ we may assume that $X$ has one. If $B$ sends no witness, the front at $B$ contains a four-chain as before, and by Lemma~\ref{nothirty} $X$ has no low point of height $3$ or $V$ is deficient, a contradiction. So $B$ sends a witness, and it goes to $\rV$. Consider $A$, with $V$ and $\rev T$. As there is a witness for $\rV$, and neither $V$ nor $T$ is deficient, $A$ sends a witness by Lemma~\ref{nochainfront}. It does not go to $V$, by Corollary~\ref{witness}(iii). So it goes to $\rev T$. Finally consider $C$, with $T$ and $\rev X$. It cannot send a witness to $T$, because there is one for $\rev T$, and not to $\rev X$, because $X$ is deficient. So it sends none. Lemma~\ref{allpaid} holds for $T$ and for $\rev X$. So the front at $C$ contains no five-cap of $\rev X$, that is, no five-cup of $T$. It contains no four-cap of $T$ either, by Lemma~\ref{nothirty}, because $T$ is not deficient. By the bound for $(5,4)$ it has at most $10$ points. So it is the whole opening, and by Lemma~\ref{allpaid}(iii) it contains a four-cap of $T$, a contradiction.

\emph{No view is deficient.} If no corner sends a witness, then by Lemma~\ref{nochainfront} no opening contains a four-chain, against Theorem~\ref{fourchain}. So some corner sends one. By symmetry let $B$ send a witness to $\rV$. Then $A$ sends one by Lemma~\ref{nochainfront}. By Corollary~\ref{witness}(iii) it does not go to $V$, so it goes to $\rev T$. In the same way $C$ sends one, and it goes to $\rev X$.

For the last claims let $q$ be the witness that $B$ sends to $\rV$. By Lemma~\ref{sends} it is low in $X$ with height $3$ or $4$, and no point before it is low of height $3$ or $4$ in $X$ or in $\rV$. As $|Z_X|=8$, $X$ has a low point of height $3$. It comes before a low point of height $4$, so $q$ has height $3$. If $D_B$ has at most seven points, $q$ is one of the first seven points. Otherwise the first seven points contain a four-cap of $X$ or of $\rV$. This order has a low point of height $3$, and it does not come after the four-cap, since otherwise its height would be at least $4$. So by the choice of $q$ it is one of the first seven points. The rotated statements are proved in the same way.
\end{proof}

\emph{From now on we assume that the corners $B$, $C$, $A$ send witnesses to $\rV$, $\rev X$, $\rev T$.} This is preserved by rotation. We write $Y=\rV$.

\section{The fifth low point}\label{pivot}

Let $B,b,p,q$ be the low points of $X$ of heights $0,1,2,3$. By Theorem~\ref{cycle} $q$ is the witness that $B$ sends to $Y$, and the four points are in the piece at $B$. Let $W$ be the set of points of $X$ before $q$. So $X$ and $Y$ both begin with $W$ and $q$, in the same order and with opposite signs.

\begin{lemma}\label{wfacts}
\begin{enumerate}
\item[(i)] $W$ contains no four-chain, and $|W|\le6$.
\item[(ii)] $p$ is the third or the fourth point of $X$. If it is the fourth, let $w$ be the third one. Then $[B,b,w]_X=+$, and $[B,b,p]_X=[B,w,p]_X=[b,w,p]_X=-$.
\item[(iii)] In $Y$ the points before $p$ are low, with heights $0,1$ and, if $w$ exists, $2$. The points $p$ and $q$ are positive in $Y$ with start label $11$, and $I_Y(p,q)\ge3$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) If $W$ contains a four-cap of $X$, then $q$ extends it and $h(q)\ge4$, a contradiction. Suppose that $W$ contains a four-cup of $X$. It is a four-cap of $Y$. As $|Z_Y|=8$, $Y$ has a low point of height $3$. It does not come after this four-cap, so it comes before $q$, against Theorem~\ref{cycle}. Finally, $q$ is one of the first seven points.

(ii) As $h_X(p)=2$, there is no three-cap before $p$. So the points before $p$ are a cup of $X$, and by (i) there are at most three. The last signs hold because $p$ is low.

(iii) The points before $p$ are a cap in $Y$. As $p$ and $q$ are low in $X$, all pairs before them turn positively into them in $Y$. From $[B,b,p]_Y=+$ and $[b,p,q]_Y=+$ we get $I_Y(p,q)\ge3$.
\end{proof}

We apply Corollary~\ref{witness} to $Y$ and its witness $q$. We fix a transversal $S$ of $\cJ_Y$ as in Lemma~\ref{release} and put $S^+=S\cup Z_Y$. As before $\ell$ is the first point of $Y$ that is not in $S^+$. By Lemma~\ref{wfacts}(iii) $p$ is the first positive point of $Y$, so $p\le_Y\ell\le_Yq$. We do not claim that $\ell=p$. We also fix a point $\rho$ with $[i,\rho,\ell]_Y=+$ for some $i<_Y\rho<_Y\ell$: if $\ell=p$, let $\rho$ be the point immediately before $p$, that is, $\rho=b$ if $p$ is the third point and $\rho=w$ if it is the fourth. If $\ell\ne p$, any such point will do. In all cases $\rho\in W$ and $\rho\neq B$.

\begin{proposition}\label{omitp}
\begin{enumerate}
\item[(i)] $S^+$ is a transversal of $Y$ with $18$ points, and $S^+\setminus\{\rho\}$ is one with $17$ points. At least one of $b$ and $p$ is in $S^+\setminus\{\rho\}$, unless $p$ is the third point, $\ell=p$ and $\rho=b$.
\item[(ii)] If $z\in S^+$ comes after $\ell$ in $Y$, there is a six-cup of $Y$ that meets $S^+$ only in $z$. If moreover $z$ is low in $Y$ with height at most $3$, it starts at $z$.
\item[(iii)] $V$ has a low point $K$ of height $4$. All points before $K$ in $V$ are in $S^+\setminus\{\rho\}$, $K\notin S^+$, and $K$ is one of the first eighteen points of $V$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) and (ii) are contained in Corollary~\ref{witness}. For the last claim in (i) note that $b\in Z_Y$, and that $p\in S^+$ if $\ell\neq p$.

(iii) The set $S^+\setminus\{\rho\}$ is a transversal with $\tau(Y)=17$ points. So its last omitted point $K$ in $Y$, which is the first one in $V$, is low in $V$. All low points of $V$ with height at most $3$ are in $Z_Y$, and $\rho$ is not one of them by Lemma~\ref{sevenlow}(ii). As $\ell$ is omitted and comes after $\rho$ in $Y$, $K\neq\rho$. So $K\notin S^+$, and $K$ has height $4$. The points before $K$ in $V$ are among the $17$ hits.
\end{proof}

By rotation $X$ and $T$ have low points of height $4$ too. We write $H$ or $H_B$ for the one of $X$, $H_A=K$ for the one of $V$ and $H_C$ for the one of $T$. So the first five low points of $X$ are $B,b,p,q,H$, and
\begin{equation}\label{hopt}
\begin{gathered}
\text{$X$ has a transversal with $17$ points that contains $C$ and whose first omitted}\\
\text{point is $H$, and $H$ is one of the first eighteen points of $X$.}
\end{gathered}
\end{equation}
It contains $C$ because $C\in Z_X$ and the point that we removed is not the first point of $\rev X$. The points $H$ and $C$ are different. As $H\ne B$, $H$ is interior.

\begin{lemma}\label{upper}
\begin{enumerate}
\item[(i)] $[i,H,z]_X=+$ for all $q\le_Xi<_XH<_Xz$. All points before $H$ in $X$ come before $H$ in $Y$.
\item[(ii)] $[i,H,j]_Y=-$ for all $i<_YH<_Yj$ with $i\notin W$ and $j\neq A$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) As $q$ is low with height $3$ and $H$ is low, $q,H$ are the last two points of a five-cap. So $[q,H,z]_X=+$ for $z>H$. For $q<i<H$ we have $[q,i,H]_X=-$, and the four signs of $q<i<H<z$ give $[i,H,z]_X=+$. With $z=C$ we get $i<_YH$. The points of $W$ come first in both orders, and $H\notin W$.

(ii) The names $i,j$ are not $C$, because $C$ is not in $Y$, and $j\notin W\cup\{q\}$. By (i) $H<_Xj$. If $i<_XH$, then $q\le_Xi$ and $[i,H,j]_X=+$, and the three names have the same order in $Y$. So $[i,H,j]_Y=-$. Let $H<_Xi$. From $i<_YH<_Yj$ we get $[H,i,C]_X=-$ and $[H,j,C]_X=+$. If $H<_Xi<_Xj$, the four signs of $H<i<j<C$ give $[H,i,j]_X=-$. If $H<_Xj<_Xi$, they give $[H,j,i]_X=+$. In both cases $\chi(H,j,i)=+$. So $\chi(i,H,j)=+$ and $[i,H,j]_Y=-$.
\end{proof}

\subsection*{Two types}
Consider the six-cups of $Y$ that avoid $W\cup\{A,H\}$. Their cost is at least $17-6-2=9$. By Proposition~\ref{chordseven} they lie below their chord, so by Lemma~\ref{upper}(ii) they are all on one side of $H$ in $Y$.
\begin{itemize}
\item \emph{Type L}: they are all strictly before $H$ in $Y$.
\item \emph{Type R}: they are all strictly after $H$ in $Y$.
\end{itemize}

\begin{lemma}\label{typesigns}
In type \textup{L} we have $[H,u,v]_Y=+$ for all $H<_Yu<_Yv$. So $h_V(H)=1$. In type \textup{R} we have $[i,j,H]_Y=+$ for all $i<_Yj<_YH$. So $h_Y(H)=1$.
\end{lemma}
\begin{proof}
Let the type be L and $[H,u,v]_Y=-$. Then $u\neq A$. Let $M$ be the set of points before $H$ in $Y$ that are not in $W$. By Lemma~\ref{upper}(ii) $[i,H,u]_Y=-$ for all $i\in M$. By Proposition~\ref{oneside} the cost of $M$ is at most $6$. But all six-cups of $Y$ that avoid $W\cup\{A,H\}$ are inside $M$, and their cost is at least $9$, a contradiction.

Let the type be R and $[i,j,H]_Y=-$. If $j\in W$, the three names have the same order in $X$, and $[i,j,H]_X=+$, but $H$ is low in $X$. So $j\notin W$. Let $M$ be the set of points after $H$ in $Y$ other than $A$. By Lemma~\ref{upper}(ii) $[j,H,l]_Y=-$ for all $l\in M$. By the mirror statement in Proposition~\ref{oneside} the cost of $M$ is at most $6$, and we get the same contradiction.
\end{proof}

\begin{lemma}\label{across}
Let a six-cup of $Y$ begin with $s,t$ and end with $e$, where $s<_YH<_Ye<_YA$ and $s\ne B$. Then $s,t\in W$ and $s\in\{b,p\}$.
\end{lemma}
\begin{proof}
The chord property gives $[s,H,e]_Y=+$, so $s\in W$ by Lemma~\ref{upper}(ii). By nonextension $[B,s,t]_Y=-$, and $[B,s,q]_Y=+$ since $q$ is low in $X$. So $t\neq q$. If $q<_Yt$, the four signs of $B<s<q<t$ give $[s,q,t]_Y=-$. So $q$ can replace $s$, and there is a six-cup from $q$ to $e$. By Lemma~\ref{upper}(i) $q<_YH$, so $[q,H,e]_Y=+$, against Lemma~\ref{upper}(ii). So $t\in W$. By nonextension $[i,s,t]_X=+$ for all $i<s$. If $[i,j,s]_X=+$ for some $i<j<s$, then $i,j,s,t$ is a four-cup of $X$ in $W$, a contradiction. So $s$ is low in $X$.
\end{proof}

\begin{proposition}\label{rcommon}
In type \textup{R} the following holds.
\begin{enumerate}
\item[(i)] $X$ and $Y$ agree up to $H$. That is, $H\in D_B$.
\item[(ii)] No low point of $Y$ with height at most $3$ lies between $q$ and $H$ in $Y$. In particular the low point of $Y$ of height $3$ comes after $H$ in $Y$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Let $N$ be the set of points before $H$ in $X$. By Lemma~\ref{upper}(i) they come before $H$ in $Y$. Let $i<_Xj$ be in $N$. Then $[i,j,H]_X=-$, since $H$ is low. If $j<_Yi$, then $[j,i,H]_Y=+$ gives $\chi(j,i,H)=-$ and $[i,j,H]_X=+$, a contradiction. So $N$ has the same order in $X$ and $Y$. Let $i\in N$, $j\notin N$ and $j<_Yi$. Then $i\notin W$ and $H<_Xj$, so $[i,H,j]_X=+$ by Lemma~\ref{upper}(i). But $[j,i,H]_Y=+$ gives $\chi(j,i,H)=-$, and $\chi(j,i,H)=\chi(i,H,j)$, a contradiction. So $N$ consists of the first $|N|$ points of both orders.

Suppose that $H$ is not the next point of $Y$ after $N$. Then $D_B=N$. We move $H$ to the left in $Y$, past the points $j\notin N$ that come before it, one at a time. Consider the step from $j,H$ to $H,j$. We have $[i,j,H]_Y=+$ for all earlier $i$. For a later point $z\ne A$ that came after $H$ from the beginning, $[j,H,z]_Y=-$ by Lemma~\ref{upper}(ii). For $z=A$ it holds because $H<_Xj$, by \eqref{readrv}. If $H$ has already passed $z$, it is the reversal of $[j,z,H]=+$. No five-cap ends at $H$. By the mirror statement in Lemma~\ref{mutation} each step is a mutation in $V$. In the end $D_B$ contains $N\cup\{H\}$ and has become larger. The opening $D_C$ has not changed. The opening $D_A$ consists of the last points of $Y$ and contains no six-cup of $Y$. As there are six-cups strictly after $H$ that avoid $A$, $D_A$ lies strictly after $H$ and has not changed. This contradicts the choice of a best system.

(ii) By (i) and \eqref{nosix} all ends of $Y$ come after $H$. Suppose that there is such a point $z$. It is in $Z_Y$ and comes after $\ell$, so by Proposition~\ref{omitp}(ii) there is a six-cup that starts at $z$ and meets $S^+$ only in $z$. It does not contain $A\in Z_Y$. So it ends between $H$ and $A$, and by Lemma~\ref{across} $z\in W$, a contradiction. By Theorem~\ref{cycle} the low point of $Y$ of height $3$ does not come before $q$. It is not $q$, which is positive in $Y$, and it is not $H$, because $h_Y(H)=1$ by Lemma~\ref{typesigns}.
\end{proof}

\begin{proposition}\label{lsecond}
In type \textup{L} the point $H$ is the second or the third point of $V$. So $H\in D_A$.
\end{proposition}
\begin{proof}
Suppose that $H$ comes later in $V$. Let $v_2,v_3,v_4$ be the second, third and fourth point of $V$. By Proposition~\ref{omitp} $S'=S^+\setminus\{\rho\}$ is a transversal of $Y$ with $17$ points, and it contains all points before $K$ in $V$. As $h_V(H)=1$, $H\neq K$. If $H$ comes before $K$ in $V$, then $H\in S'$, and we put $S_1=S'\setminus\{v_2,v_3\}$. If $K$ comes before $H$, then $K$ is at least the fifth point of $V$, and we put $S_1=(S'\setminus\{v_2,v_3,v_4\})\cup\{H\}$. In both cases $|S_1|\le15$, and $H,A,B\in S_1$. The points $v_i$ that we removed come before $H$ in $V$, so they come after $H$ in $Y$.

Let $\Omega$ be a six-cup of $Y$ that does not meet $S_1$, with first points $s,t$ and last point $e$. It contains one of the points $v_i$ that we removed. So $H<_Ye<_YA$. If $\Omega$ avoids $W$, it lies strictly before $H$ in type L, a contradiction. So $\Omega$ meets $W$ and $s<_YH$. As $s\ne B$, Lemma~\ref{across} gives $s\in\{b,p\}$ and $t\in W$. So $S_1\cup\{b,p\}$ is a transversal of $Y$. If $b$ or $p$ is in $S_1$, it has at most $16$ points, a contradiction.

Suppose that neither of them is in $S_1$. The points $b$ and $p$ are not among the $v_i$ that we removed, so they are not in $S'$. By Proposition~\ref{omitp}(i) $p$ is the third point, $\ell=p$ and $\rho=b$. The set $S_2=S_1\cup\{b,p\}$ has at most $17$ points. As $\tau(Y)\ge17>|S_1|$, there is a cup $\Omega$ as above. We have $[B,b,p]_Y=+$, and by nonextension $[B,s,t]_Y=-$. So $t\neq p$ if $s=b$, and in both cases $t$ comes after $p$. So $t\notin S_2$. Every point $\le_Yt$ that is low in $Y$ has height at most $2$, since $W$ contains no four-chain. So it is in $Z_Y\subseteq S^+$. It is in $S_2$ too, because every point of $S^+$ that is not in $S_2$ is one of the $v_i$ that we removed. These come after $H$ in $Y$, and $t<_YH$. So the first omitted point of $S_2$ is positive in $Y$. We clean up and get $16$ points, a contradiction.

The piece at $A$ contains four low points of $V$, so it has at least four points, and $H\in D_A$.
\end{proof}

\section{Type R is impossible}\label{right}

\begin{theorem}\label{noright}
In a normal system in which the corners $B$, $C$, $A$ send witnesses to $\rV,\rev X,\rev T$, no corner has type \textup{R}.
\end{theorem}
This section contains the proof. By rotation we suppose that $B$ has type R. We use the notation of Section~\ref{pivot}. By rotation Lemma~\ref{wfacts} also holds for $V$ at the corner $A$. The first five low points of $V$ are $A,a,P,Q,K$. Here $P$ is the third or the fourth point of $V$, and if it is the fourth, $u$ is the third. No four-chain of $V$ lies before $Q$.

Since $n\ge45$, no point is among the first eighteen points of $V$ and also among the first eighteen points of $Y$. By \eqref{hopt} and Proposition~\ref{rcommon}(i) $H$ is one of the first eighteen points of $X$ and of $Y$, and by Proposition~\ref{omitp}(iii) $K$ is one of the first eighteen points of $V$. So $K$ comes before $H$ in $V$.

\subsection*{A first positive point that cannot be omitted}
\begin{lemma}\label{compulsory}
Let $Q$ be a view of a normal system or the reversal of a view. Let $\Lambda\subseteq Z_Q$ be a set of seven points such that $S'\cup\Lambda$ is a transversal of $Q$ for every transversal $S'$ of $\cJ_Q$. Let $x$ be the first positive point of $Q$, and suppose that $x$ is one of the first eleven points and that all points before $x$ are in $\Lambda$. Let $r\in\Lambda$ be a low point after $x$ such that every six-cup of $Q$ that avoids $\Lambda\setminus\{r\}$ and is not in $\cJ_Q$ starts at $r$ and has a positive end label. Then $\tau(\cJ_Q)=10$, and no point $y$ after $x$ has $h(y)=1$.
\end{lemma}
\begin{proof}
By Proposition~\ref{ten} and \eqref{seventeen} $17\le\tau(\cJ_Q)+7\le17$. So $\tau(\cJ_Q)=10$, and $S'\cup\Lambda$ has $17=\tau(Q)$ points for every transversal $S'$ of $\cJ_Q$ with $10$ points. By Lemma~\ref{sevenlow}(ii) $x\notin Z_Q$. If $x\notin S'$, then $x$ is the first omitted point of $S'\cup\Lambda$. It is positive, and we clean up, a contradiction. So
\begin{equation}\label{everyten}
\text{every transversal of $\cJ_Q$ with $10$ points contains $x$.}
\end{equation}

Suppose that $y>x$ and $h(y)=1$. As in \eqref{threeedges} $I(x,y)\ge3$ and $A(y)\le1$. If $z,e$ are the last two points of a six-cup and $e<y$, then $[z,e,y]=+$, against nonextension. So all ends are $\ge y$. We claim:
\begin{equation}\label{differ}
\begin{gathered}
\text{if $e<f$ are ends, $R(e)$ is positive and $[x,j,f]=+$ for all $j$ with $x<j<f$,}\\
\text{then $R(e)\le R(f)$ does not hold.}
\end{gathered}
\end{equation}
Indeed $y\le e<f$ and $[x,y,f]=[x,e,f]=+$, so $O(e,f)\le2$ by the mixed chord rule, and we use Lemma~\ref{equal}. The assumption on $x$ and $f$ holds if a six-cup runs from $x$ to $f$, and if $x$ is the first and $f$ the last live point of a family that lies below its chord.

\emph{Four payments.} Let $J_0=\cJ_Q$. We construct a protected run $J_0,\dots,J_4$ with payments $d_1>d_2>d_3>d_4$ on the right such that $\tau(J_i)=10-i$. Suppose that we have $J_i$ for some $i\le3$. If $x$ is not live for $J_i$, then a transversal of $J_i$ with $10-i$ live points and the $i$ payments contradict \eqref{everyten}. The payments are not $x$, because ends are $\ge y$. So $x$ is live, and it is the first live point, because all starts are positive. It is obstructed by $y$. So by Propositions~\ref{chordseven} and~\ref{protected} the last live point is protected. We pay it, and $\tau(J_{i+1})\ge\tau(J_i)-1$. By Proposition~\ref{ten} there is equality. In the same way $x$ is live for $J_4$.

\emph{A larger family.} Let $G$ consist of the members of $J_4$ and of all six-cups of $Q$ that start at $r$, have a positive end label and avoid $d_1,\dots,d_4$. If $S_G$ is a transversal of $G$, then $S_G$, the four payments and the six points of $\Lambda\setminus\{r\}$ form a transversal of $Q$. Indeed a six-cup that avoids the ten points is in $J_4$, or it is not in $\cJ_Q$ and hence starts at $r$ and is in $G$. So $\tau(G)\ge7$. On the other hand $\{r\}$ and a transversal of $J_4$ with $6$ points meet all members of $G$. So $\tau(G)=7$. Let $S_G$ be a transversal of $G$ with $7$ points. Then the $17$ points above are a transversal of $Q$ with $\tau(Q)$ points. It contains all points before $x$, because $r$ comes after $x$. So as above
\begin{equation}\label{everyseven}
\text{every transversal of $G$ with $7$ points contains $x$.}
\end{equation}
As $r>x$ and $x$ is live for $J_4$, $x$ is the first live point of $G$. Let $S_G$ be a transversal with $7$ points. If all private cups of $x$ had the same last point $e$, we could replace $x$ by $e$, against \eqref{everyseven}. So members of $G$ run from $x$ to at least two different last points.

\emph{At most two end labels occur in $G$.} The labels $R(d_1),\dots,R(d_4)$ are different, because the payments are removable. We claim that none of them occurs in $G$. Let $e$ be the last point of a member $K$ of $G$ and suppose $R(e)=R(d_i)$. We have $e\ne d_i$. If $K\in J_4$, this contradicts that $d_i$ was removable. So $K$ starts at $r$. If $e<d_i$, \eqref{differ} with $f=d_i$ gives a contradiction, because $J_{i-1}$ lies below its chord, from $x$ to $d_i$. If $e>d_i$, we consider the family $J_{i-1}\cup\{K\}$. Its cost is at least $7$, so it lies below its chord by Proposition~\ref{chordseven}. Its first live point is $x$, and its last one is $e$. This contradicts \eqref{differ} for the ends $d_i<e$. As all end labels of members of $G$ are positive, at most two occur.

\emph{The contradiction.} Let $z$ be the last live point of $G$, and let $G'$ be the family of the members of $G$ that avoid $z$. By Proposition~\ref{chordseven} $G$ lies below its chord. By \eqref{differ} no other last point of a member of $G$ has the label $R(z)$. So all last points of members of $G'$ have the same label. We have $\tau(G')\ge6$. As members of $G$ run from $x$ to two different last points, $x$ is live for $G'$, and it is the first live point. If $\tau(G')\ge7$, then $G'$ lies below its chord, and by \eqref{differ} all its members have the same last point, a contradiction. So $\tau(G')=6$. Let $S_{G'}$ be a transversal of $G'$ with $6$ points. Then $S_{G'}\cup\{z\}$ is a transversal of $G$ with $7$ points, and by \eqref{everyseven} $x\in S_{G'}$. Again two private cups of $x$, now in $G'$ and for $S_{G'}$, have different last points $e<f$, since otherwise we could replace $x$. Both start at $x$. As $R(e)=R(f)$, this contradicts \eqref{differ}.
\end{proof}
All four payments are made at a cost of at least $7$. A fifth protected payment is not used, since the cost may be $6$ then.

\subsection*{One low point is free}
Let $F$ be the family of all six-cups of $Y$ that avoid $A$. Its cost is at least $16$. By Proposition~\ref{rcommon}(i) all points of $Y$ up to $H$ are in $D_B$, so all ends of $Y$ come after $H$. If a member of $F$ starts at a point $s\ne B$ before $H$, then by Lemma~\ref{across}
\begin{equation}\label{acrossf}
s\in\{b,p\}\quad\text{and its second point is in $W$.}
\end{equation}

\begin{lemma}\label{shape}
\begin{enumerate}
\item[(i)] If $p$ is the third point of $X$, then $X$ begins with $B,b,p,q,H$.
\item[(ii)] A member of $F$ starts at $B$, or at $H$, or after $H$ in $Y$, or, if $p$ is the fourth point of $X$, at $b$ or $p$.
\item[(iii)] Let $\lambda=b$ if $p$ is the third point and $\lambda=w$ if it is the fourth. Then $\lambda$ is low in $Y$, and every six-cup of $Y$ that starts at $\lambda$ contains $A$. For every transversal $S'$ of $\cJ_Y$ the set $S'\cup(Z_Y\setminus\{\lambda\})$ is a transversal of $Y$. In particular $\tau(\cJ_Y)=10$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $p$ be the third point, and let $v$ be the low point of $Y$ of height $2$. The points before $p$ are $B$ and $b$, and $p$ and $q$ are positive in $Y$. Suppose that $v$ comes before $H$ in $Y$. By Proposition~\ref{rcommon}(ii) it does not lie between $q$ and $H$. So $p<_Yv<_Yq$. By \eqref{acrossf} no member of $F$ starts at $v$. We use Lemma~\ref{compulsory} for $Y$ with $\Lambda=Z_Y\setminus\{v\}$, $x=p$, and for $r$ the low point of $Y$ of height $3$. By Proposition~\ref{rcommon}(ii) $r$ comes after $H$ and so after $p$. The points $B$ and $b$ are in $\Lambda$. A six-cup that is not in $\cJ_Y$ starts at a low point of height at most $3$ or ends at a right-low point with $g\le3$. The latter are all in $\Lambda\setminus\{r\}$. So a six-cup of $Y$ that avoids $\Lambda\setminus\{r\}$ and is not in $\cJ_Y$ has a positive end label and starts at $v$ or at $r$. It does not contain $A$, which is in $\Lambda\setminus\{r\}$. So it starts at $r$. In the same way, if $S'$ is a transversal of $\cJ_Y$, a six-cup that avoids $S'\cup\Lambda$ would start at $v$ and avoid $A$, which is impossible. So all assumptions hold. By Lemma~\ref{compulsory} no point after $p$ has height $1$ in $Y$. But all pairs before $q$ turn positively into $q$ in $Y$, so $h_Y(q)=1$, a contradiction.

So $v$ does not come before $H$. Let $N$ be the set of points before $H$ in $Y$, which are also those before $H$ in $X$. If there were a three-cap of $Y$ in $N$, all later low points of $Y$ would have height at least $3$, a contradiction. So $N$ is a cup of $Y$ and a cap of $X$, and all points of $N$ are low in $X$. As $H$ is the fifth low point, $N=\{B,b,p,q\}$.

(ii) Let a member of $F$ start at $s\neq B$ with $s<_YH$. By \eqref{acrossf} $s\in\{b,p\}$, and its second point $t$ is in $W$. If $p$ is the third point, $W=\{B,b,p\}$ by (i). Then $s=b$ and $t=p$. But $[B,b,t]_Y=-$ by nonextension and $[B,b,p]_Y=+$, a contradiction.

(iii) By Lemma~\ref{wfacts}(iii) $\lambda$ is low in $Y$, with height $1$ or $2$. By (ii) no member of $F$ starts at $\lambda$. This is the second claim. A six-cup that avoids $S'\cup(Z_Y\setminus\{\lambda\})$ is not in $\cJ_Y$, so it starts at $\lambda$ and contains $A\in Z_Y$, a contradiction. As $|Z_Y|=8$, we get $17\le\tau(\cJ_Y)+7$, and $\tau(\cJ_Y)\le10$ by Proposition~\ref{ten}.
\end{proof}

\begin{lemma}\label{nolateu}
If $P$ is the fourth point of $V$, no point $S$ after $u$ in $V$ has $h_V(S)=1$.
\end{lemma}
\begin{proof}
We use Lemma~\ref{compulsory} for $V$ with $\Lambda=Z_V\setminus\{\lambda\}$, $x=u$ and $r=P$. We have $Z_V=Z_Y$ and $\cJ_V=\cJ_Y$. So by Lemma~\ref{shape}(iii) the assumption on $\Lambda$ holds. By Lemma~\ref{wfacts}, rotated, $A,a$ are low and $u$ is positive in $V$, and $P$ is the low point of $V$ of height $2$. The points $A$ and $a$ are in $\Lambda$, because $\lambda$ is one of the last three points of $V$. Let $\Omega$ be a six-cup of $V$ that avoids $\Lambda\setminus\{P\}$ and is not in $\cJ_V$. If its last point in $V$ is right-low, it is $\lambda$, because all other right-low points of $V$ with $g\le3$ are in $\Lambda\setminus\{P\}$. Then $\Omega$ is a six-cup of $Y$ that starts at $\lambda$, and it contains $A$, a contradiction. So $\Omega$ has a positive end label in $V$. So its first point is low in $V$, and it is $P$, because the other low points of $V$ with height at most $3$ are in $\Lambda\setminus\{P\}$.
\end{proof}

\subsection*{The moved order}
\begin{lemma}\label{moved}
Delete $A$ from $Y$ and move $H$ to the place immediately before $q$, such that all triples keep their orientations. The result is a signed order $M$. Every member of $F$ is also a six-cup of $M$, with the same order of its points.
\end{lemma}
\begin{proof}
We move $H$ past the points $i$ with $q\le_Yi<_YH$, one at a time. Consider the step from $i,H$ to $H,i$. For every earlier $j$ we have $[j,i,H]=+$ by Lemma~\ref{typesigns}. For a later point $z$ that comes after $H$ in $Y$ we have $[i,H,z]=-$ by Lemma~\ref{upper}(ii), since $z\ne A$. If $H$ has passed $z$, it is the reversal of $[i,z,H]=+$. By Lemma~\ref{swap} with $c=+$ the four-sign rule holds after each step. Suppose that a new six-cap appears. It contains $H$ and $i$. After the step $[H,i,z]=+$ for all later $z$, so $H$ and $i$ are its last two points, and a five-cap ends at $H$. But all pairs before $H$ turn positively into $H$. So there is no six-cap, and by Lemma~\ref{heptagon} for $-\chi$ we have a signed order.

The order and the signs change only for triples that contain $H$ and a point $i$ that $H$ has passed. Suppose that a member of $F$ contains both, and let $e$ be its last point. All ends come after $H$, so $[i,H,e]_Y=+$, against Lemma~\ref{upper}(ii).
\end{proof}
We call the points $i$ with $q\le_Yi<_YH$ \emph{crossed}. The signed order that we get from $Y$ by leaving out $A$ and the crossed points is the same as the one we get from $M$ by leaving out the crossed points. The family $F$ is a family of six-cups in $M$, its cost is at least $16$, and Theorem~\ref{family} and Propositions~\ref{removable}, \ref{protected} and~\ref{fivepayments} may be applied in $M$, because they hold in all signed orders. \emph{In the rest of this section labels and ranks are taken in $M$}, unless the order is indicated.

\begin{lemma}\label{movedchord}
Let $G\subseteq F$ be a family with $\tau(G)\ge7$. Then $G$ has the same first and the same last live point in $Y$ and in $M$, and in $M$ it lies below its chord. If the start and end labels in $M$ of all members of $G$ are positive, one of these two points is protected in $G$, with respect to $M$.
\end{lemma}
\begin{proof}
By Lemma~\ref{shape}(ii) all members of $G$ start at $B$, $b$, $p$, at $H$ or after $H$ in $Y$. Their last points come after $H$ in $Y$. The orders $Y$ and $M$ agree on $W$, $H$ and the points other than $A$ that come after $H$ in $Y$. This gives the first claim. Let $x$ and $y$ be these points. By Proposition~\ref{chordseven} $[x,j,y]_Y=+$ for all $j$ between them in $Y$. Let $j$ be between $x$ and $y$ in $M$. If $j$ is also between them in $Y$, the triple does not contain both $H$ and a crossed point, because $x$ and $y$ are not crossed, $y\neq H$, and $j$ is not crossed if $x=H$. So the sign is the same. Otherwise $x=H$ and $j$ is crossed. Then $[j,H,y]_Y=-$ by Lemma~\ref{upper}(ii), and so $[H,j,y]_M=+$. The last claim is Proposition~\ref{protected} for $M$.
\end{proof}
Here $G$ need not contain all six-cups of $M$ between $x$ and $y$, and $M$ need not have the properties of a normal system. Neither is used in Proposition~\ref{protected}.

\begin{lemma}\label{movedlabels}
\begin{enumerate}
\item[(i)] $H$ and $p$ have start label $11$ in $M$. If a member of $F$ starts after $H$ in $Y$, its start is positive in $M$. The starts of members of $F$ that are low in $M$ are among $B$ and, if $p$ is the fourth point of $X$, $b$.
\item[(ii)] No member of $F$ ends at $K$. The last points of members of $F$ that are right-low in $M$ are among $a,P,Q$, and $u$ if $P$ is the fourth point of $V$.
\item[(iii)] If $P$ is the fourth point of $V$, the end label $11$ does not occur in $F$. More generally, no point $S\neq a,u,A$ that comes after $H$ in $Y$ has $g_M(S)=1$.
\item[(iv)] Let $i\ne A$ come after $H$ in $Y$, and let $A_M(i)\le1$. Then $B,b,p,q,i$ is a cup of $M$. In particular $I_M(p,i)\ge3$ and $I_M(q,i)\ge4$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The points before $H$ in $M$ are those of $W$. All pairs in $W$ turn positively into $H$, and all pairs before $p$ turn positively into $p$. If $s$ comes after $H$ in $Y$ and $s\neq A$, then $[q,H,s]_Y=-$ and $[H,q,s]_M=+$. So $s$ is positive. With Lemma~\ref{shape}(ii) this gives the claim, because $p$ is positive.

(ii) The point $H$ and all crossed points come after $K$ in $V$. So $\rev M$ begins with the points of $V$ after $A$ up to $K$, in the same order and with the same signs. A five-cap of $V$ ends at $K$. So $K$ is not the start of a six-cup of $V$. In $\rev M$ a four-cap still ends at $K$, so the low points of $\rev M$ after $K$ have height at least $4$, and they are not starts of six-cups in $\rev M$. Let $z$ be a point with $Q<_Vz<_VK$. As $A,a,P,Q$ is a cap, $[P,Q,z]_V=-$ would give a five-cap $A,a,P,Q,z$, and $K$ would extend it to a six-cap. So $[P,Q,z]_V=+$, and $z$ is not low in $\rev M$. Let $P<_Vz<_VQ$. If $[a,P,z]_V=-$, then $A,a,P,z$ is a four-cap of $V$ before $Q$, a contradiction. So $[a,P,z]_V=+$, and $z$ is not low in $\rev M$. In particular, if $P$ is the fourth point of $V$, no right-low point of $M$ lies between $P$ and $Q$, or between $Q$ and $K$, and the points $a,u,P,Q$ remain.

(iii) In $\rev M$ the points other than $A$ that come after $H$ in $Y$ are first, then come the crossed points, $H$ and the points of $W$. Let $S$ be a point as in the claim with $g_M(S)=1$. The points before $S$ in $\rev M$ are those before $S$ in $V$ other than $A$, and all pairs of them turn positively into $S$ in $V$. As $A,a,u$ are the first three points of $V$, $S$ comes after $u$ in $V$. From $[A,a,u]_V=[a,u,S]_V=+$ we get $[A,a,S]_V=+$. For $a<_Vi<_VS$ we have $[A,a,S]_V=[a,i,S]_V=+$, and the four signs of $A<a<i<S$ give $[A,i,S]_V=+$. So $h_V(S)=1$, against Lemma~\ref{nolateu}. An end of a member of $F$ comes after $H$ in $Y$. If its end label is $11$, it is right-positive in $M$, so it is not $a$ or $u$.

(iv) As in (i) $[H,q,i]_M=+$, so $I_M(q,i)\ge2$. As $A_M(i)\le1$, $D_M(q,i)=1$, and all pairs $j,q$ turn positively into $i$, in particular $p,q$. As $B,b,p,q$ is a cup of $M$, so is $B,b,p,q,i$.
\end{proof}

\subsection*{Ten points in the moved order}
Let $\cJ'$ be the family of those members of $F$ whose start label and end label in $M$ are positive. It need not contain all six-cups of $M$ with positive labels.

\begin{lemma}\label{pointq}
Let $J_0=\cJ',J_1,\dots,J_t$ be a protected run in $M$.
\begin{enumerate}
\item[(i)] The point $p$ is not a payment on the left. If there is a payment on the left and $s$ is the first one, then $s=H$, or $s$ comes after $H$ in $Y$. All other payments and all live points of $J_t$ come after $H$ in $Y$ then. In particular they are not crossed.
\item[(ii)] If there is a payment on the left, every six-cup of $M$ with positive labels all of whose points are payments or live points of $J_t$ is a member of $\cJ'$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) All starts of members of $\cJ'$ are positive in $M$, so they are $p$, $H$ or points after $H$ in $Y$. Consider the pair $p,H$ in $M$. All pairs before $H$ turn positively into $H$, so $A(H)\le1$. As $p$ is positive in $M$, $[i,j,p]=[j,p,H]=+$ for some $i<j<p$, and $I(p,H)\ge3$. So $p$ is obstructed, and it is not a payment. As $s$ is the first live point of its family, $s=H$ or $s$ comes after $H$ in $Y$. After the payment of $s$ all members start after $s$ in $M$. These starts are not $p$ or $H$, so they come after $H$ in $Y$, and so do all other points of these members. The payments on the right are last points of members of $F$, and these come after $H$ in $Y$.

(ii) By (i) no point of such a six-cup is crossed. So it is a six-cup of $Y$ that avoids $A$, with the same order and signs, and it is in $F$. As its labels in $M$ are positive, it is in $\cJ'$.
\end{proof}

\begin{lemma}\label{tenmoved}
$\tau(\cJ')\le10$.
\end{lemma}
\begin{proof}
Suppose $\tau(\cJ')\ge11$. By Lemma~\ref{movedchord} we can make five protected payments in $M$, at costs of at least $11,10,9,8,7$, and get a protected run $J_0=\cJ',\dots,J_5$ with $\tau(J_5)\ge6$. If there are payments on both sides, the assumption (ii) of Proposition~\ref{fivepayments} holds by Lemma~\ref{pointq}(ii). So the proposition, applied to the order $M$, gives a contradiction.
\end{proof}

\begin{corollary}\label{bothfourth}
$p$ is the fourth point of $X$, and $P$ is the fourth point of $V$. Moreover $\tau(F)=16$ and $\tau(\cJ')=10$. Let $\cR=\{B,b,a,u,P,Q\}$. Each of $B,b$ is the start of a member of $F$, each of $a,u,P,Q$ is the last point of a member of $F$, and every member of $F$ that is not in $\cJ'$ starts at $B$ or $b$ or ends at one of the other four points.
\end{corollary}
\begin{proof}
By Lemma~\ref{movedlabels}(i) and (ii) the members of $F$ that are not in $\cJ'$ start at $B$, or at $b$ if $p$ is fourth, or they end at $a$, $P$, $Q$, or at $u$ if $P$ is fourth. As $\tau(F)\ge16$ and $\tau(\cJ')\le10$, at least six of these points are needed. So $p$ and $P$ are fourth, and none of the six points can be left out.
\end{proof}

\subsection*{The last count for type R}
Now $X$ begins with $B,b,w,p$ and $V$ with $A,a,u,P$. By Lemma~\ref{movedlabels}(iii) the end label $11$ does not occur in $\cJ'$. So at most $11$ labels occur there. As $\tau(\cJ')=10$, by Lemma~\ref{movedchord} we can make four protected payments, at costs of at least $10,9,8,7$, and we get a protected run $J_0=\cJ',\dots,J_4$ in $M$ with $\tau(J_4)\ge6$. There may be no payment on the left or none on the right. We collect the properties that we use for the formulas.

\begin{lemma}\label{movedfacts}
\begin{enumerate}
\item[(i)] $B,b,w$ are the first three points of $M$, and $a,u,P$ are the first three points of $\rev M$. Both triples are caps, and their points are low in $M$ and in $\rev M$, respectively, with heights $0,1,2$. $B$ and $b$ are starts and $a,u,P$ are ends of six-cups of $M$.
\item[(ii)] $p$ and $H$ have the start label $11$ in $M$, and all pairs before them turn positively into them. We have $w<p<H$ in $M$.
\item[(iii)] All payments and all live points of $J_4$ come before $P$ in $M$. If there are payments on the left, the first one is $H$ or comes after $H$ in $Y$, and all other payments and all live points of $J_4$ come after $H$ in $Y$. If there is none, all payments and all last points of members of $J_4$ come after $H$ in $Y$, and all members of $J_4$ start at $p$, at $H$ or after $H$ in $Y$.
\item[(iv)] Let $i$ be a point that comes after $H$ in $Y$ and before $P$ in $M$. Then $g_M(i)\ge2$. If $R_M(i)=21$, then in $\rev M$ every pair before $i$ turns positively into $i$ except for the pair $a,u$, which turns negatively.
\item[(v)] Let $\lambda\in\{B,b\}$, let $p',e$ be the last two points of a six-cup of $M$, and suppose that $e$ is the last point of a member of $J_4$. Then $[\lambda,p',e]_M=+$. Let $\lambda\in\{a,u,P\}$, let $s,t$ be the first two points of a six-cup of $M$, and suppose that $s$ is the start of a member of $J_4$. Then $[s,t,\lambda]_M=+$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The beginning of $M$ is that of $Y$, and the beginning of $\rev M$ is that of $V$ without $A$. The points $B,b,w$ are a cup of $X$ by Lemma~\ref{wfacts}(ii), so a cap of $Y$, and $a,u,P$ is a cap of $V$ because $P$ is low in $V$. The last claim is contained in Corollary~\ref{bothfourth}.

(ii) is Lemma~\ref{movedlabels}(i) with the construction of $M$.

(iii) All last points of members of $\cJ'$ are right-positive in $M$, so they are not $a$, $u$ or $P$, which are the first three points of $\rev M$. The payments and the live points lie on members of $\cJ'$, so none of them comes after all these last points. This gives the first claim. The other ones are Lemmas~\ref{pointq}(i) and~\ref{shape}(ii).

(iv) As $i$ comes before $P$ in $M$, it is not $A$, $a$ or $u$, and it is not the last point of $M$. So Lemma~\ref{movedlabels}(iii) gives $g_M(i)\ge2$. Let $R_M(i)=21$. We work in $\rev M$ with heights $h$ and ranks of $\rev M$. Let $i'<j<i$ with $j$ after $u$ and suppose $[i',j,i]=-$. Then $D(j,i)\ge2$. The second digit of $i$ is $1$, so $I(j,i)=1$, and all pairs $i'',j$ with $i''<j$ turn negatively into $i$. The point $j$ comes after $i$ in $Y$ and so after $H$, and $j\neq a,u$. So $h(j)\ge2$ by Lemma~\ref{movedlabels}(iii). A three-cap that ends at $j$ can be extended by $i$, so $h(i)\ge3$, a contradiction. As $h(i)=2$, there is a negative turn into $i$, and only the pair $a,u$ is left.

(v) For $\lambda\in\cR$ let $G_\lambda$ be the union of $J_4$ and the family of all members of $F$ that start at $\lambda$, if $\lambda\in\{B,b\}$, or end at $\lambda$, if $\lambda\in\{a,u,P,Q\}$. Members that contain earlier payments are included here. A transversal of $G_\lambda$, the four payments and the five points of $\cR\setminus\{\lambda\}$ meet all members of $F$ by Corollary~\ref{bothfourth}. So $\tau(G_\lambda)\ge16-4-5=7$, and by Lemma~\ref{movedchord} $G_\lambda$ lies below its chord in $M$. Let $\lambda\in\{B,b\}$. By Corollary~\ref{bothfourth} some member of $G_\lambda$ starts at $\lambda$. The other members of $G_\lambda$ start at positive points, which come after $\lambda$. So $\lambda$ is the first live point of $G_\lambda$. Let $y$ be the last one. If $e=y$, the claim is the chord property of $G_\lambda$. Otherwise $e<y$, $[\lambda,e,y]=+$, and $[p',e,y]=-$ by nonextension. The four signs of $\lambda<p'<e<y$ give $[\lambda,p',e]=+$. For $\lambda\in\{a,u,P\}$ we argue in the same way in $\rev M$.
\end{proof}

\begin{proposition}[formulas 112 to 197]\label{fourmoved}
There is no protected run $J_0,\dots,J_4$ as above.
\end{proposition}
The proof is in Section~\ref{formulas}. This proves Theorem~\ref{noright}. There is no slack here: the cost before the fourth payment may be exactly $7$.

\section{Type L at all corners}\label{left}

By Theorem~\ref{noright} all three corners have type L. So by Proposition~\ref{lsecond} and rotation, $H_B$ is the second or third point of $V$, $H_A$ is the second or third point of $T$, and $H_C$ is the second or third point of $X$.

\begin{lemma}\label{pieces}
$H_B\notin D_B$. The opening $D_B$ does not begin with a five-cap of $X$, and the piece at $B$ contains no four-cup of $X$. It contains exactly four low points of $X$, namely $B,b,p,q$. The rotated statements hold for $T$ at $C$ and for $V$ at $A$.
\end{lemma}
\begin{proof}
$H_B$ is one of the last three points of $Y$, and by \eqref{hopt} it is one of the first eighteen points of $X$. Points of $D_B$ have the same place in both orders, and $n\ge45$. So $H_B\notin D_B$. The points of a five-cap at the beginning of $X$ are low, and the fifth one is $H_B$. The last claim follows from the first. Suppose that the piece at $B$ contains a four-cup of $X$. It is a four-cap of $Y$. As $|Z_Y|=8$, $Y$ has a low point $y$ of height $3$, and it does not come after this four-cap. So it is in the piece. All pairs before $y$ turn positively into $y$ in $X$. A four-cap of $Y$ ends at $y$, so its third point is positive in $X$ and comes before $y$. The low point $H_B$ of height $4$ does not come before $y$. So $y$ is a witness for $X$. But the corner $C$ sends a witness to $\rev X$. This contradicts Corollary~\ref{witness}(iii).
\end{proof}

\subsection*{Private cups at a low point}
Let $S^+$ and $\ell$ be as in Section~\ref{pivot}. Let $s$ be the low point of $Y$ with height $3$.

\begin{lemma}\label{privates}
There is a six-cup $R_B=(s,f,g,d,e,v)$ of $Y$ with the following properties.
\begin{enumerate}
\item[(i)] All six points come after the piece at $B$ in $X$ and in $Y$, and none of them is a corner. In $V$ they are at or after $H_A$.
\item[(ii)] In $X$ we have $s<f<g$ and $[s,f,g]_X=-$, and all pairs in the piece at $B$ turn positively into $s$.
\item[(iii)] In $T$ we have $C<g<f<s<H_C$, with $[C,g,f]_T=[C,f,s]_T=-$ and $[g,f,s]_T=+$.
\end{enumerate}
\end{lemma}
\begin{proof}
A four-cap of $Y$ ends at $s$. By Lemma~\ref{pieces} there is none in the piece at $B$. So $s$ comes after this piece. The point $\ell\le_Yq$ is in the piece. By Proposition~\ref{omitp}(ii) there is a six-cup $R_B$ of $Y$ that starts at $s$ and meets $S^+$ only in $s$.

(i) We have $A\in Z_Y\subseteq S^+$ and $A\neq s$, because $A$ is right-low in $Y$ and $s$ is a start. So the cup avoids $A$. Its points come after the piece in $Y$, so also in $X$, and they are not $B$. $C$ is not in $Y$. The points of $V$ before $H_A$ are in $S^+$. So the points of $R_B$ other than $s$ are at or after $H_A$ in $V$, and $s$ is after them in $V$.

(ii) By nonextension $[B,s,f]_Y=-$. As $[B,s,A]_Y=+$, the four signs of $B<s<f<A$ give $[s,f,A]_Y=+$, that is, $s<_Xf$. If $g<_Xf$, then $[f,g,A]_Y=-$. We have $\ell<_Xf$ and so $[\ell,f,A]_Y=+$, and the four signs of $\ell<f<g<A$ give $[\ell,f,g]_Y=+$. Then $\ell,f,g,d,e,v$ is a six-cup of $Y$ that does not meet $S^+$, a contradiction. So $f<_Xg$, and in the same way $[\ell,f,g]_Y=-$. The three names $s,f,g$ have the same order in $X$ and $Y$, so $[s,f,g]_X=-$. As $s$ is low in $Y$, the pairs in the piece turn negatively into $s$ in $Y$ and positively in $X$.

(iii) From $[B,s,f]_Y=-$ we get $f<_Ts$ by \eqref{readrv}. We have $[B,\ell,s]_Y=-$, since $s$ is low, and $[\ell,s,f]_Y=-$ by nonextension. So all four signs of $B<\ell<s<f$ are negative, and $[B,\ell,f]_Y=-$. With $[\ell,f,g]_Y=-$ the four signs of $B<\ell<f<g$ give $[B,f,g]_Y=-$, so $g<_Tf$. The point $H_C$ is the second or third point of $X$, so it is in the piece at $B$ and not $B$. As $s$ is low in $Y$, $[B,H_C,s]_Y=-$ and $[B,H_C,s]_X=+$, so $s<_TH_C$. In $V$ we have $g<f<s$, because $s<f<g$ in $Y$. So $[C,g,f]_T=[C,f,s]_T=-$ by \eqref{readt}. Finally $[s,f,g]_Y=+$ means $\chi(s,f,g)=-$, so $\chi(g,f,s)=+$. This is $[g,f,s]_T$.
\end{proof}
By rotation we get six-cups $R_C$ and $R_A$ with the corresponding properties. The three cups may have common points.

\subsection*{All openings have at least six points}
\begin{proposition}\label{sixlong}
$m_A,m_B,m_C\ge6$.
\end{proposition}
\begin{proof}
By rotation suppose $m_C\le5$. By Lemma~\ref{pieces}, rotated, $D_C$ contains exactly four low points of $T$, and $H_C\notin D_C$. By \eqref{hopt}, rotated, there is a transversal $S$ of $T$ with $17=\tau(T)$ points that contains $A$ and whose first omitted point is $H_C$. So $D_C\subseteq S$. As $S$ has the least possible size, there is a six-cup $K$ of $T$ that meets $S$ only in $A$. It ends at $A$, and it avoids $D_C$.

Let $U$ be the first point of $T$ outside $D_C$, and $J$ the first point of $\rev X$ outside $D_C$. We use Section~\ref{short} for the order $T$ at the corner $C$. The six-cup $K$ ends at $A$, which is after $J$ in $T$, because $J$ is interior. So $T$ is not on the left at $C$, and it is on the right. By Lemma~\ref{rightside} $U$ is the last point of a five-cap of $T$, so it is not a start.

\emph{$U=H_C$.} Otherwise $U$ comes before $H_C$ in $T$. The four low points of $T$ before $H_C$ are in $D_C$, so $U$ is positive in $T$. By Lemma~\ref{twoprivate} for $S$ and $H_C$ the point $U$ is the start of a six-cup, a contradiction.

By Lemma~\ref{privates}(iii) $C<_Tg<_Tf<_Ts<_TH_C=U$. So $s\in D_C$. We have $[g,f,s]_T=+$ and $[C,f,s]_T=-$. So $I_T(f,s)\ge2$ and $D_T(f,s)\ge2$, and hence $A_T(s)\ge2$.

\emph{The first positive point.} Let $r$ be the first positive point of $T$. Then $r\le_Ts$ and $r\in D_C$. The points before $r$ are low in $T$, so they are a cap of $T$ and a cup of $\rev X$. As $r$ is positive in $T$, a three-cap of $\rev X$ ends at $r$. So low points of $\rev X$ after $r$ have height at least $3$, and those before $r$ have height at most $1$. By Theorem~\ref{cycle} $|Z_X|=8$, so there is a low point of $\rev X$ of height $2$. It is $r$. As $r$ is low in $\rev X$, all pairs before $r$ turn positively into $r$ in $T$, and $A_T(r)\le1$. So $r\ne s$.

So $D_C$ contains four low points of $T$ and the two positive points $r$ and $s$, and $m_C\ge6$, a contradiction.
\end{proof}

\subsection*{A corner with \texorpdfstring{$H$}{H} in the second place}
For $D\in\{A,B,C\}$ let $\delta_D=1$ if $H_D$ is the second point of the piece in which it lies, and $\delta_D=2$ if it is the third. Here $H_B$ lies in the piece at $A$, $H_C$ in the piece at $B$, and $H_A$ in the piece at $C$.

\begin{lemma}\label{seconds}
Let $\delta_B=1$. Then $V$ begins with $A,H_B,P,Q,r$, where $A,H_B,P,Q$ are the four low points of $V$ in the piece and all pairs before $r$ turn positively into $r$ in $V$. In $X$ we have $r<H_B<P<Q$ and
\[
O_X(r,H_B)=O_X(r,P)=5,\qquad O_X(P,Q)=4 ,
\]
and there is a six-cup $r,P,Q,c,d,e$ of $X$ that does not contain $C$. The rotated statements hold for the piece at $B$ if $\delta_C=1$, and for the piece at $C$ if $\delta_A=1$.
\end{lemma}
\begin{proof}
Write $H=H_B$. As $h_V(H)=1$ and $H$ is the second point of $V$, the low points of $V$ in the piece are $A,H,P,Q$ for some $P,Q$. By Lemma~\ref{pieces} the first five points of $V$ are not all low. Let $r$ be the first positive point. It is the third, fourth or fifth point.

\emph{All pairs before $r$ turn positively into $r$ in $V$.} By Proposition~\ref{sixlong} the first six points of $V$ are in $D_A$. The points before $r$ are low, so they are a cap of $V$ and a cup of $\rev T$. As $r$ is positive in $V$, a three-cap of $\rev T$ ends at $r$. So low points of $\rev T$ after $r$ have height at least $3$, and those before $r$ have height at most $1$. As $|Z_T|=8$, there is a low point of $\rev T$ with height $2$. So it is $r$. As $r$ is low in $\rev T$, the claim follows.

\emph{In $X$ we have $q<r<H$, and $[p,q,j]_X=+$ for $q<_Xj<_XH$.} The point $r$ is one of the first five points of $V$. By \eqref{hopt} and since $H_B\notin D_B$, $D_B$ has at most $17$ points, and they are the last points of $V$. So $r\notin D_B$. Hence $q<_Xr$, since $q\in D_B$. From $[A,H,r]_V=+$ and \eqref{readv} we get $r<_XH$. If $[p,q,j]_X=-$ with $q<j<H$, then $B,b,p,q,j,H$ is a six-cap, because $q$ and $H$ are low.

\emph{No six-cup of $V$ that ends at $p$ starts at $r$ or after $r$ in $V$.} Let $j$ be the start of one, $r\le_Vj$. If $j\in D_B$, the six-cup lies inside $D_B$, against \eqref{nosix}. So $j<_Vq$ and $q<_Xj$. If $j<_XH$, then $[p,q,j]_X=+$. Otherwise $q<_Xr<_XH<_Xj$, because $H<_Vr$ and so $j\ne H$. From $r<_Vq$ and $r<_Vj$ we get $[q,r,C]_X=+$ and $[r,j,C]_X=-$. The four signs of $q<r<j<C$ give $[q,r,j]_X=+$. With $[p,q,r]_X=+$ the four signs of $p<q<r<j$ give $[p,q,j]_X=+$ in this case too. But $j<_Vq<_Vp$, and the chord property in $V$ gives $\chi(j,q,p)=+$, that is, $[p,q,j]_X=-$, a contradiction.

\emph{Private cups at $r$.} Take the transversal of $X$ in \eqref{hopt}. Its first omitted point is $H$. The point $r$ comes before $H$ and after $B,b,p,q$, so it is positive in $X$. By Lemma~\ref{twoprivate} there are private cups of $r$ with different second points. They start at $r$, their other points are at or after $H$, and they do not contain $C$. Let $r,t,a,c,d,e$ be one of them. By nonextension $[B,r,t]_X=-$, and $[B,r,C]_X=+$ gives $[r,t,C]_X=+$. So $t<_Vr$. If $a<_Vt$, then $a,t$ is a pair before $r$ and $\chi(a,t,r)=+$. But $\chi(r,t,a)=+$, a contradiction. So $t<_Va$ and $[t,a,C]_X=-$. The four signs of $t<a<c<C$ give $[a,c,C]_X=-$, and in the same way we get $a<_Vc<_Vd<_Ve$. All these points come at or after $H\notin D_B$ in $X$. So they are not in $D_B$, and they come before $q$ and $p$ in $V$. We have $[p,d,C]_X=+$ and $[d,e,C]_X=-$, and the four signs of $p<d<e<C$ give $[p,d,e]_X=+$. So $\chi(d,e,p)=+$, and $t,a,c,d,e,p$ is a six-cup of $V$.

Suppose $r<_Va$. We have $[A,t,r]_V=+$, and $[A,t,a]_V=-$ by nonextension. The four signs of $A<t<r<a$ give $[t,r,a]_V=-$. So $r$ can replace $t$, and there is a six-cup of $V$ from $r$ to $p$, a contradiction. Hence $A<t<a<r$ in $V$.

So $t$ and $a$ are interior names before $r$ in $V$. There are at most three such names, since $r$ is at most the fifth point, and they are low, so they are among $H,P,Q$. As two different points $t$ occur, and $t$ is not the last of these names, there are three of them. So $V$ begins with $A,H,P,Q,r$. There is a private cup with $t=P$, and then $a=Q$. There is another one with $t=H$. As $A,H,P$ and $A,P,Q$ are caps of $V$, $H<_XP<_XQ$. The two cups give $O_X(r,P)=O_X(r,H)=5$ and $O_X(P,Q)\ge4$. As $[r,P,Q]_X=+$, $I_X(P,Q)\ge2$, and so $O_X(P,Q)=4$ by \eqref{sums}.
\end{proof}

\subsection*{Six points at each corner and the four cases}
At the corner $B$ we choose six points of the piece: the four low points of $X$ in the piece and the first two positive points of $X$ in the piece. They exist by Lemma~\ref{pieces} and Proposition~\ref{sixlong}. We take them in the order of $X$ and call this list $E_B$. The lists $E_C$, for $T$, and $E_A$, for $V$, are defined by rotation.

\begin{lemma}\label{sixchosen}
\begin{enumerate}
\item[(i)] The three lists are pairwise disjoint. If $i<j$ are in $E_B$, then $I_X(i,j)\le2$. A point $j\in E_B$ is low in $X$ if and only if $[i,i',j]_X=-$ for all $i<i'<j$ in $E_B$, and exactly four points of $E_B$ are low.
\item[(ii)] The point $H_C$ is the second point of $E_B$ if $\delta_C=1$ and the third one if $\delta_C=2$. All pairs before $H_C$ in $X$ turn positively into $H_C$.
\item[(iii)] If $\delta_C=1$, then $E_B$ consists of the first six points of $X$, the third and the fourth point are low, and all pairs of the first four points turn positively into the fifth.
\end{enumerate}
The rotated statements also hold.
\end{lemma}
\begin{proof}
(i) The pieces are disjoint because $n\ge45$. A four-cup of $X$ that ends in the piece lies in the piece, since the piece is a beginning of $X$. By Lemma~\ref{pieces} there is none. A low point turns negatively from all pairs. If $j$ is one of the two positive points, all points of the piece before $j$ are low or are the other positive point, so they all belong to $E_B$. So a pair that turns positively into $j$ consists of points of $E_B$.

(ii) By Lemma~\ref{typesigns}, rotated, $h_X(H_C)=1$, and all pairs before $H_C$ turn positively. If $\delta_C=1$, $H_C$ is the second point of $X$ and low. The first two points of $X$ are in $E_B$. If $\delta_C=2$, $H_C$ is the third point of $X$, and it is the first positive one.

(iii) By Lemma~\ref{seconds}, rotated, the first four points of $X$ are low and the fifth one is positive, and all pairs before it turn positively into it. The sixth point of $X$ is in the piece. It is positive, because there are only four low points in the piece. So the first six points are those of $E_B$.
\end{proof}

A rotation permutes $\delta_A,\delta_B,\delta_C$ cyclically. So up to rotation the word $\delta_A\delta_B\delta_C$ is
\[
111,\quad112,\quad122\quad\text{or}\quad222 ,
\]
because the eight words of length $3$ form cyclic classes with $1,3,3$ and $1$ members.

\begin{proposition}[formulas 108 to 111]\label{fourcases}
None of the four cases is possible.
\end{proposition}
The proof is in Section~\ref{formulas}.

\begin{proof}[Proof of Theorems~\textup{\ref{main}} and~\textup{\ref{general}}]
If there is an admissible system, there is a normal one, and by Theorem~\ref{cycle} and a reflection there is a normal one in which the corners $B$, $C$, $A$ send witnesses to $\rV,\rev X,\rev T$. By Theorem~\ref{noright} all corners have type L, and one of the four cases holds. This contradicts Proposition~\ref{fourcases}. So there is no admissible system. By the reduction in Section~\ref{three} this proves Theorem~\ref{general}. Theorem~\ref{main} is the case $b=42$, by Theorem~\ref{ft:main}.
\end{proof}

\section{The formulas}\label{formulas}

In this section we prove Propositions~\ref{oneside} to~\ref{removable}, \ref{fivepayments}, \ref{fourmoved} and~\ref{fourcases}. In each case we suppose that the statement is false, choose names for some points, and describe the situation by a propositional formula. We go through the programs that write the formulas and give the reason why every clause is true. The formulas are unsatisfiable, and this proves the propositions. The description is meant to be complete enough for a reader who wants to write other programs. Such a reader may leave out clauses, use other variables, or choose the paths in a simpler way. A refutation of a formula with fewer clauses proves at least as much. The program names are those of this paper. Tables~\ref{ledgerone} and~\ref{ledgertwo} list the $197$ formulas. Table~\ref{overview} says which situation each group excludes. Formula $4$ is not used, because formula $14$ gives a better bound for the cost. It is kept so that the numbers agree with those of the programs. So the proof uses $196$ of the $197$ formulas.

\begin{table}[!ht]
\centering\small
\begin{tabular}{@{}lp{.63\textwidth}l@{}}
\toprule
formulas & excluded situation & used for\\
\midrule
1--3 & six-cups strictly on both sides of an inner upper point with total cost $7$ & Prop.~\ref{twosides}\\
4 & eleven disjoint last pairs of six-cups before $H$, where $H,u,v$ is a cap & not used\\
5, 6 & $3$ paths before and $2$ paths after a six-cup, with the assumptions (i) to (iii) & Prop.~\ref{middle}\\
7 & $6$ paths before a six-cup from $h$ and a negative turn $h,u,j$ & Prop.~\ref{obstruction}\\
8--12 & $l$ paths before $H$ and $7-l$ paths at or after $H$, for $l=1,\dots,5$ & Prop.~\ref{closedside}\\
13 & $7$ paths under a chord, neither end of the chord removable & Prop.~\ref{removable}\\
14 & $7$ paths before $H$, where $H,u,v$ is a cap & Prop.~\ref{oneside}\\
15--107 & five payments with one of $63$ pairs of lists of labels, then cost $6$ & Prop.~\ref{fivepayments}\\
108--111 & type L at all corners, one formula for each word $111$, $112$, $122$, $222$ & Prop.~\ref{fourcases}\\
112--197 & four payments in the moved order with one of $78$ pairs of lists, then cost $6$ & Prop.~\ref{fourmoved}\\
\bottomrule
\end{tabular}
\medskip
\caption{The situations that are excluded by the formulas, in short form. The exact assumptions are those of the propositions.}\label{overview}
\end{table}

\subsection{Meaning of the variables}\label{meaning}
Every name stands for a point of the signed order $Q$. Only in the formulas $108$ to $111$ the names stand for names of a system. There the clauses are written for each view, $Q$ is this view, and its own corner is left out. Different names may stand for the same point unless we say otherwise. Ranks, labels, starts and ends are those of $Q$, so chains may use points that have no name. Variables describe the order and the equality of names, the sign of three names, which is true by convention if two of them coincide, and, for names $i,j$ and a number $r$, the statement ``$i<j$ and $I(i,j)\ge r$'' and the same for $D,O,W$. An upper bound for a rank in the lists below is the negation of such a statement, so it is also true if $i<j$ does not hold. Further variables say that there is a chain with four or five points of a given sign in which certain points at its ends are prescribed, or a six-cup with prescribed ends. In the formulas $15$ to $107$ and $112$ to $197$ the variables for chains speak only about chains whose points all have names. Truth values that are known in advance are inserted as constants. A program may leave out clauses that would be true. This only makes the formula weaker. So we have to give reasons only for the clauses that are present.

The following clauses occur in the formulas. In the formulas $5$ to $12$ the clauses for the ranks of equal names, the last two inequalities of (G3) for each sign and the last sentence of (G5) are left out. This only makes these formulas weaker. The clauses are the groups (G1) to (G7) of \cite[Section~20]{J}, where they are given in more detail, and they hold in every signed order.
\begin{enumerate}
\item[(G1)] $<$ is a strict order, for two names exactly one of $i<j$, $i=j$, $j<i$ holds, and equal names have the same signs and ranks.
\item[(G2)] The ranks are monotone in $r$ and satisfy \eqref{sums}, $I,O\le5$ and $D,W\le4$.
\item[(G3)] The inequalities \eqref{grow}, for both signs.
\item[(G4)] The four-sign rule.
\item[(G5)] One more turn with the right sign at the end of a shorter chain gives a four-chain, a five-cup or a six-cup. In formula $14$ this is also written for five-caps. The last edge of a chain with $k$ points has rank at least $k-1$.
\item[(G6)] Two chains of opposite sign with four and five points do not have the same ends, by (S2).
\item[(G7)] Under a six-cup from $i$ to $k$ we have $[i,j,k]=+$ for $i<j<k$.
\end{enumerate}
All of them remain true if the variables for chains are restricted to chains of named points, because all these clauses only extend chains of named points by a named point, or exclude something that is excluded for all chains.

If a name is known to be a start $s$, nonextension and $h(s)\le3$ give $W(i,s)\ge2$ and $D(i,s)\le3$ for all $i<s$. If it is known to be an end $e$, we have $D(e,j)\ge2$ and $W(e,j)\le3$ for $j>e$. We call these the \emph{end rules}.

\smallskip\noindent\textbf{Cells.} In the formulas $1$--$3$, $13$, $15$--$107$ and $112$--$197$ there are variables $\pi(i;r,m)$ and $\pi'(i;r,m)$ for $1\le r\le5$ and $1\le m\le4$. The first one means that there is a point $w<i$ of $Q$ with $I(w,i)\ge r$ and $D(w,i)\ge m$, and the second one that there is a point $w>i$ with $O(i,w)\ge r$ and $W(i,w)\ge m$. The labels are determined by them: for a start $s$ and $1\le k\le4$ the first digit is at least $k$ if and only if $\pi(s;1,k)$, and the second one is at least $k$ if and only if $\pi(s;2,k)$. They satisfy the following clauses:
\begin{enumerate}
\item[(D1)] $\pi$ is monotone in $r$ and in $m$, equal names have the same cells, and $I(i,j)\ge r$, $D(i,j)\ge m$ imply $\pi(j;r,m)$.
\item[(D2)] If $\pi(i;r,m)$ and $i<j$, then $I(i,j)\ge r+1$ or $D(i,j)\ge m+1$. This depends on the sign of $w,i,j$. If $I(i,j)\ge r+1$, then $\pi(i;r,1)$, and if $D(i,j)\ge m+1$, then $\pi(i;1,m)$. For this take the last but one edge of a longest chain.
\item[(D3)] $\pi(i;r,m)$ and $\pi'(i;6-r,5-m)$ do not both hold. If $w<i<z$ are the points in question, then $I(i,z)+O(i,z)\ge7$ if $[w,i,z]=+$, and $D(i,z)+W(i,z)\ge6$ if $[w,i,z]=-$.
\item[(D4)] For a start $\pi(i;r,4)$ is false and $\pi'(i;5,1)$ is true, and dually for an end.
\item[(D5)] If $\pi(i;4,3)$, no named start comes after $i$, and dually. This follows from Lemma~\ref{edgerule}(i).
\end{enumerate}
In the formulas $15$--$107$ and $112$--$197$ there is the clause that $\pi(i;2,1)$ is true for the named starts, that is, for the payments on the left and the first points of the paths, which means that their labels are positive, and dually on the right. It is true there. It is not written for the low points $B,b,w$ and $a,u,P$ in the formulas $112$ to $197$. In the formulas $1$--$3$ and $13$ it is left out.

\subsection{Selecting paths}\label{selecting}
We use the network of \cite[Section~4]{I}. Let $F$ be a family of six-cups of $Q$. The network has a source, a sink and six layers, one for each position on a six-cup. For each point $v$ and each position $i$ at which $v$ occurs in a member there is a chain of arcs in the layer $i$, one arc for each gap between consecutive slopes at $v$ that are used at this position. At a start we add an incoming slope $-\infty$ and at an end an outgoing slope $+\infty$. These arcs have capacity $1$. A member goes through the layer $i$ from the slope of its edge into $v$ to the larger slope of its edge out of $v$. All other arcs have the capacity $g+12$, where $g$ is the number of all gaps. We call this capacity \emph{large}. Every member of $F$ gives a path from the source to the sink. A cut that contains only arcs of capacity $1$ consists of gaps, and their points are a transversal of $F$. A cut of least capacity is of this kind. Conversely the first gaps at the points of all starts are a cut. Therefore, if $\tau(F)\ge t$, there are $t$ paths, and each path is again a six-cup of $Q$, because the slopes increase. We have the following properties \cite[Section~4]{I}. Every edge of a path is an edge of a member of $F$ at the same position. In particular the first two points of a path are those of a member, and so are the last two, but different edges may come from different members. Different paths have different first points and different last points. And
\begin{enumerate}
\item[(N)] if two paths have the same point $v$ at the same position $2,\dots,5$ and $i,v,j$ and $i',v,j'$ are the points at this position and the neighbouring ones, then $i\ne i'$, $j\neq j'$, and $[i,v,j']=-$ or $[i',v,j]=-$.
\end{enumerate}

\begin{lemma}\label{quota}
Let $F$ be a family of six-cups with $\tau(F)\ge t\ge2$.
\begin{enumerate}
\item[(i)] Let $x$ be a start and $y$ an end of members of $F$. The $t$ paths can be chosen such that one of them starts at $x$ and one of them (possibly another one) ends at $y$. One can also prescribe only one of these conditions.
\item[(ii)] Let $t=6$. The six paths can be chosen such that at least five labels occur at their starts and ends, where a label is counted separately in its two roles.
\end{enumerate}
\end{lemma}
\begin{proof}
We add an arc from the sink to the source whose flow has to be exactly $t$, and look for an integral circulation. By Hoffman's theorem it exists if and only if for each set $S$ of nodes the sum of the lower bounds on the arcs into $S$ is at most the sum of the capacities of the arcs out of $S$. If an arc of large capacity leaves $S$, this holds. So we suppose that apart from the arc from the sink to the source only arcs of capacity $1$ leave $S$.

(i) We put a lower bound $1$ on the arc from the source to $x$ and on the arc from $y$ to the sink. If $S$ contains neither the source nor the sink, the lower bounds of the arcs into $S$ add up to at most $1$, and they are $1$ only if the first node at $x$ is in $S$. Then a member that starts at $x$ leaves $S$, through an arc of capacity $1$. If $S$ contains both, we argue in the same way with $y$ and the complement of $S$. If $S$ contains the source and not the sink, the sum of the lower bounds is $t$, and the arcs that leave $S$ are a cut, so there are at least $\tau(F)\ge t$. If $S$ contains the sink and not the source, the sum is at most $2\le t$, and the arc from the sink to the source leaves $S$ with capacity $t$.

(ii) Let $\mathcal A$ be the set of the start labels and $\mathcal B$ the set of the end labels that occur in $F$. For $P\subseteq\mathcal A$ let $r(P)$ be the least number of gaps that separate the starts with a label in $P$ from the sink. The points of these gaps meet all members of $F$ with a start label in $P$. For $P'\subseteq\mathcal B$ define $r'(P')$ in the same way for the ends. The members of $F$ whose start label is not in $P$ and whose end label is not in $P'$ use at most $|\mathcal A|+|\mathcal B|-|P|-|P'|$ labels. By Theorem~\ref{family}, or because there are none,
\begin{equation}\label{quotacut}
6\le\tau(F)\le r(P)+r'(P')+|\mathcal A|+|\mathcal B|-|P|-|P'|+1 .
\end{equation}
Insert a node for each start label between the source and the starts with this label, and a node for each end label between the ends and the sink. First give the arcs from the source to the nodes for start labels the capacity $1$, and leave all arcs after the ends large. The largest flow has the value $f=|\mathcal A|-\max_P(|P|-r(P))$, because a cut is described by the set $P$ of those label nodes that lie on the side of the source. In the same way, with capacity $1$ on the arcs from the nodes for end labels to the sink, there is a flow of value $f'=|\mathcal B|-\max_{P'}(|P'|-r'(P'))$. By \eqref{quotacut} $f+f'\ge5$. So there are sets $\mathcal A_0\subseteq\mathcal A$ and $\mathcal B_0\subseteq\mathcal B$ with $|\mathcal A_0|+|\mathcal B_0|=5$ such that there are $|\mathcal A_0|$ paths from the starts to the sink that use different gaps, one from each label in $\mathcal A_0$, and $|\mathcal B_0|$ paths from the source to the ends that use different gaps, one to each label in $\mathcal B_0$.

Now give all arcs at the label nodes a large capacity again, and put a lower bound $1$ on five arcs: the arc from the source to the node of each label in $\mathcal A_0$, and the arc from the node of each label in $\mathcal B_0$ to the sink. Let $S$ be a set of nodes such that apart from the arc from the sink to the source only arcs of capacity $1$ leave $S$. If $S$ contains neither the source nor the sink, the sum of the lower bounds of the arcs into $S$ is the number of labels in $\mathcal A_0$ whose nodes are in $S$. The paths from these nodes to the sink leave $S$ through different gaps. If $S$ contains both, only arcs from nodes for labels in $\mathcal B_0$ that are not in $S$ count, and the paths from the source to these nodes leave $S$ through different gaps. If $S$ contains the source only, the sum is $6$, and we have a cut with at least $6$ arcs. If $S$ contains the sink only, the sum is at most $5$, and the capacity of the arc to the source is $6$. So there is an integral circulation, and it gives six paths on which all five labels occur.
\end{proof}

We write $s,b,c,d,p,e$ for the points of a path. In paths that lie to the right of a given point we read the points from right to left. Then $s$ is the last point and $e$ the first one, and the facts are the reflections.

\begin{lemma}[{\cite[Lemma~77]{J}}]\label{edgerule}
\textup{(i)} Let $i,j$ be the last two points of a five-cup, and let a six-cup start after $j$. Then $W(i,j)\ge3$ and $D(i,j)\le2$. If $i,j$ are the first two points of a five-cup and a six-cup ends before $i$, then $D(i,j)\ge3$.

\noindent\textup{(ii)} Let $s,b$ be the first two points of a six-cup and $h(s)=3$. Then $D(s,b)=4$, $[s,b,j]=+$ for all $j>b$, and $b$ is not a start. Two paths that satisfy \textup{(N)} and have starts of height $3$ have different second points. One can exchange starts between the paths, without losing \textup{(N)} and without changing the sets of starts and ends, so that afterwards the starts of height $3$ are in the same order as their second points. If $s<s'$ are two such starts and $b<b'$ the second points, then $[b,b',c']=-$.
\end{lemma}
\begin{proof}
All but the last claim is in \cite{J}. Suppose $[b,b',c']=+$. Then $b,b',c',d',p',e'$ is a six-cup that starts at $b$.
\end{proof}
The clauses $I(i,j)\ge4\Rightarrow W(i,j)\ge3$ if a named start comes after $j$, and the dual clauses, are called the \emph{edge rule}.

\begin{lemma}\label{strictsort}
Let $H<u<v$ with $[H,u,v]=-$, and let $M$ be a set of points before $H$ with $[i,H,u]=-$ for $i\in M$. Consider paths whose points are in $M$.
\begin{enumerate}
\item[(i)] For every path $[p,e,H]=-$ and $W(p,e)\ge4$. All pairs $x,p$ with $x<p$ turn positively into $e$. The point $p$ is not an end.
\item[(ii)] If $i\in M$ comes after an end $e$ of a path, then $[e,i,H]=+$. Different paths have different points $p$, and if $p<p'$ belong to two paths, then $[p,p',H]=+$.
\item[(iii)] By exchanging last points one can reach that the points $e$ are in the same order as the points $p$. Property \textup{(N)} still holds at the positions $2,3,4$, and the sets of starts and ends do not change. Afterwards, if $p<p'$ and $p'<e$, then $[p',e,H]=-$.
\end{enumerate}
\end{lemma}
\begin{proof}
If $i<j$ are in $M$ and $[i,j,H]=-$, then $i,j,H,u,v$ is a five-cap. Hence $W(i,j)\ge4$, and all $[x,i,j]$ with $x<i$ are positive, since there is no six-cap.

(i) By nonextension $[p,e,H]=-$. The point $p$ is the first point of a five-cap, so it is not an end.

(ii) By nonextension $[p,e,i]=-$. If $[e,i,H]=-$, then $p,e,i,H,u,v$ is a six-cap. If two paths have the same $p$, both cross turns there are positive by (i), against (N). If $p<p'$ and $[p,p',H]=-$, then $[d,p,p']=+$ and a six-cup ends at $p'$, against (i).

(iii) Let $p<p'$ and $e'<e$. Then $p<p'<e'<e$. By (i), (ii) and \eqref{slopes} $\mu(e',H)<\mu(e,H)<\mu(p,H)<\mu(p',H)$. So $[p,e',H]=[p',e,H]=-$, all earlier points turn positively into the pairs $p,e'$ and $p',e$, and we can exchange $e$ and $e'$. This lowers the number of inversions. The turns at the positions $2,3,4$ do not change. In the end $\mu(e,H)<\mu(p,H)<\mu(p',H)$ for $p<p'$, and this gives the last claim.
\end{proof}

\subsection{Formulas 1 to 3: Proposition~\ref{twosides}}
Suppose $\tau(F)+\tau(G)\ge7$. Up to reflection we can choose $6$ paths for $F$ and $1$ for $G$, or $5$ and $2$, or $4$ and $3$. Every point of a path lies on a member of $F$ or $G$. So
\begin{equation}\label{ihj}
[i,H,j]=-\quad\text{for all points $i$ of paths on the left and $j$ of paths on the right.}
\end{equation}

\begin{lemma}\label{twosidefacts}
The following holds for paths on the left, and the reflection for paths on the right.
\begin{enumerate}
\item If $p,e$ are the last two points of a path on the left and $y,z$ the first two points of a path on the right, then $p,e,H,y,z$ is a cap. So $g(e)\ge3$. All $[x,p,e]$ with $x<p$ are positive, and $p$ is not an end.
\item If $j$ is a point of a path on the left and $e<j$, then $[e,j,H]=+$.
\item The points $p$ of different paths are different, and if $p<p'$, then $[p,p',H]=+$.
\item If $D(c,d)=D(c',d')=1$ for two paths, then $c\neq c'$. If $D(c,d)\ge2$ and $D(c',d')\ge2$, then $d\ne d'$.
\item If an end that belongs to a path comes before $b$, then $D(b,c)\ge3$.
\item Suppose that two paths have starts $s<s'$ with the same positive label $L$. Then $I(s,s')\ge3$. If their last points have the same positive label $R$, too, then $e\le s'$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $[p,e,H]=-$ and $[H,y,z]=-$ by nonextension, and $[e,H,y]=-$ by \eqref{ihj}. The rest follows because there is no six-cap and no end is the first point of a five-cap.

(2) By nonextension $[p,e,j]=-$. If $[e,j,H]=-$, then $p,e,j,H,y,z$ is a six-cap.

(3) If two paths have the same point $p$, both cross turns are positive by (1), against (N). Let $p<p'$ and $[p,p',H]=-$. Then $p,p',H,y,z$ is a five-cap, so $[d,p,p']=+$, and $s,b,c,d,p,p'$ is a six-cup, but $p'$ is not an end.

(4) If $D(c,d)=1$, then all $[x,c,d]$ are positive. So the first claim follows from (N). Let $d=d'$. By (N) one of the cross turns at $d$ is negative, say $[c,d,p']=-$. Then $D(d,p')\ge3$. But $d,p'$ are the last two points of the five-cup $s',b',c',d,p'$, and a six-cup starts on the right of $H$. This contradicts Lemma~\ref{edgerule}(i).

(5) The points $b,c$ are the first two points of the five-cup $b,c,d,p,e$. We use Lemma~\ref{edgerule}(i).

(6) The first claim is Lemma~\ref{equal}. For the second one suppose $s'<e$. The last points $e$, $e'$ are different, and by Lemma~\ref{equal} $O(e,e')\ge3$ or $O(e',e)\ge3$. If $e<e'$, then $[s,s',e]=[s',e,e']=+$ by the chord property. So $I(s',e)\ge4$ and $O(s',e)\ge4$, against \eqref{sums}. If $e'<e$, the mixed chord rule for $s<s'<e$ gives $O(e',e)\le2$, a contradiction.
\end{proof}

\emph{Sorting.} By Lemma~\ref{twosidefacts}(1) and nonextension $H$ and the first two points $y,z$ of a path on the right form a cap, and $[i,H,y]=-$ for all points $i$ of paths on the left. So Lemma~\ref{strictsort}(iii) applies on the left, with $y,z$ in the place of $u,v$. We exchange last points so that the points $e$ are in the same order as the points $p$. After this we exchange starts as in Lemma~\ref{edgerule}(ii), so that the starts of height $3$ are in the same order as their second points. This changes only the first edges, and Lemma~\ref{twosidefacts} holds for the new paths as well. On the right side we do the same in the reflected form.

\begin{lemma}[{\cite[Lemma~10]{G}}]\label{fans}
Suppose that the paths on the right have at least four different second points. (Here we read these paths from left to right.) Let $Y,a,b,c$ be a four-cup of points of paths on the left. Then $D(a,b)\le2$ or $D(b,c)=1$. The reflected statement also holds.
\end{lemma}
\begin{proof}
Suppose $D(a,b)\ge3$ and $D(b,c)\ge2$. In this proof six-cups on the right are those whose points are points of paths on the right. For a second point $E$ let $s_E,E$ be the first two points of a path. By \eqref{ihj} and nonextension $Y,H,s_E,E$ and $c,H,s_E,E$ are caps.

Let $x_0,x_1,\dots,x_4$ be a five-cup of points of paths on the right. If $[b,x_0,x_1]=+$, then $b,x_0,\dots,x_4$ is a six-cup, but $[b,H,x_4]=-$. So $[b,x_0,x_1]=-$. If $[a,b,x_0]=-$, then a cap with three edges that ends with $a,b$ can be extended by $x_0,x_1$ to a six-cap. So $[a,b,x_0]=+$. This applies to every second point $x_0=E$.

No second point $E$ is the first point of a six-cup on the right. Otherwise let $x$ be its next point. Then $[s_E,E,x]=-$ by nonextension, and $Y,H,s_E,E,x$ is a five-cap. The point $x$ is the first point of a five-cup, so $[a,b,x]=+$, and $Y,a,b,x$ is a four-cup. This contradicts (S2).

For a second point $E$ we have $[b,c,E]=-$, since otherwise the five-cup $Y,a,b,c,E$ and the cap $Y,H,s_E,E$ violate (S2). For two second points $E<E'$ we have $[b,E,E']=-$, since otherwise the five-cup $Y,a,b,E,E'$ and the cap $Y,H,s_{E'},E'$ violate (S2). Take $w<b$ with $[w,b,c]=-$. Then $w,b,c,E$ is a cap, so $[w,b,E]=-$, and $w,b,E,E'$ is a cap.

No five-cap ends with two second points $E<E'$. Let $x$ be the point after $E'$ on a path. If $[E,E',x]=-$, we get a six-cap. If $[E,E',x]=+$, then $E$ is the first point of a six-cup on the right, which we have excluded. So $[c,E,E']=+$, and $[E,E',E'']=+$ for second points $E<E'<E''$, because $w,b,c,E,E'$ and $w,b,E,E',E''$ are not caps. For four second points $E_1<E_2<E_3<E_4$ the five-cup $c,E_1,E_2,E_3,E_4$ and the cap $c,H,s_{E_4},E_4$ violate (S2).
\end{proof}

\emph{The clauses.} The program \texttt{sides} gets the numbers $k,l$ of paths on the left and on the right as one argument, \texttt{61}, \texttt{52} or \texttt{43}. The second argument \texttt{1} means that the clauses (6) are written. The names are $H$ and the $42$ points of the paths. On the left the paths are numbered in the order of their starts, and on the right in the order of their last points from right to left. Besides (G1)--(G7), the end rules, the edge rule and (D1)--(D5) there are the following clauses. We write them for the left side. For the right side the program writes the reflected clauses.
\begin{enumerate}
\item The points of a path increase, the starts increase with the number, all left names are before $H$ and all right names after $H$. All triples of a path are positive.
\item $[i,H,j]=-$ for left names $i$ and right names $j$. If $e$ is the last point of a path on the left, then $\pi'(e;1,3)$, and if $e<j$ for a left name $j$, then $[e,j,H]=+$. See \eqref{ihj} and Lemma~\ref{twosidefacts}(1) and~(2).
\item If $\pi(s;1,3)$ for a start $s$, then $D(s,b)\ge4$. For two paths on the same side: $p\ne p'$, $e\neq e'$, and $e<e'$ implies $p<p'$, because the paths are sorted. If $p<p'$, then $[p,p',H]=+$. If $h(s)=h(s')=3$ and $s<s'$, then $b<b'$. If $h(s)=3$, then $b\neq s'$. Moreover $p\ne e'$, and if $e'<b$, then $D(b,c)\ge3$. See Lemma~\ref{twosidefacts}(1), (3), (5) and Lemma~\ref{edgerule}(ii).
\item For two paths on the same side: $D(c,d)\ge2$ or $D(c',d')\ge2$ or $c\neq c'$, and $D(c,d)=1$ or $D(c',d')=1$ or $d\ne d'$. This is Lemma~\ref{twosidefacts}(4). If $b=b'$ or $c=c'$ or $d=d'$, one of the cross turns there is negative. This is (N).
\item If two starts $s<s'$ on the same side have the same positive label, then $I(s,s')\ge3$. If their last points have the same positive label, too, then $e\le s'$. This is Lemma~\ref{twosidefacts}(6). Two equal labels with second digit $0$ do not count as the same positive label.
\item If one side has at least four paths, let $i<j<m$ be names of the other side with $[w,i,j]=+$ for some name $w<i$ of this other side and $[i,j,m]=+$. Then $D(i,j)\le2$ or $D(j,m)=1$. This is Lemma~\ref{fans} or its reflection. By Lemma~\ref{twosidefacts}(3) four paths have four different points $p$, and on the right side these are the second points.
\end{enumerate}
There is no clause that bounds the number of labels, and no clause that says that labels are positive. The three formulas are unsatisfiable, so $\tau(F)+\tau(G)\le6$.

\subsection{Formula 14: Proposition~\ref{oneside}}\label{onesideformula}
This is one of the new formulas of \cite{J}. We repeat its description. Let $H,u,v$ and $M$ be as in the first part of Proposition~\ref{oneside}, and suppose that the cost of $M$ is at least $7$. We take $7$ paths. All their points are in $M$. The names are $H,u,v$ and the points of the seven paths. We number the paths in the order of the points $p$. In the path with the largest $p$ the points $s$ and $b$ get no name. So there are $43$ names.

\begin{lemma}\label{onesidefacts}
For every path $s,b,c,d,p,e$, all $i\in M$, and all points $x$ of $Q$, the following holds.
\begin{enumerate}
\item $H,u,v$ and $i,H,u$ and $i,H,v$ are caps. So $W(i,H)\ge3$. If $i<j<H$ and $[i,j,H]=-$, where $j\in M$, then $i,j,H,u,v$ is a five-cap. So $W(i,j)\ge4$ and $[x,i,j]=+$ for all $x<i$.
\item $[p,e,H]=-$ and $W(p,e)\ge4$. For $y\in\{u,v\}$ we have $D(H,y)\ge3$ and $W(H,y)\le2$. For $x<p$ we have $[x,p,e]=+$ and $O(x,p)\ge2$. The point $p$ is not an end, and $I(x,p)\le4$.
\item If $x>p$, then $D(p,x)\ge2$ or $I(p,x)\ge5$. If $x\in M$ and $x>p$, then either $[p,x,H]=-$, $[d,p,x]=+$ and $I(p,x)\ge5$, or $[p,x,H]=+$, $[d,p,x]=-$ and $D(p,x)\ge2$.
\item $[d,p,u]=[d,p,v]=-$.
\item Let $p'$ be the point $p$ of another path. Then $p'\ne p$. If $p<p'$, then $W(p,p')\le3$ and $[p,p',H]=+$.
\item If $x\in M$ and $x>e$, then $[e,x,H]=+$ and $I(e,x)\le4$. If $x>e$, then $D(e,x)\ge2$ and $W(e,x)\le3$. If $x\in M$ and $x<e$, then $O(x,e)\ge2$ or $W(x,e)\ge4$.
\item If $x<s$, then $D(x,s)\le3$ and $W(x,s)\ge2$.
\item If $D(d,p)=1$, then $I(x,d)\le3$ for all $x<d$. If $D(c,d)=1$, then $I(x,c)\le2$ for all $x<c$. Two paths with $D(d,p)=1$ have different points $d$, and two paths with $D(c,d)=1$ have different points $c$.
\item If $y\in M$, $p<y$ and $[p,y,H]=-$, then $[s,x,y]=+$ for all $s<x<y$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $[i,H,u]=-$ by assumption, and $[H,u,v]=-$. So $i,H,u,v$ is a cap. The rest follows in the same way, since there is no six-cap.

(2) If $[p,e,H]=+$, then $s,b,c,d,p,e,H$ is a seven-cup. So $p,e,H,u,v$ is a five-cap by (1), and $p,e,H,y$ is a cap. So $D(H,y)\ge3$, and $W(H,y)\le2$ by \eqref{sums}. There is no six-cap, so $[x,p,e]=+$. As $p$ is the first point of a five-cap, it is not an end. So $I(x,p)\le4$.

(3) If $[d,p,x]=+$, then $s,b,c,d,p,x$ is a six-cup and $I(p,x)\ge5$. Otherwise $D(p,x)\ge2$. Let $x\in M$. If $[p,x,H]=-$, then $[d,p,x]=+$ by (1). If $[p,x,H]=+$, then $[d,p,x]=-$, since otherwise $s,b,c,d,p,x,H$ is a seven-cup.

(4) Otherwise $s,b,c,d,p,y$ is a six-cup for some $y\in\{u,v\}$. The chord property gives $[s,H,y]=+$, but this sign is $-$.

(5) If $p=p'$, both cross turns at this point are positive by (2), against (N). Let $p<p'$. If $W(p,p')\ge4$, then all $[x,p,p']$ with $x<p$ are positive, and $s,b,c,d,p,p'$ is a six-cup. But $p'$ is not an end. So $W(p,p')\le3$, and $[p,p',H]=+$ by (1).

(6) Let $x\in M$, $x>e$. By nonextension $[p,e,x]=-$. If $[e,x,H]=-$, then $p,e,x,H,u,v$ is a six-cap. So $[e,x,H]=+$, $O(e,x)\ge2$ and $I(e,x)\le4$. For all $x>e$ we have $D(e,x)\ge2$ by nonextension, and $W(e,x)\le3$. For $x<e$ we use (1) or $[x,e,H]=+$.

(7) $h(s)\le3$, and $[x,s,b]=-$ by nonextension.

(8) If $D(d,p)=1$, then $[x,d,p]=+$ for all $x<d$. If $I(x,d)\ge4$, then $I(d,p)\ge5$ and $p$ is an end, against (2). If $D(c,d)=1$ and $I(x,c)\ge3$, then $I(c,d)\ge4$ and $I(d,p)\ge5$, the same contradiction. If two paths with $D(d,p)=1$ have the same $d$, both cross turns there are positive, against (N). The same argument works at $c$.

(9) By (3) $s,b,c,d,p,y$ is a six-cup, and we use the chord property.
\end{proof}

By Lemma~\ref{strictsort}(iii) we exchange last points so that the points $e$ are in the same order as the points $p$. Lemma~\ref{onesidefacts} holds for the new paths too, since its proof uses only that the paths are six-cups inside $M$ with property (N).

The program \texttt{one\_side} has the parameters \texttt{7 6}: seven paths, six of them with all their points. It writes the following clauses.

\emph{Constants and order.} It is given that the points of a path increase, that the seven points $p$ increase and the seven points $e$ increase, that $H$ is after all points of paths and before $u<v$. Clauses say that no $p$ equals an $e$ of any path (Lemma~\ref{onesidefacts}(2)) and that the named points $s$ are different. The other clauses on the order, equal names, ranks and chains are (G1)--(G7). In (G4) and (G5) the program omits the clauses for four names if names $s,b,c,d$ of three or more paths are among them. There are no variables for equality, and equal names have the same signs and ranks.

\emph{Clauses on $H,u,v$.} These are $[i,H,u]=[i,H,v]=-$ for all names $i$ before $H$, $[H,u,v]=-$, $D(H,u),D(H,v)\ge3$, $W(H,u),W(H,v)\le2$, $W(i,H)\ge3$, and $[i,j,H]=+$ or $W(i,j)\ge4$ for $i<j<H$. See Lemma~\ref{onesidefacts}(1) and~(2). One more clause, ``$I(i,H)\le4$ or $D(H,u)\ge3$'', is implied by these.

\emph{Clauses on $p$.} For all names $x$: $I(x,p)\le4$, $O(x,p)\ge2$ if $x<p$, and $D(p,x)\ge2$ or $I(p,x)\ge5$ if $p<x$. For $x=p'$: $W(p,p')\le3$. For $p<x<H$: if $[p,x,H]=-$, then $I(p,x)\ge5$, and if $[p,x,H]=+$, then $D(p,x)\ge2$. See (2), (3) and~(5).

\emph{Clauses on $e$ and $s$.} If $e<x<H$, then $[e,x,H]=+$ and $I(e,x)\le4$. For all names $x$: $D(e,x)\ge2$ if $e<x$, $W(e,x)\le3$, and $O(x,e)\ge2$ or $W(x,e)\ge4$ if $x<e$. For all names $x$: $D(x,s)\le3$, and $W(x,s)\ge2$ if $x<s$. See (6) and~(7). A name $x<e$ is in $M$.

\emph{Clauses on one path.} All triples are positive, $[p,e,H]=-$, and
\[
\begin{gathered}
I(b,c)\ge2,\quad I(c,d)\ge3,\quad I(d,p)\ge4,\quad I(p,e)\ge5,\\
O(b,c)\ge4,\quad O(s,b)\ge5,\quad W(p,e)\ge4 .
\end{gathered}
\]
These come from the edges of the path and from (2). Next, $[d,p,u]=[d,p,v]=-$, by (4). If $p<x<H$ and $[p,x,H]=+$, then $[d,p,x]=-$, by (3). If $D(d,p)=1$, then $I(x,d)\le3$, and if $D(c,d)=1$, then $I(x,c)\le2$, for all names $x$, by (8). For names $x,y$ before $H$: if $p<y$, $[p,y,H]=-$ and $s<x<y$, then $[s,x,y]=+$, by (9).

\emph{Clauses on two paths.} For $p<p'$: $[p,p',H]=+$, and if $p'<e$, then $[p',e,H]=-$, by (5) and Lemma~\ref{strictsort}(iii). If $D(d,p)=1$ and $D(d',p')=1$, then $d\ne d'$. If $D(c,d)=1$ and $D(c',d')=1$, then $c\neq c'$. These are in (8). If $d=d'$, then $[c,d,p']=-$ or $[c',d,p]=-$, and if $b=b'$, then $[s,b,c']=-$ or $[s',b,c]=-$. This is (N).

These are all clauses. The formula is unsatisfiable, so the cost of $M$ is at most $6$. The mirror statement follows by reflection.

\emph{Formula 4.} It is written by the program \texttt{last\_pairs} with the argument \texttt{11} and describes eleven disjoint pairs $p_i,e_i$ of the kind above, with $29$ names. It would give the bound $10$ for the cost of $M$. We do not use it.

\subsection{Formulas 5 and 6: Proposition~\ref{middle}}
Suppose $\tau(F)\ge6$ and $\tau(G)\ge5$. We remove from $F$ the members that start at the carriers of the start labels $00$, $10$ and $20$, and choose $3$ paths for the family that is left. We remove from $G$ the members that end at the carriers of the end labels $10$ and $20$ and $30$, and choose $2$ paths. As $00$ does not occur, the ends of these two paths are right-positive. At most one of the three paths on the left starts at a low point, and then its label is $30$. The names are $h,f_1,\dots,f_5$, the points of the five paths, and two more names on each side, together $6+30+4=40$. Program \texttt{cycle} is for the case that all three starts are positive, and program \texttt{cycle30} for the case that one of them has the label $30$. In the second case this path is the third one. The paths are not sorted.

Let $w_1<w_2<s$ be points with $[w_1,w_2,s]=+$, where $s$ is the first one of the positive starts of the paths on the left. These are the two names on the left. On the right we do the same with the last one of the ends.
\begin{enumerate}
\item $h,f_1,\dots,f_5$ is a cup, and there is a six-cup from $h$ to $f_5$. The paths on the left are before $h$, those on the right after $f_5$. $[i,h,f_j]=-$ for all points $i$ of paths on the left, and $[h,f_j,z]=+$ for all names $z>f_j$. These are the assumptions (i) and (ii).
\item The points of a path are a cup. Two paths on the same side satisfy (N), and their starts and ends are different.
\item For each positive start $s$ of a path on the left: $[w_1,w_2,s]=+$, or another positive start of a path is before $s$. Dually on the right.
\item If $s$ is a positive start of a path on the left and $s<i$, then $D(s,i)\ge2$ or $I(s,i)\ge3$: if all pairs turn positively into the edge $s,i$, it extends a three-cup that ends at $s$. The same for the ends of paths on the right.
\item If $e$ is the last point of a path on the left and $i<e$, then $W(i,e)\ge2$ or $O(i,e)\ge3$. This is the dual of (4), and we have to show that $e$ is right-positive. Let $f_4,f_5$ be the last two points of the cup in the middle and $z,z'$ the first two points of a path on the right. By nonextension $[f_4,f_5,z]=[f_5,z,z']=-$. If $[e,f_4,f_5]=-$, then $e,f_4,f_5,z,z'$ is a five-cap that begins at an end. So $[e,f_4,f_5]=+$. The dual clause on the right is true because $[h,f_1,z]=+$ for the first point $z$ of a path on the right.
\item Only in \texttt{cycle30}: let $s,b$ be the first two points of the path with start label $30$. Then $D(s,b)\ge4$, and $I(i,s)=1$ for all $i<s$.
\end{enumerate}
Both formulas are unsatisfiable, a contradiction.

\subsection{Formula 7: Proposition~\ref{obstruction}}
Suppose $\tau(F)\ge6$. From the four signs of $i<h<u<j$ we get $[i,h,j]=-$ for live points $i$ of $F$. So Lemma~\ref{strictsort} applies with $h,u,j$ in the place of $H,u,v$ and the live points as $M$. We choose six paths for $F$ and sort the last pairs. The $44$ names are the six points of the cup from $h$ to $v$, $u$, $j$ and the points of the paths. Program \texttt{obstruct} writes the following clauses.
\begin{enumerate}
\item $u\le v$ and $[h,u,j]=-$. The six points from $h$ to $v$ are a six-cup. $[i,h,y]=-$ for all points $i$ of paths and for $y=u$, $y=j$ and the points $y\ne h$ of the cup.
\item For each path: its points are a six-cup, $O(s,b)\ge5$, $I(p,e)\ge5$, $W(p,e)\ge4$, $[p,e,h]=-$, $[x,p,e]=+$ for all names $x<p$, and $[x,s,b]=-$ for all $x<s$, by nonextension.
\item For two paths, where $p<p'$: $e<e'$, $s\neq s'$, $[p,p',h]=[e,e',h]=+$, and $[p',e,h]=-$ if $p'<e$. Property (N) holds at the positions $2,3,4$. At position $5$ the clauses hold because $p\ne p'$.
\item The edge rule: if $i<j'<h$ and $I(i,j')\ge4$, then $W(i,j')\ge3$, because $h$ is a start.
\end{enumerate}
The formula is unsatisfiable. The mirror statement follows by reflection.

\subsection{Formulas 8 to 12: Proposition~\ref{closedside}}
Suppose $\tau(F)+\tau(G)\ge7$. Let $G_1$ be the family of members of $G$ strictly after $H$, and $l=\tau(F)$, $r=\tau(G_1)$. Then $l,r\ge1$. By Proposition~\ref{twosides} $l+r\le6$. As $\{H\}$ meets all other members of $G$, $\tau(G)\le r+1$. So $l+r=6$ and $\tau(G)=r+1$, and $H$ is a start of a member of $G$. We choose $l$ paths for $F$ and $r+1$ paths for $G$, one of which starts at $H$ (Lemma~\ref{quota}(i)). Different paths have different starts, so exactly one path starts at $H$ and the others are strictly after $H$. The first two points $y,y'$ of a path strictly after $H$ satisfy $[H,y,y']=-$ and $[i,H,y]=-$ for live points $i$ of $F$. So Lemma~\ref{strictsort} applies on the left, and its reflection applies to the $r$ strict paths on the right, with the last two points of a path on the left. We sort the pairs $p,e$ on both sides.

The names are the points of all paths, where $H$ is the first point of its path, $42$ in total. For $l=2$, $r=4$ there are three more names. They stand for three points of $Q$ that are different from each other and from all points of the paths, in increasing order. They exist because $Q$ has at least $45$ points. The program \texttt{closed}, and \texttt{closed\_extra} for $l=2$, writes these clauses:
\begin{enumerate}
\item All paths are six-cups. $[i,H,j]=-$ for points $i$ of paths on the left and points $j\ne H$ of paths on the right.
\item On the left the clauses (2) and (3) of formula $7$, with $H$ in the place of $h$ and (N) at the positions $2,3,4$, and on the right the reflected clauses for the $r$ strict paths.
\item Property (N) for a strict path on the right and the path that starts at $H$, at the positions $2,3,4$ in the reflected numbering, and their last points are different.
\end{enumerate}
In (3) the sorting has to be considered. It exchanges only the first points of strict paths on the right. In the reflected numbering these are the points at position $6$, and the points at the positions $1$ to $5$ stay together. So (N) is not affected at the positions $2,3,4$. The five formulas for $l=1,2,3,4,5$ are unsatisfiable. The mirror statement follows by reflection.

\subsection{Pairs of paths}\label{pairs}
In the formulas $13$, $15$ to $107$ and $112$ to $197$ the paths are numbered in the order of their starts. Before that we exchange starts and last points as in Lemma~\ref{edgerule}(ii) and its reflection. We write $s,\dots,e$ and $s',\dots,e'$ for two paths with $s<s'$. The programs write the following clauses for them. We call this group (P).
\begin{enumerate}
\item Each path is a six-cup, $O(s,b)\ge5$ and $I(p,e)\ge5$. $e\ne e'$.
\item If $s$ and $s'$ have the same positive label, then $I(s,s')\ge3$, and if $e$ and $e'$ have the same positive label, then $O\ge3$ for the pair of these two points. This is Lemma~\ref{equal}. The label $30$ in formula $13$ is discussed there.
\item If $s'<e<e'$, then $I(s,s')+O(e,e')\le4$. If $s'<e'<e$, then $I(s,s')+O(e',e)\le5$.
\item If $h(s)=3$, then $b\neq s'$. If $h(s)=h(s')=3$, then $b<b'$, and for any two paths, if $h(s)=3$ and $b<b'$, then $[b,b',c']=-$. Dually for the last pairs.
\item Property (N).
\end{enumerate}
In (4) the condition $h(s)=3$ is written as $D(s,b)\ge4$.
\begin{lemma}\label{crossing}
The clauses \textup{(3)} and \textup{(4)} are true.
\end{lemma}
\begin{proof}
Let $s<s'<e<e'$. By the chord property $[s,s',e]=[s',e,e']=+$. So $I(s',e)\ge I(s,s')+1$ and $O(s',e)\ge O(e,e')+1$, and \eqref{sums} gives the claim. Let $s<s'<e'<e$. Then $[s,s',e]=[s,e',e]=+$. By the four-sign rule $[s,s',e']$ and $[s',e',e]$ are not both negative. In the first case $I(s,e')\ge I(s,s')$ and $I(e',e)\ge I(s,s')+1$. In the second case $O(s',e)\ge O(e',e)$, and so $O(s,s')\ge O(e',e)+1$ because $[s,s',e]=+$. Both give the claim.

If $D(s,b)\ge4$, then $h(s)=3$, because $[x,s,b]=-$ for all $x<s$. So (4) is Lemma~\ref{edgerule}(ii). In the last claim of (4) the start $s'$ need not have height $3$, and the proof is the same.
\end{proof}

\subsection{Formula 13: Proposition~\ref{removable}}
Let $x$ and $y$ be the first and the last live point of $G$. Suppose that $\tau(G)\ge7$, that $[x,j,y]=+$ for $x<j<y$, and that neither $x$ nor $y$ is removable. So there are a start $u\neq x$ of a member of $G$ with $L(u)\le L(x)$ and a last point $v\ne y$ with $R(v)\le R(y)$. We have $u>x$ and $v<y$.

\begin{lemma}\label{fivekinds}
\begin{enumerate}
\item[(i)] If $x<i,j<y$, $I(x,i)\ge3$ and $O(j,y)\ge3$, then $j<i$ and $x,j,i,y$ is a cup.
\item[(ii)] $x$ and $u$ are positive, $y$ and $v$ are right-positive, $I(x,u)\ge3$, $O(v,y)\ge3$ and $v<u$. The second digits of $L(x),L(u),R(y),R(v)$ are at least $2$.
\item[(iii)] Only the labels $22,30,31,32,33$ occur at the starts and at the ends of members of $G$. $L(x),R(y)\in\{22,32,33\}$. If a start has the label $30$ or $31$, then $L(x)=22$, and if an end has one of them, then $R(y)=22$.
\item[(iv)] If a start $s$ of a member has the label $30$ or $31$ and $e$ is the last point of a member, then $e<s$ does not hold. If $e$ has the end label $30$ or $31$ and $s$ is a start of a member, then $e<s$ does not hold.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) is Lemma~\ref{mixed}(ii).

(ii) If $u$ is low, $h(u)>h(x)$, a contradiction. If $x$ is low, $A(x)=0$ and so $A(u)=0$, and $u$ is low. So both are positive, and Lemma~\ref{equal} gives $I(x,u)\ge3$. By reflection the same holds for $y$ and $v$. By (i) $v<u$ and $[x,v,u]=[v,u,y]=+$. So $I(v,u)\ge2$ and $O(v,u)\ge2$. As $v$ is an end and $u$ a start, $D(v,u)\ge2$ and $W(v,u)\ge2$ by the end rules. So the second digits of $L(u)$ and $R(v)$ are at least $2$, and so are those of $L(x)$ and $R(y)$.

(iii) Let $s\neq x$ be a start of a member. If $L(s)\le L(x)$, we can take $s$ for $u$, and by (ii) the second digit of $L(s)$ is at least $2$. As $11$ and $21$ are $\le L(x)$, these labels do not occur. A low start $s$ has $h(s)>h(x)\ge2$, so its label is $30$ and $h(x)=2$. If $L(s)=31$ and $h(x)=3$, then $L(s)\le L(x)$, a contradiction. So $L(x)=22$ in this case too.

(iv) Let $L(s)\in\{30,31\}$ and $e<s$. By (iii) $s\ne x$ and $L(x)=22$. We have $I(x,s)\le2$. This holds for $L(s)=30$ because $s$ is low, and for $L(s)=31$ because otherwise (i) and the proof of (ii), with $s$ and $v$, give $A(s)\ge2$. Suppose first $e\le v$. If $I(x,e)\ge3$, then $v<e$ by (i). So $I(x,e)\le2$. Choose $i<x$ with $I(i,x)\ge2$ and $D(i,x)\ge2$. If $[i,x,e]=+$, then $I(x,e)\ge3$, so $[i,x,e]=-$ and $D(x,e)\ge3$. As $e$ is an end, $D(e,s)\ge2$, and $A(s)\le1$ gives $I(e,s)=1$. So $[x,e,s]=-$, and $D(e,s)\ge4$, but $h(s)=3$. If $v<e$, we have $v<s$, and the same argument with $v$ in the place of $e$ gives a contradiction. The second claim is the reflection of the first one.
\end{proof}

We choose seven paths for $G$ such that one of them starts at $x$ and one ends at $y$. After the exchanges of Section~\ref{pairs}, which do not change the sets of starts and ends, the first path starts at $x$. By reflection we may suppose that $L(x)\le R(y)$ as two-digit numbers. The $45$ names are the points of the paths, $u$, $v$, and one more name for $y$. Program \texttt{removable} writes the following clauses, besides (G1)--(G7), the end rules, the edge rule, the cells and (P).
\begin{enumerate}
\item $x<v<u<y$. All last points of paths are $\le y$, and one of them is $y$. $[x,j,y]=+$ for all names $j$ with $x<j<y$.
\item The label of every start and of every last point of a path is one of $22,30,31,32,33$. The labels of $x$ and $y$ are among $22,32,33$. A start of a path with the label $30$ or $31$ implies $L(x)=22$, and dually. This is Lemma~\ref{fivekinds}(iii). Moreover $L(x)\le R(y)$ as numbers.
\item $u$ is a start and $v$ an end, so the end rules, the cells, the edge rule and clause (6) are written for them too. $L(u)$ and $R(v)$ are among $22,32,33$, both digits of $L(u)$ are at most those of $L(x)$, and the same for $R(v)$ and $R(y)$. $I(x,u)\ge3$ and $O(v,y)\ge3$.
\item If $e<s$ for a start $s$ and a last point $e$ of paths, neither of their labels is $30$ or $31$. This is Lemma~\ref{fivekinds}(iv). At most one path starts at a point with the label $30$ and at most one ends at such a point, since this label has only one carrier in each role.
\item If $I(x,i)\ge3$ and $O(j,y)\ge3$ for names $i,j$ between $x$ and $y$, then $j<i$ and $[x,j,i]=[j,i,y]=+$. The program writes this for the starts $i$ and the last points $j$ of paths and, with $i<j$ excluded, for all names.
\item If $x<i<j$, $j$ is a named start and $I(x,i)\le2$, then $[x,i,j]=+$. Dually, if $i<j<y$, $i$ is a named end and $O(j,y)\le2$, then $[i,j,y]=+$.
\item Let $s,b,c,d,p,e$ be a path. If $s\neq x$, $O(s,y)\le2$ and $O(p,y)\le2$, then $D(d,p)\le2$. If $I(x,e)\le2$ and $I(x,b)\le2$, then $W(b,c)\le2$.
\item Let $p<p'$ be the points $p$ of two paths, $W(p',e')\ge4$ and $O(p',y)\le2$. Then $[p,p',y]=+$. Dually, if $b'<b$, $D(s',b')\ge4$ and $I(x,b')\le2$, then $[x,b',b]=+$.
\end{enumerate}
\begin{lemma}
The clauses \textup{(6)}, \textup{(7)} and \textup{(8)} are true.
\end{lemma}
\begin{proof}
(6) As $A(x)\ge2$, there is $i'<x$ with $I(i',x)\ge2$ and $D(i',x)\ge2$. As $I(x,i)\le2$, $[i',x,i]=-$ and $D(x,i)\ge3$. If $[x,i,j]=-$, then $D(i,j)\ge4$, but $j$ is a start.

For (7) and (8) we use that $B(y)\ge2$. So there are $z<z'$ after $y$ such that $y,z,z'$ is a cap and $O(y,z)\ge2$. Let $j<y$ with $O(j,y)\le2$. Then $[j,y,z]=-$, and $j,y,z,z'$ is a four-cap.

(7) Suppose $O(s,y),O(p,y)\le2$. If $[d,p,z]=+$, then $s,b,c,d,p,z$ is a six-cup, and $[s,y,z]=+$ by the chord property. This contradicts what we have just shown for $j=s$. So $[d,p,z]=-$, and $d,p,z,z'$ is a cap because $[p,z,z']=-$. So $W(d,p)\ge3$ and $D(d,p)\le2$. The second claim is the reflection.

(8) Suppose $[p,p',y]=-$. Then $p,p',y,z,z'$ is a five-cap, since $p',y,z,z'$ is a cap. As there is no six-cap, all pairs $i,p$ turn positively into $p'$. So a six-cup $s,b,c,d,p,p'$ ends at $p'$. But $W(p',e')\ge4$ means that a five-cap starts at $p'$, a contradiction. The second claim is the reflection.
\end{proof}
In (7) the program leaves out the first clause for $s=x$ only. This is a clause less, and the formula becomes weaker. The formula is unsatisfiable, and Proposition~\ref{removable} is proved. We have not used that $G$ comes from a normal system, and there is no assumption on the number of points.

\subsection{Lists of labels}\label{listsec}
We need the order of the positive labels. It is
\begin{equation}\label{poset}
11<21<22<32<33,\qquad 21<31<32 ,
\end{equation}
where $22$ and $31$ are not comparable. So $33$ is the largest label.

Let a protected run be given, and let $\lambda_1,\dots,\lambda_k$ be the labels of the payments on the left, in the order in which they are made. We call a positive start label \emph{lost} if it is not one of the $\lambda_i$, but is $\le$ one of them. The same definitions are used on the right.

\begin{lemma}\label{lost}
Let $J$ be the last family of the run, and suppose that $J$ is not empty. The labels $\lambda_i$ are different, and $\lambda_j\le\lambda_i$ does not hold for $i<j$. No start label that occurs in $J$ is lost or is one of the $\lambda_i$. No $\lambda_i$ is $33$. The same holds on the right.
\end{lemma}
\begin{proof}
When a point with the label $\lambda_i$ is paid, it is removable. So no label $\lambda\le\lambda_i$ occurs at a start in the family after this payment, and none is paid on the left later. This proves the first three claims. If $33$ were paid, no start label would be left for $J$.
\end{proof}

We consider lists of different labels from $11,21,22,31,32$ in which no label is $\le$ an earlier one, and count the lost labels of a list. In the first table below the set of all labels is \eqref{poset}. In the second one the label $11$ does not exist, neither in the lists nor as a lost label. The columns are the lengths of the lists.
\begin{equation}\label{listcounts}
\begin{array}{c|cccccc}
&0&1&2&3&4&5\\\hline
\text{none lost}&1&1&1&2&2&2\\
\text{one lost}&0&1&4&4&6&0\\
\text{two lost}&0&2&2&7&0&0
\end{array}
\qquad
\begin{array}{c|ccccc}
&0&1&2&3&4\\\hline
\text{none lost}&1&1&2&2&2\\
\text{one lost}&0&2&2&4&0\\
\text{two lost}&0&0&3&0&0
\end{array}
\end{equation}
For example, the seven lists with three labels and two lost ones are $11,21,32$ (without $22,31$), $11,22,32$ (without $21,31$), $11,31,32$ (without $21,22$), $21,22,32$ (without $11,31$), $21,31,32$ (without $11,22$), and $22,31,32$ and $31,22,32$ (without $11,21$).

\subsection{Formulas 15 to 107: Proposition~\ref{fivepayments}}\label{budgetformulas}
Suppose that there is a protected run $J_0,\dots,J_5$ with the properties (i) and (ii). If we reverse the order $Q$, the left and the right side are exchanged. So we may assume that at most two payments are on the left. By Lemma~\ref{quota}(ii) we choose six paths for $J_5$ such that at least five labels occur at their starts and ends. We exchange first and last points as in Section~\ref{pairs}, which does not change the sets of starts and ends.

\begin{lemma}\label{fivecases}
At most two of the twelve positive labels, counted by role, are neither the label of a payment nor a label of a path. The lists of the labels of the payments are one of the $63$ pairs in Table~\textup{\ref{keys}}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lost} the five labels of the payments and the five labels at the paths are different, if the role is counted. This is the first claim. By Lemma~\ref{lost} a lost label does not occur at the paths. So at most two labels are lost on both sides together. For $k=0,1,2$ payments on the left and $5-k$ on the right the first table in \eqref{listcounts} gives
\[
2,\qquad 1\cdot(2+6)+1\cdot(2+6)+2\cdot2=20,\qquad 1\cdot(2+4+7)+4\cdot(2+4)+2\cdot2=41
\]
pairs. Together these are $63$. In Table~\ref{keys} they are ordered by the length of the left list, then by the left list, and then by the right list. Lists are compared label by label, with $11,21,22,31,32$ in this order.
\end{proof}

\begin{table}[!ht]
\centering\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}rrll@{\hspace{1.4em}}rrll@{\hspace{1.4em}}rrll@{}}
\toprule
key & no. & left & right & key & no. & left & right & key & no. & left & right\\
\midrule
1 & 15 & -- & $11,21,22,31,32$ & 22 & 36 & $31$ & $11,21,31,22$ & 43 & 73--80 & $11,31$ & $11,21,31$\\
2 & 16 & -- & $11,21,31,22,32$ & 23 & 37 & $11,21$ & $11,21,22$ & 44 & 81 & $11,31$ & $11,22,31$\\
3 & 17 & $11$ & $11,21,22,31$ & 24 & 38--54 & $11,21$ & $11,21,31$ & 45 & 82 & $11,31$ & $11,31,22$\\
4 & 18 & $11$ & $11,21,22,32$ & 25 & 55 & $11,21$ & $11,21,32$ & 46 & 83 & $11,31$ & $21,22,31$\\
5 & 19 & $11$ & $11,21,31,22$ & 26 & 56 & $11,21$ & $11,22,31$ & 47 & 84 & $11,31$ & $21,31,22$\\
6 & 20 & $11$ & $11,21,31,32$ & 27 & 57 & $11,21$ & $11,22,32$ & 48 & 85 & $21,22$ & $11,21,22$\\
7 & 21 & $11$ & $11,22,31,32$ & 28 & 58 & $11,21$ & $11,31,22$ & 49 & 86 & $21,22$ & $11,21,31$\\
8 & 22 & $11$ & $11,31,22,32$ & 29 & 59 & $11,21$ & $11,31,32$ & 50 & 87 & $21,22$ & $11,22,31$\\
9 & 23 & $11$ & $21,22,31,32$ & 30 & 60 & $11,21$ & $21,22,31$ & 51 & 88 & $21,22$ & $11,31,22$\\
10 & 24 & $11$ & $21,31,22,32$ & 31 & 61 & $11,21$ & $21,22,32$ & 52 & 89 & $21,22$ & $21,22,31$\\
11 & 25 & $21$ & $11,21,22,31$ & 32 & 62 & $11,21$ & $21,31,22$ & 53 & 90 & $21,22$ & $21,31,22$\\
12 & 26 & $21$ & $11,21,22,32$ & 33 & 63 & $11,21$ & $21,31,32$ & 54 & 91 & $21,31$ & $11,21,22$\\
13 & 27 & $21$ & $11,21,31,22$ & 34 & 64 & $11,21$ & $22,31,32$ & 55 & 92--99 & $21,31$ & $11,21,31$\\
14 & 28 & $21$ & $11,21,31,32$ & 35 & 65 & $11,21$ & $31,22,32$ & 56 & 100 & $21,31$ & $11,22,31$\\
15 & 29 & $21$ & $11,22,31,32$ & 36 & 66 & $11,22$ & $11,21,22$ & 57 & 101 & $21,31$ & $11,31,22$\\
16 & 30 & $21$ & $11,31,22,32$ & 37 & 67 & $11,22$ & $11,21,31$ & 58 & 102 & $21,31$ & $21,22,31$\\
17 & 31 & $21$ & $21,22,31,32$ & 38 & 68 & $11,22$ & $11,22,31$ & 59 & 103 & $21,31$ & $21,31,22$\\
18 & 32 & $21$ & $21,31,22,32$ & 39 & 69 & $11,22$ & $11,31,22$ & 60 & 104 & $22,31$ & $11,21,22$\\
19 & 33 & $22$ & $11,21,22,31$ & 40 & 70 & $11,22$ & $21,22,31$ & 61 & 105 & $22,31$ & $11,21,31$\\
20 & 34 & $22$ & $11,21,31,22$ & 41 & 71 & $11,22$ & $21,31,22$ & 62 & 106 & $31,22$ & $11,21,22$\\
21 & 35 & $31$ & $11,21,22,31$ & 42 & 72 & $11,31$ & $11,21,22$ & 63 & 107 & $31,22$ & $11,21,31$\\
\bottomrule
\end{tabular}
\medskip
\caption{The $63$ pairs of lists of payments for Proposition~\ref{fivepayments}. The first column is the number that the programs use, the second one the number of the formula.}\label{keys}
\end{table}

\emph{The names.} There are $45$ names: the five payments, the points of the six paths, and two more names on each side on which there is a payment. In the formulas $15$ and $16$ there is no payment on the left, and there are $43$ names. Let $s$ be the first payment on the left. As it is positive, there are points $w_1<w_2<s$ with $[w_1,w_2,s]=+$. If $L(s)=11$, all pairs before $s$ turn positively into $s$, and we take the first two points of $Q$ for $w_1$ and $w_2$. We choose $w_1',w_2'$ on the right in the same way. The variables for chains speak about chains of named points. Labels and ranks are those of $Q$.

The points of the paths are live points of $J_5$. Suppose that there are payments on both sides. All names strictly between a payment on the left and a payment on the right are payments or points of paths. So by (ii)
\begin{equation}\label{closedp}
\begin{gathered}
\text{a six-cup of named points strictly between two payments, one from each side,}\\
\text{is in $J_0$ if the labels at its start and at its end are positive.}
\end{gathered}
\end{equation}
In particular the paths are in $J_0$, also after the exchange of first and last points. They avoid all payments, so they are in $J_5$. In the formulas $15$ and $16$ we do not claim this. There we only use that the first and the last point of each path is a start and a last point of members of $J_5$.

\emph{The clauses.} All these formulas contain (G1)--(G7), the end rules and cells for the named starts and ends, which are the payments and the first and last points of the paths, the edge rule, (P), and the following clauses. We describe them for the left side. The dual clauses are written for the right side.
\begin{enumerate}
\item The payments on the left increase in the order in which they are made, and all paths start after the last one. $w_1<w_2$ come before the first payment $s$, and $[w_1,w_2,s]=+$. If $L(s)=11$, then $h(w_1)=0$, $h(w_2)=1$ and $A(w_2)=0$.
\item The labels of the payments are those of the lists. If a payment on the left has the label $\lambda$, no later payment on the left and no start of a path has a label $\le\lambda$. For any three of the twelve positive labels, one of them occurs at a payment or at a path, in its role.
\item Let $z$ be a payment on the left and $p,e$ the last two points of a path. Then $[z,p,e]=+$.
\item Only if there are payments on both sides: let $z$ be a payment on the left with label $\lambda$, and let $r$ be the last payment on the right. If $i$ and $e$ are names with $z<i<e<r$, $L(i)=\lambda$ and $R(e)$ positive, then there is no six-cup of named points from $i$ to $e$.
\item Only if there are payments on both sides: let $z$ and $\lambda$ be as in (4), and let $b,c$ be the second and third point of a path. If $z<i<b$ and $L(i)=\lambda$, then $[i,b,c]=-$.
\item Let $z$ be a payment on the left and $j>z$ any name. Then $h(j)\ge2$. If $I(z,j)\ge2$, then $A(j)\ge2$. If $h(z)\ge k$, then $A(j)\ge2$ or $D(z,j)\ge k+1$, for $k=1,2,3$.
\end{enumerate}
The first two statements in (2) are Lemma~\ref{lost}, and the last one is Lemma~\ref{fivecases}. In (1) the first two points of $Q$ are low with heights $0$ and $1$.
\begin{lemma}\label{paymentclauses}
The clauses \textup{(3)} to \textup{(6)} are true.
\end{lemma}
\begin{proof}
Let $J$ be the family from which $z$ is paid. Then $z$ is the first live point of $J$. Let $y$ be its last live point. By the definition of a run $[z,j,y]=+$ for $z<j<y$. We have $J_5\subseteq J$.

(3) The point $e$ is the last point of a member of $J_5$, so $e\le y$. If $e=y$, this is the chord property for $J$. Otherwise $[z,e,y]=+$ and, by nonextension for the path, $[p,e,y]=-$. In the four signs of $z<p<e<y$ the third is positive and the fourth negative. So the first one, $[z,p,e]$, is positive.

(4) Suppose that there is such a six-cup $K$. Its start $i$ has the label $\lambda$, which is positive, and $R(e)$ is positive. By \eqref{closedp} $K\in J_0$. The payments on the left that were made before $z$ are smaller than $z<i$. The payments on the right that were made before $z$ are $\ge r>e$. So $K$ avoids all payments made before $z$, and $K\in J$. So $\lambda$ occurs in $J$ at a start other than $z$, but $z$ is removable in $J$.

(5) Suppose $[i,b,c]=+$. Then $i$ and the last five points of the path are a six-cup of named points. Its last point is that of the path, which comes before $r$ and has a positive end label. Its start has the label $\lambda$, and we get a contradiction as in (4).

(6) Here we use that $z$ is protected. If $A(j)\ge2$, then $h(j)\ge2$, and nothing else is claimed. Let $A(j)\le1$. By \eqref{protect} $I(z,j)=1$. So all pairs $i,z$ turn negatively into $j$, and $D(z,j)\ge h(z)+1$. As $z$ is positive, $h(z)\ge1$, and so $h(j)\ge2$.
\end{proof}
In (4) and (5) it does not matter in which order the payments on the two sides follow one another. In (6) the name $j$ can also be a payment on the right, a point of a path or one of the additional names.

For $58$ of the $63$ pairs these clauses are enough. They are written by the program \texttt{five}. Its parameters are the number of the pair in Table~\ref{keys} and a mask, which is the sum of the following numbers: $1024$ for the labels of the payments in (2), $256$ for (5), $128$ for (4), $16$ for the names $w_1,w_2$ and $w_1',w_2'$, $8$ for (3), and $4$ for the last statement in (2). The number $2$ has no effect, but it is included, so the mask is $1438$. The other clauses are always written.

For the pairs $5$, $23$, $24$, $43$ and $55$ further clauses are added. They are the subject of the next subsection.

\subsection{Further clauses for six pairs of lists}\label{further}
Here we describe the additional clauses for the pairs $5$, $23$, $24$, $43$, $55$ of Table~\ref{keys} and for the pair $20$ of Table~\ref{keystwo}. In all these cases there are payments on both sides. We write $J$ for the last family $J_5$ (or $J_4$ in Section~\ref{movedformulas}) and call its members \emph{residual}. The five payments use five of the twelve labels, and in the moved order four of the eleven. So at most seven labels occur in $J$. By \eqref{closedp}
\begin{equation}\label{residual}
\begin{gathered}
\text{a six-cup of points of paths is residual if its start is positive}\\
\text{and its end is right-positive.}
\end{gathered}
\end{equation}

We say that two six-cups \emph{conflict} if they have the same start, or the same last point, or a common point $v$ at the same position $2,\dots,5$ such that both cross turns there are positive. By \eqref{slopes} the last condition means that the two intervals between the slopes at $v$ overlap. The paths in the network of Section~\ref{selecting} for the family $J$ are members of $J$ here: a path consists of live points of $J$, its start and its end are those of members of $J$, so their labels are positive, and it avoids all payments. By \eqref{closedp} it is in $J_0$, and hence in $J$. Conversely every member of $J$ gives a path, and two members can use the same gap if and only if they conflict. So $t$ integral paths are the same as $t$ members of $J$ without a conflict. We call this a \emph{system} of $t$ rows. So \emph{row} is another word for path. We write $s_i$ for the start and $e_i$ for the last point of the row $i$, and $s_1<\dots<s_6$.

\subsubsection*{The choice of the six rows}
Let $f$ be the largest number of start labels such that there is a system of $f$ rows whose starts have different labels, and $f'$ the same number for end labels.
\begin{lemma}\label{bothmaxima}
There is a system of six rows on which $f$ start labels and $f'$ end labels occur.
\end{lemma}
\begin{proof}
We use the circulation in the proof of Lemma~\ref{quota}(ii), with lower bounds $1$ for $f$ start labels and $f'$ end labels that attain the two maxima. The sets $S$ of nodes that contain both terminals or none of them, or the source alone, are treated as there. Let $S$ contain the sink and not the source. The sum of the lower bounds of the arcs into $S$ is at most $f+f'\le7$, and the arc from the sink to the source has capacity $6$. So only the case remains in which the sum is $7$. Then all seven labels occur in $J$, all start labels have a lower bound and their nodes are in $S$, and all nodes for end labels are not in $S$. A member of $J$ gives a path from a node in $S$ to a node outside $S$. So another arc leaves $S$, and the capacity is at least $7$.
\end{proof}
No system of six rows has more start labels or more end labels. An \emph{inversion} between the positions $j$ and $j+1$ consists of two rows with points $x<x'$ at the position $j$ and points $y>y'$ at the position $j+1$ in the same rows. Among all systems as in Lemma~\ref{bothmaxima} we choose one for which the following four numbers are as small as possible, in lexicographic order. Here points are replaced by their places in the order.
\begin{enumerate}
\item[(a)] The sum of the last points minus the sum of the starts.
\item[(b)] The sum of the fifth points minus the sum of the second points.
\item[(c)] The sum of the fourth points minus the sum of the third points.
\item[(d)] The number of inversions between consecutive positions, summed over the five pairs of positions.
\end{enumerate}
If the two points at the position $j+1$ of an inversion are exchanged together with the parts of the rows after them, the number of inversions between these positions becomes smaller, also if there are ties with other rows, and nothing changes between other positions. The exchanges in Section~\ref{pairs} keep the sets of starts and ends and the numbers (a), (b), (c) and lower (d). So the chosen system is already sorted as we need it for (P).

The formulas contain clauses which say that certain changes do not improve the system. We write them for the left side, for a row $s,b,c,d,p,e$. The reflected clauses are also written. A label is \emph{represented} if it occurs at a row, in its role. The condition ``there is no conflict'' always refers to the other rows of the system, and it is written with the signs of the cross turns. All new six-cups below consist of points of rows, so they are residual by \eqref{residual}.
\begin{enumerate}
\item[(R1)] \emph{Shorter rows.} Let $t$ be a name with $s<t<b$ that is not a start of a row. Suppose that $L(t)=L(s)$, or that $L(s)$ occurs at another row too, or that $L(t)$ is not represented. If $t$ is positive and $[t,b,c]=+$, or if $I(s,t)\ge2$, then $t,b,c,d,p,e$ conflicts at $b$ with another row. If $L(s)$ occurs at another row and $h(s)=3$, then $I(s,t)=1$.
\item[(R2)] \emph{Exchange of starts.} Let $s',b',c'$ be the first three points of another row, with $s<s'$ and $b'<b$. Then $[s',b,c]=-$, or $[s,b',c']=-$, or $s',b,c$ conflicts at $b$ with another row.
\item[(R3)] \emph{Moving inner points.} Let $t$ be a name that is not on the row with $b<t<c$. Then $t$ cannot replace $b$: one of the new consecutive triples is negative, or there is a conflict at one of the positions $2,3$. The same for $c<t<d$ and $c$, with the positions $2,3,4$.
\item[(R4)] \emph{Exchange of tails.} Let two rows have an inversion between the positions $2$ and $3$, or $3$ and $4$. Then after the exchange of the tails one of the new consecutive triples is negative, or one of the two new rows has a conflict with a third row at one of the two positions.
\end{enumerate}
\begin{lemma}
The clauses \textup{(R1)} to \textup{(R4)} are true.
\end{lemma}
\begin{proof}
(R1) Let $I(s,t)\ge2$. Then $[i,s,t]=+$ for some $i<s$, so $t$ is positive. By nonextension $[i,s,b]=-$. The four signs of $i<s<t<b$ give $[s,t,b]=-$. As $[s,b,c]=+$, the four signs of $s<t<b<c$ give $[t,b,c]=+$. So in all cases $K=(t,b,c,d,p,e)$ is a six-cup with a positive start, and it is residual. Suppose that $K$ has no conflict. Then we can replace the row by $K$. In the three cases the number of represented start labels does not become smaller. It cannot become larger, because $f$ is a maximum. The end labels do not change. The number (a) becomes smaller, which contradicts the choice of the system. So $K$ has a conflict. It has no new conflict at the positions $3$ to $6$, and $t$ is not a start of a row. So the conflict is at $b$.

Let $h(s)=3$ and $I(s,t)\ge2$. Suppose that $K$ conflicts at $b$ with a row $x,b,z,\dots$. Then $[t,b,z]=[x,b,c]=+$. By Lemma~\ref{edgerule}(ii) $[s,b,z]=+$. So the row $s,b,c,\dots$ conflicts with it too, a contradiction.

(R2) If the two signs are positive, $s',b,c,\dots$ and $s,b',c',\dots$ are six-cups with positive starts, and the sets of starts and ends do not change. The numbers (a), (b), (c) do not change, and (d) becomes smaller. So there is a conflict. By nonextension $[s,s',b']=-$, so by \eqref{slopes} $\mu(s,b')>\mu(s',b')$, and at $b'$ the interval of slopes has become smaller. So the conflict is at $b$.

(R3) Replacing $b$ by $t$ does not change (a) and lowers (b), and replacing $c$ by $t$ does not change (a) and (b) and lowers (c). The labels do not change.

(R4) The numbers (a), (b), (c) and the represented labels do not change, and (d) becomes smaller. The two new rows do not conflict with each other at the two positions, because the points of the two rows at these positions are different. At the other positions nothing changes.
\end{proof}

\subsubsection*{Labels that are not represented}
We call a row \emph{single}, with respect to starts, if its start label does not occur at another row. Suppose that a start label $\delta$ occurs in $J$ and is not represented.
\begin{lemma}\label{single}
Every member of $J$ whose start has the label $\delta$ conflicts with a single row.
\end{lemma}
\begin{proof}
For a set $S$ of start labels that occur in $J$ let $r(S)$ be the largest size of a system of members of $J$ whose start labels are in $S$, where labels may be repeated. By the formula for $f$ in the proof of Lemma~\ref{quota}(ii), applied to $S$ alone, there is a system with one row for each label in $S$ if and only if $r(S')\ge|S'|$ for all $S'\subseteq S$. Let $R_0$ be the set of represented start labels. As $f=|R_0|$ is a maximum, there is no such system for $R_0\cup\{\delta\}$. Let $C\subseteq R_0\cup\{\delta\}$ be a smallest subset without such a system. Then $\delta\in C$ and $r(C)=|C|-1$. We have $|C|\ge2$, because $\delta$ occurs in $J$. If a label in $C\setminus\{\delta\}$ occurred at two of our rows, these two and one row for each other label in $C\setminus\{\delta\}$ would be a system of $|C|$ rows with labels in $C$, a contradiction. So the labels in $C\setminus\{\delta\}$ belong to single rows. If the given member had no conflict with these $|C|-1$ rows, we would again have a system of size $|C|$.
\end{proof}
This gives the following clauses. Let $t$ be a point of a row such that the label $L(t)$ is positive and not represented.
\begin{enumerate}
\item[(R5)] If there is a six-cup of named points from $t$ to a right-positive point of a row, some row is single. If $t<b$ for a row $s,b,c,\dots$ that is not single, and $[t,b,c]=+$, then $t,b,c$ conflicts at $b$ with a single row.
\item[(R6)] There is no six-cup $t=x_1,x_2,\dots,x_6$ of points of rows such that $x_6$ is right-positive and, for $j=2,\dots,6$, $x_j$ is not the point at the position $j$ of a single row. This is written with variables that say that there is a cup $x_1,\dots,x_{j+1}$ of this kind, up to $x_j$, with a given last edge.
\end{enumerate}
In the second case of (R5) the six-cup $t,b,c,d,p,e$ has the same edges as the row from $b$ on, so a conflict can only be at $b$, and $t$ is not the start of a single row. The points of the cup in the first case lie strictly between two payments, one from each side, so the cup is residual by \eqref{closedp}. Both clauses are Lemma~\ref{single}. In (R6) a common point at the same position is only a necessary condition for a conflict. This makes the clause weaker.

\subsubsection*{Joining chords}
For two names $x<y$ we say that $x,y$ is a \emph{chord} if $[x,j,y]=+$ for all $j$ with $x<j<y$. There is a variable for the pairs $s_i,e_j$ with this meaning.
\begin{enumerate}
\item[(R7)] The pair $s_i,e_i$ is a chord. If $s_i,e_j$ and $s_k,e_l$ are chords and $s_i<s_k<e_j<e_l$, then $s_i,e_l$ is a chord. The same holds if $s_i<s_k=e_j<e_l$ and $[s_i,s_k,e_l]=+$.
\item[(R8)] Let $x<y$ be two starts and $z<u$ two last points of rows, with $y<u$, $x<z$ and $I(x,y)+O(z,u)\ge6$. If $[x,y,u]=[x,z,u]=+$, in particular if $x,u$ is a chord, then $z<y$. If $z<y$ and $[x,z,u]=+$, then $[x,z,y]=+$. If $z<y$ and $[x,y,u]=+$, then $[z,y,u]=+$. If $z<y$ and $x,u$ is a chord, then $A(y)\ge2$ and $B(z)\ge2$.
\item[(R9)] Let $x<z<y<u$ be as in (R8), with $I(x,y)\ge3$, $O(z,u)\ge3$ and $[x,y,u]=[x,z,u]=+$. Then $[x,z,y]=[z,y,u]=+$, $A(y)\ge2$, $B(z)\ge2$, all four ranks of $z,y$ are at least $2$, and
\[
I(x,z)+O(y,u)\le4,\qquad I(x,z)+O(z,y)\le5,\qquad I(z,y)+O(y,u)\le5 .
\]
For $k=2,3$: if $A(x)\ge k$ and $h(z)\le k$, then $I(z,y)\ge4$, and if $B(u)\ge k$ and $g(y)\le k$, then $O(z,y)\ge4$.
\end{enumerate}
\begin{lemma}\label{joining}
The clauses \textup{(R7)} to \textup{(R9)} are true.
\end{lemma}
\begin{proof}
(R7) Let $x<u<v<y$, where $x,v$ and $u,y$ are chords. Then $[x,u,v]=[u,v,y]=+$, so $x,u,v,y$ is a cup. If $x<j<v$, then $[x,j,v]=[x,v,y]=+$, and the four signs of $x<j<v<y$ give $[x,j,y]=+$. If $v<j<y$, then $[x,u,y]=[u,j,y]=+$, and the four signs of $x<u<j<y$ give the same. The case $u=v$ is similar.

(R8) Let $I(x,y)\ge r$ and $O(z,u)\ge6-r$. If $y=z$, a cup with $r$ edges and one with $6-r$ edges form a seven-cup, because $[x,y,u]=+$. Let $y<z$. In the four signs of $x<y<z<u$ the second and the third are positive, so $[x,y,z]=+$ or $[y,z,u]=+$. In the first case $I(x,z)\ge r$, and $[x,z,u]=+$ gives $I(z,u)\ge r+1$. In the second case $O(y,u)\ge6-r$, and $O(x,y)\ge7-r$. Both contradict \eqref{sums}. So $z<y$. If $[x,z,u]=+$ and $[x,z,y]=-$, then $I(x,z)\ge I(x,y)\ge r$ and $I(z,u)\ge r+1$, a contradiction. The next claim is the reflection. As $z$ is an end and $y$ a start, $D(z,y),W(z,y)\ge2$ by the end rules. The two signs give $I(z,y),O(z,y)\ge2$. So $A(y)\ge2$ and $B(z)\ge2$.

(R9) The first claims are contained in (R8). From the two signs we get $I(z,y)\ge I(x,z)+1$ and $O(z,y)\ge O(y,u)+1$, and \eqref{sums} gives the three inequalities. Let $A(x)\ge k$. There is $w<x$ with $I(w,x)\ge2$ and $D(w,x)\ge k$. If $h(z)\le k$, then $[w,x,z]=+$. So $I(x,z)\ge3$ and $I(z,y)\ge4$. The last claim is the reflection.
\end{proof}

\subsubsection*{Rows with a common interval}
Consider a set of $k\ge2$ rows, let $s$ be the last one of their starts and $e$ the first one of their last points, and suppose $s<e$. We say that the row $i$ of this set is a \emph{left row} if $I(s_i,t)\le2$ for all names $t$ with $s_i<t\le s$, and a \emph{right row} if $O(t,e_i)\le2$ for all names $t$ with $e\le t<e_i$. We also use the weaker notions in which $t$ is only a start or only a last point, respectively, of a row of the set.

\begin{lemma}\label{common}
\begin{enumerate}
\item[(i)] Every row of the set is a left row or a right row. The row that starts at $s$ is a left row, and the row that ends at $e$ is a right row. If $i$ and $j$ are rows of the set with $s_i<s_j$ and $e_i<e_j$, then $i$ is a left row or $j$ is a right row. At least one row is both.
\item[(ii)] The labels of the starts of the left rows are different, and so are the labels of the last points of the right rows. So at least $k+1$ labels are represented at the rows of the set. A left row whose start label is $33$ starts at $s$, and a right row whose end label is $33$ ends at $e$.
\item[(iii)] Suppose that only $k+1$ of the twelve labels, or of the eleven labels in Section~\textup{\ref{movedformulas}}, are neither labels of payments nor lost. Then exactly one row is both a left and a right row, $L(s)=33$ and $R(e)=33$, and the weaker notions are equivalent to the stronger ones. 
\item[(iv)] If $i$ is not a right row, then $I(s_i,t)\le2$ for all $t$ with $s_i<t\le e$. If it is not a left row, then $O(t,e_i)\le2$ for all $t$ with $s\le t<e_i$.
\end{enumerate}
The statements \textup{(i)} and \textup{(ii)} also hold for the weaker notions.
\end{lemma}
\begin{proof}
(i) If $i$ is neither, there are $t\le s$ and $t'\ge e$ with $I(s_i,t)\ge3$ and $O(t',e_i)\ge3$. By Lemma~\ref{mixed}(ii) $t'<t$, against $s<e$. The second claim is clear. Let $s_i<s_j$ and $e_i<e_j$. As $s_j\le s<e\le e_i$, $s_i,e_j$ is a chord by (R7), and we argue in the same way for this chord. Now let $i$ start at $s$ and $j$ end at $e$. If $i=j$, this row is both. Otherwise $s_j<s_i$ and $e_j<e_i$. So $j$ is a left row or $i$ is a right row, and this row is both.

(ii) Let $s_i<s_j$ be the starts of two rows, where $i$ is a left row. Then $I(s_i,s_j)\le2$, and by Lemma~\ref{equal} $L(s_i)\ge L(s_j)$ does not hold. This gives the claims on labels. The number of left rows plus the number of right rows is at least $k+1$ by (i).

(iii) Only these $k+1$ labels can occur in $J$. So the number of left rows plus the number of right rows, in the weaker sense, is at most $k+1$, and in the stronger sense it is at least $k+1$. So both numbers are $k+1$, and the notions agree. By (i) exactly one row is both. Moreover all $k+1$ labels occur at left and right rows, in their roles. The labels $33$ are among them, because $33$ is never paid or lost. We use the last claim of (ii).

(iv) Let $O(t',e_i)\ge3$ with $t'\ge e$. If $I(s_i,t)\ge3$, then $t'<t$ by Lemma~\ref{mixed}(ii).
\end{proof}
The programs write this lemma as follows.
\begin{enumerate}
\item[(R10)] For each set of at least two rows with $s<e$: Lemma~\ref{common}(i) and the count in (ii) for the weaker notions. If only $k+1$ labels are available, also (iii) and (iv), for all names $t$.
\item[(R11)] For each set of at least three rows with $s<e$: Lemma~\ref{common}(i) for the stronger notions with all names $t$, and the last claim of (ii). For all six rows, if $s<e$: at most two rows are both a left and a right row, $L(s)=33$ or $R(e)=33$, and (iv).
\end{enumerate}
In (R11) with six rows there are at least seven left and right rows, counted twice if necessary, and at most seven labels. So we are in the situation of (iii), and the clauses are weaker than that.

\subsubsection*{After a payment with label $21$ or $31$}
Let $a$ be a payment on the left with $L(a)=21$ or $31$, and let $y>a$ be a point with $A(y)\le1$. If $u<y$, then $I(u,y)=1$ or $D(u,y)=1$. In the first case all pairs $i,u$ with $i<u$ turn negatively into $y$, and we call $u$ \emph{negative}. In the second case they turn positively, and $u$ is \emph{positive with respect to $y$}. If $i<j<y$ are of different kinds, the four signs of $x<i<j<y$ show that all pairs $x,i$ turn into $j$ with the sign that belongs to $i$. By \eqref{protect} $a$ is negative. An end before $y$ is negative by nonextension, because $D(u,y)\ge2$.

\begin{enumerate}
\item[(R12)] Let $L(a)=21$ and $L(y)=31$, where $y$ is a later payment on the left or a start of a row. Let $u$ be a name with $a<u<y$. If $h(u)\le2$, then $I(u,y)=1$, $D(u,y)\ge3$, $L(u)=22$ and $I(a,u)\ge2$. If $h(u)\ge3$, then $D(u,y)=1$, $I(u,y)\ge2$, $I(a,u)=1$, $D(a,u)\ge3$, and $u$ is not a named end. If $u<a$ and $h(u)\ge3$, we also have $D(u,y)=1$ and $I(u,y)\ge2$. Let $a<i<j<y$ be names. If $h(i)\le2<h(j)$, then $I(i,j)=1$, $D(i,j)\ge3$, and all named pairs $x,i$ turn negatively into $j$. If $h(j)\le2<h(i)$, then $D(i,j)=1$, $I(i,j)\ge2$, all named pairs $x,i$ turn positively into $j$, and $I(i,j)\ge3$ if $i$ is positive. If $h(i),h(j)\le2$, then $I(i,j)\ge3$. If $i$ is a named end and $h(j)\le2$, then $W(i,j)\ge3$ and $g(i)\ge3$.
\item[(R13)] Let $L(a)=31$, and let $y$ be a point of a row with $A(y)\le1$. Then $h(y)=4$. Let $u<y$ be a point of a row. If $h(u)=4$, then $D(u,y)=1$, $D(a,u)=4$, $I(a,u)=1$, and $u$ is not an end. If $h(u)\le3$, then $I(u,y)=1$. Let $i<j$ be two points of rows before $y$, or $j=y$. If $h(i)\le3<h(j)$, then $I(i,j)=1$. If $h(j)\le3<h(i)$, then $D(i,j)=1$. If the last point $e$ of a row $s,\dots,e$ has $A(e)\le1$, then the four inner points of the row have height $4$, and no start and no last point of another row lies strictly between $s$ and $e$.
\end{enumerate}
\begin{lemma}\label{afterpay}
The clauses \textup{(R12)} and \textup{(R13)} are true.
\end{lemma}
\begin{proof}
(R12) As $y$ is a start with $L(y)=31$, $A(y)=1$ and $h(y)=3$. Let $u$ be negative. Then a cap that ends at $u$ can be extended by $y$, so $h(u)\le2$. Let $a<u$ be positive with respect to $y$. As $a$ is negative, $[x,a,u]=-$ for all $x<a$. So $D(a,u)\ge h(a)+1\ge3$ and $I(a,u)=1$. So $h(u)\ge3$. Hence the two kinds after $a$ are distinguished by the height. For $u<a$ with $h(u)\ge3$ we get again that $u$ is not negative. Let $a<u<y$ be negative. By (6) of Section~\ref{budgetformulas} $h(u)\ge2$, so $h(u)=2$ and $D(u,y)\ge3$. If $I(a,u)=1$, then $D(a,u)\ge3$, a contradiction. So $I(a,u)\ge2$, and by (6) $A(u)\ge2$, that is, $L(u)=22$.

The claims on $i<j$ of different kinds follow from the remark on the signs, with $D(i,j)\ge h(i)+1\ge3$ in the first case. In the second case $I(i,j)\ge2$, and $\ge3$ if a three-cup ends at $i$. If both are negative, $L(i)=L(j)=22$, and we use Lemma~\ref{equal}. Let $i$ be an end and $j$ negative. Let $f$ be the point after $y$ on a six-cup that starts at $y$. By nonextension $[j,y,f]=-$, and $[i,j,y]=-$ because $j$ is negative. So $i,j,y,f$ is a cap, $W(i,j)\ge3$ and $g(i)\ge3$.

(R13) By \eqref{protect} $I(a,y)=1$, and so $D(a,y)\ge h(a)+1=4$ and $h(y)=4$. If $u$ is negative, $D(u,y)\ge h(u)+1$, and so $h(u)\le3$. All points $u$ of rows come after $a$. If $u$ is positive with respect to $y$, then $[x,a,u]=-$ for all $x<a$, and $D(a,u)\ge h(a)+1=4$. So $h(u)=4$. This gives the claims on $u$. For $i<j<y$ of different kinds we use the remark on the signs again. If $j=y$, the claims are those for $u=i$. Finally let $e$ be the last point of a row with $A(e)\le1$. Let $j$ be a point of a row with $s<j<e$. By the chord property $[s,j,e]=+$, so $I(j,e)\ge2$, and $D(j,e)=1$ because $A(e)\le1$. So $j$ is positive with respect to $e$. Hence its height is $4$, and it is not a start. It is not an end either, because $D(j,e)\ge2$ for an end $j<e$.
\end{proof}

\subsubsection*{A last point before a start}
\begin{enumerate}
\item[(R14)] Let $e<y$ be a last point and a start of rows. Then $I(e,y)\ge2$ or $O(e,y)\ge2$. If $I(e,y)=1$, then $L(e)=22$, $D(e,y)\ge3$ and $h(y)\ge3$. If $O(e,y)=1$, then $R(y)=22$, $W(e,y)\ge3$ and $g(e)\ge3$. If $L(y)=31$, then $I(e,y)=1$ and $L(e)=22$. If $R(e)=31$, then $O(e,y)=1$ and $R(y)=22$. So $L(y)=R(e)=31$ is impossible.
\item[(R15)] Let $e<y$ be as in (R14), and let $w>y$ be a start of a row. If $D(e,y)\ge3$, then $[e,y,w]=+$. If $[e,y,w]=-$, then $h(w)\ge3$ and $D(y,w)\ge3$, and $I(e,y)\ge3$ if $A(e)\ge2$. If moreover $w'>w$ is a start of a row, then $[y,w,w']=+$, and $I(w,w')\ge3$ if $I(y,w)\ge2$. The reflected clauses are written for last points of rows before $e$.
\item[(R16)] Let $v<e<y<w$, where $v,e$ are last points and $y,w$ starts of rows. Then $[v,e,y]=+$ or $[e,y,w]=+$. For $k=1,\dots,4$: if $I(e,y),O(e,y)\ge k$, then $O(v,e)\ge k+1$ or $I(y,w)\ge k+1$. If $I(v,e),O(y,w)\ge k$, then $I(e,y)\ge k+1$ or $O(e,y)\ge k+1$. If both signs are positive, then $I(v,e)+O(y,w)\le4$.
\end{enumerate}
\begin{lemma}\label{separated}
Suppose that on each side a payment has the label $21$ or $31$. Then every point $j$ of a row has $h(j),g(j)\ge2$. If $h(j)=2$, then $L(j)=22$, and if $g(j)=2$, then $R(j)=22$. The clauses \textup{(R14)} to \textup{(R16)} are true.
\end{lemma}
\begin{proof}
Let $a$ be the payment on the left. By (6) $h(j)\ge2$, and $A(j)\ge2$ or $D(a,j)\ge h(a)+1\ge3$. This is the first claim, and the second one is its reflection.

(R14) By the end rules $D(e,y),W(e,y)\ge2$. If $I(e,y)=1$, then $[x,e,y]=-$ for all $x<e$, and $D(e,y)\ge h(e)+1\ge3$. As $h(y)\le3$, we get $h(e)=2$, $L(e)=22$ and $h(y)=3$. The case $O(e,y)=1$ is the reflection. Both together contradict $D(e,y)+W(e,y)\le5$. If $L(y)=31$, then $A(y)=1$, and $D(e,y)\ge2$ gives $I(e,y)=1$. The last claims are the reflection and a consequence.

(R15) Let $[e,y,w]=-$. Then $D(y,w)\ge D(e,y)+1\ge3$. As $w$ is a start, $D(y,w)=3$, $D(e,y)=2$ and $h(w)=3$. If $A(e)\ge2$, there is $x<e$ with $I(x,e),D(x,e)\ge2$. If $[x,e,y]=-$, then $D(e,y)\ge3$, a contradiction. So $[x,e,y]=+$ and $I(e,y)\ge3$. If $[y,w,w']=-$, then $D(w,w')\ge4$, but $w'$ is a start. The last claim follows.

(R16) Let $x$ be the point before $v$ on its row and $z$ the point after $w$. By nonextension $[x,v,e]=[y,w,z]=-$. If both signs in question are negative, $x,v,e,y,w,z$ is a six-cap. The other claims follow from \eqref{grow} and \eqref{sums}. For example, let $I(e,y),O(e,y)\ge k$. If $[e,y,w]=+$, then $I(y,w)\ge k+1$, and if $[v,e,y]=+$, then $O(v,e)\ge k+1$.
\end{proof}

\subsubsection*{Counting with two cuts}
For a point $t$ of a row let $l(t)$ be the number of positive start labels $\lambda$ that are not $\le$ the label of a payment on the left and for which $\lambda\ge L(t)$ does not hold. Let $r(t)$ be the corresponding number of end labels. For a row $i$ and a point $t$ of a row we say that $i$ is a \emph{left row for $t$} if $s_i\le t$ and $I(s_i,j)\le2$ for all points $j$ of rows with $s_i<j\le t$. The notion of a \emph{right row for $t$} is the reflection.
\begin{enumerate}
\item[(R17)] If $i$ is a left row for $t$ and $s_i<t$, then $L(s_i)\ge L(t)$ does not hold. At most $l(t)$ rows are left rows for $t$ and start before $t$. If $s_i\le t\le e_i$, then $i$ is a left row or a right row for $t$. If $s_i<s_j<e_i<e_j$ and $s_i\le t\le e_j$, then $i$ is a left row or $j$ is a right row for $t$.
\item[(R18)] Let $s$ be a start and $e$ a last point of rows with $s\le e$. Consider the rows $i$ with $s_i\le s$ and $e\le e_i$. Let $\delta=1$ if the row that starts at $s$ is one of them, and $\varepsilon=1$ if the row that ends at $e$ is one of them, and let $\delta=0$ and $\varepsilon=0$ otherwise. If $s<e$ let $\eta=\delta\varepsilon$, and let $\eta=0$ if $s=e$. The number of these rows is at most $l(s)+r(e)+\delta+\varepsilon-\eta$.
\end{enumerate}
\begin{lemma}\label{twocuts}
The clauses \textup{(R17)} and \textup{(R18)} are true.
\end{lemma}
\begin{proof}
(R17) If $t$ is positive, the first claim is Lemma~\ref{equal}. If $t$ is low, all pairs before $t$ turn negatively into $t$, so $h(t)\ge h(s_i)+1$, and the claim holds too. The starts of left rows for $t$ before $t$ have different labels, by the same lemma, and these labels are not $\le$ the label of a payment. The other claims are proved as Lemma~\ref{common}(i), and in the last one we use that $s_i,e_j$ is a chord.

(R18) Each of these rows is a left row for $s$ or a right row for $e$, by Lemma~\ref{mixed}(ii), because $s\le e$. At most $l(s)+\delta$ of them are left rows for $s$, and at most $r(e)+\varepsilon$ are right rows for $e$. Let $s<e$ and $\delta=\varepsilon=1$. The row $i$ that starts at $s$ is a left row for $s$, and the row $j$ that ends at $e$ is a right row for $e$. If $i=j$, this row is counted twice. Otherwise $s_j<s_i<e_j<e_i$, so $s_j,e_i$ is a chord, and $j$ is a left row for $s$ or $i$ is a right row for $e$. So some row is counted twice.
\end{proof}

\subsubsection*{Four starts and last points}
\begin{enumerate}
\item[(R19)] Let $x<y$ be payments on the left or starts of rows, and $z<u$ payments on the right or last points of rows. Suppose $y<z$. If $[x,y,u]=[x,z,u]=+$, then $I(x,y)+O(z,u)\le5$, and if the two signs are negative, $D(x,y)+W(z,u)\le4$. If $[x,y,z]=[y,z,u]=+$, then $I(x,y)+O(z,u)\le4$, and if the two signs are negative, $D(x,y)+W(z,u)\le3$.
\item[(R20)] Suppose that on each side a payment has the label $21$ or $31$. Let $x<y<z<u$ be as in (R19), all four on rows, with $[x,y,z]=[y,z,u]=+$. If $I(x,y)\ge3$, or if $L(x)\ge L(y)$, then $R(u)=22$ and $g(z)\ge3$. If $O(z,u)\ge3$, or if $R(u)\ge R(z)$, then $L(x)=22$ and $h(y)\ge3$.
\item[(R21)] Let $s,b$ be the first two points of a row with $h(s)=3$ and a positive label, and let $t$ be a positive point of a row with $s<t<b$ that is not the start of a row. If $L(s)$ occurs at another row, then $h(t)=4$. Moreover $L(t)\neq L(s)$.
\end{enumerate}
\begin{lemma}\label{fourpoints}
The clauses \textup{(R19)} to \textup{(R21)} are true.
\end{lemma}
\begin{proof}
(R19) The first claim is contained in the proof of (R8), and the second one is the same statement with the signs exchanged. The third one follows from $I(y,z)\ge I(x,y)+1$ and $O(y,z)\ge O(z,u)+1$, and the last one in the same way.

(R20) By the assumption on the payments Lemma~\ref{separated} applies. By Lemma~\ref{equal} $L(x)\ge L(y)$ implies $I(x,y)\ge3$. Let $I(x,y)\ge3$. Then $O(z,u)=1$ by (R19), and $[z,u,v]=-$ for all $v>u$. So $W(z,u)\ge g(u)+1$ and $g(z)\ge g(u)+1$. As $g(z)\le3$ and $g(u)\ge2$ by Lemma~\ref{separated}, $g(u)=2$, $R(u)=22$ and $g(z)=3$. The other claim is the reflection.

(R21) If $I(s,t)=1$, then $D(s,t)\ge h(s)+1=4$, so $h(t)=4$, and in particular $L(t)\neq L(s)$. If $I(s,t)\ge2$, then as in the proof of (R1) $t,b,c,d,p,e$ is a residual six-cup without a conflict. If $L(s)$ occurs at another row or $L(t)=L(s)$, this contradicts (R1).
\end{proof}

\subsubsection*{Splitting the pairs 24, 43, 55 and 20}
Let $s$ be the last one of the six starts and $e$ the first one of the six last points. We distinguish $s<e$, $s=e$ and $e<s$. In the last case let $m$ be the number of starts of rows that come after some last point of a row, and $m'$ the number of last points that come before some start. Both are between $1$ and $5$, since the first start and the last one of the last points are not counted. The last parameter of the programs is $0$ for $s<e$, $1$ for $s=e$, and it has two digits for $e<s$. The first digit describes $m$ and the second one $m'$. Here $1,\dots,5$ stand for this number, $6$ means at least $2$, and $7$ means at least $3$. So the seven words
\[
11,\quad16,\quad61,\quad22,\quad27,\quad72,\quad77
\]
describe a partition of all cases with $e<s$. For the pair $24$ the word $77$ is replaced by the nine words $33$, $34$, $35$, $43$, $44$, $45$, $53$, $54$, $55$.

For the pairs $43$ and $55$ only the labels $22,32,33$ are left on each side. If $s<e$, at least seven labels occur at the six rows by Lemma~\ref{common}(ii). So this case is impossible, and there are eight formulas for each of the two pairs. For the pairs $24$ and $20$ the labels $22,31,32,33$ are left on one side and $22,32,33$ on the other one. So there are $1+1+15=17$ formulas for the pair $24$ and $9$ for the pair $20$. In (R10) the number of available labels is $7$ for the pairs $24$ and $20$ and $6$ for the pairs $43$ and $55$, so that (iii) is used for sets of six or of five rows, respectively. Table~\ref{refined} says which clauses are contained in which formulas.

\begin{table}[!ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
formulas & pair & case & clauses besides (1) to (6)\\
\midrule
19, 37 & 5, 23 & no distinction & (R1)--(R6)\\
38 & 24 & $s<e$ & (R1)--(R8), (R10)\\
39 & 24 & $s=e$ & (R1)--(R12)\\
40--54 & 24 & $e<s$, fifteen words & (R1)--(R21)\\
73, 92 & 43, 55 & $s=e$ & (R1)--(R21)\\
74--80, 93--99 & 43, 55 & $e<s$, seven words & (R1)--(R21)\\
131, 132 & 20 in Table~\ref{keystwo} & $s<e$, $s=e$ & (R1)--(R21)\\
133--139 & 20 in Table~\ref{keystwo} & $e<s$, seven words & (R1)--(R21)\\
\bottomrule
\end{tabular}
\medskip
\caption{The formulas with further clauses. Clauses that speak about a payment with label $21$ or $31$ are written if there is one.}\label{refined}
\end{table}
The formulas are written by the programs \texttt{five\_basis}, \texttt{five\_overlap}, \texttt{five\_touch}, \texttt{five\_apart}, \texttt{five\_six} and \texttt{moved\_split}. The mask \texttt{63} for \texttt{five\_basis} means that all of (R1) to (R6) are written: $1$ for (R1), $2$ for (R2), $4$ for (R3), $8$ for (R4), $16$ for (R5) and for the use of the two maxima $f,f'$ in (R1), and $32$ for (R6). The other programs always use $63$.

All $93$ formulas $15$ to $107$ are unsatisfiable, and Proposition~\ref{fivepayments} is proved.

\FloatBarrier
\subsection{Formulas 108 to 111: Proposition~\ref{fourcases}}
Here the names stand for the names of a normal system in which one of the four cases of Section~\ref{left} holds. There are $18$ names for the points of the lists $E_A,E_B,E_C$ and $18$ names for the points of $R_A,R_B,R_C$. The points in the lists are all different by Lemma~\ref{sixchosen}(i). The others may coincide with each other or with points of the lists, but not with $A,B,C$. In formula $108$ there are nine more names and in formula $109$ three more, see (9). So there are $45$, $39$, $36$ and $36$ names. The formulas $108,109,110,111$ belong to the words $111,112,122,222$.

There are variables for $\chi$ and for the equality of names, and for each view variables for its order, signs, ranks and chains. The variables for chains are about all chains of the view. The clauses say:
\begin{enumerate}
\item In each view (G1)--(G7) hold. If $i$ comes before $j$ in the view from $D$, then $\chi(D,i,j)=-$. If $i<j<k$ in a view, $[i,j,k]=\chi(i,j,k)$.
\item $X$ begins with $B$ and ends with $C$. The points of $E_B$ are in this order in $X$, those of $E_C$ in the reverse order, and the five points of $E_A$ other than $A$ are between the last point of $E_B$ and the last point of $E_C$. This holds because these five points are not in the openings at $B$ and $C$: by Lemma~\ref{pieces} and \eqref{hopt} each opening has at most $17$ points, and $n\ge45$. The same for $T$ and $V$.
\item $H_C$ is the second or the third point of $E_B$, as given by $\delta_C$ (Lemma~\ref{sixchosen}(ii)), and all pairs before it turn positively into it in $X$. $H_B$ is low in $X$. Rotated for the other views.
\item Exactly four points of $E_B$ are low in $X$, where lowness is expressed by the signs of the triples in $E_B$, and $I_X(i,j)\le2$ for $i<j$ in $E_B$. This is Lemma~\ref{sixchosen}(i). Rotated for $C$ and $A$.
\item $R_B$, read backwards, is a cup in $V$. Its points come after $E_A$ and before $E_B$, and not before $H_A$. Its last point in $V$ is $s$. It is right-low in $V$, and $W_V(s,j)\le3$ for all $j$, by the end rules.
\item In $X$ the points of $R_B$ come after $E_B$, $s<f<g$, $[s,f,g]=-$, and $[B,j,s]=+$ for the points $j\neq B$ of $E_B$. In the formulas $108$ and $109$ all pairs in $E_B$ turn positively into $s$.
\item In $T$ we have $C<g<f<s<H_C$, $[C,g,f]=[C,f,s]=-$ and $[g,f,s]=+$. The clauses (5) to (7) are Lemma~\ref{privates}. The rotated clauses for $R_C$ and $R_A$ are also written.
\item Only in the formulas $108$ and $109$: let $\delta_C=1$. The third and the fourth point of $E_B$ are low in $X$, and all pairs of the first four points turn positively into the fifth. A name that is not one of the $18$ is equal to a point of $E_B$ or comes after $E_B$ in $X$, and the same holds in $\rV$. This is Lemma~\ref{sixchosen}(iii): the points of $E_B$ are the first six points of $X$ and of $\rV$. The rotated clauses are written for $\delta_A=1$ and $\delta_B=1$.
\item Only in the formulas $108$ and $109$: let $\delta_B=1$, and let $A,H_B,P,Q,r$ be the first five points of $E_A$. In $X$ we have $r<H_B<P<Q$, $O(r,H_B)=5$, $[r,P,Q]=+$, $O(r,P)=5$, $O(P,Q)\ge4$, and $[i,r,H_B]=[i,r,P]=-$ for $i<r$. The rotated clauses are written for $\delta_C=1$ and $\delta_A=1$. In formula $108$ in all three views, and in formula $109$ in the view $X$, there are three more names $c,d,e$. They come after $E_B$ and before $C$, $r<P<Q<c<d<e$ is a cup of $X$, and the $k$-th edge of this cup has $O\ge6-k$. This is Lemma~\ref{seconds}. The signs $[i,r,\cdot]=-$ are nonextension for the two six-cups that begin with $r,H_B$ and with $r,P$.
\end{enumerate}
In (5) the point $s$ is the end of a six-cup of $V$, so no five-cap of $V$ begins with it. In (2) and (5) we use that the points of $R_B$ come after the piece at $B$ in $Y$, and that $H_A$ comes after $D_A$ in $V$ by Lemma~\ref{pieces}. The program \texttt{corners\_tail} writes the formulas $108$ and $109$, and \texttt{corners} the formulas $110$ and $111$. The first parameter is the word $\delta_A\delta_B\delta_C$. In the second one the first digit is the number of views in which names $c,d,e$ of (9) are added, and the second digit is the number of these names in each view. The parameter \texttt{0} means that (8) and (9) are left out. In formula $110$ the additional facts for $\delta_A=1$ are not used. The four formulas are unsatisfiable. This proves Proposition~\ref{fourcases}.

\subsection{Formulas 112 to 197: Proposition~\ref{fourmoved}}\label{movedformulas}
We work in the order $M$ of Section~\ref{right}, with the family $\cJ'$ defined there, and suppose that there is a protected run $J_0=\cJ',\dots,J_4$ in $M$ with $\tau(J_4)\ge6$. The end label $11$ does not occur in $\cJ'$. So there are $6+5=11$ labels. On the right the labels are $21,22,31,32,33$, and a label is called lost there only if it is one of these five. Lemma~\ref{lost} and its proof hold.

\begin{lemma}\label{fourcases4}
Choose six paths for $J_4$ in $M$ as in Lemma~\textup{\ref{quota}(ii)}. At most two of the eleven labels are neither the label of a payment nor a label of a path. The lists of the labels of the payments are one of the $78$ pairs in Table~\textup{\ref{keystwo}}.
\end{lemma}
\begin{proof}
There are four payments and at least five labels at the paths, and by Lemma~\ref{lost} these nine labels are different. This is the first claim, and at most two labels are lost. For $k=0,\dots,4$ payments on the left and $4-k$ on the right we use the first table in \eqref{listcounts} on the left and the second one on the right. The numbers of pairs are
\[
\begin{gathered}
2,\qquad 1\cdot(2+4)+1\cdot(2+4)+2\cdot2=16,\qquad 1\cdot(2+2+3)+4\cdot(2+2)+2\cdot2=27,\\
2\cdot(1+2)+4\cdot(1+2)+7\cdot1=25,\qquad 2+6=8 .
\end{gathered}
\]
Together these are $78$. The order in Table~\ref{keystwo} is the same as in Table~\ref{keys}.
\end{proof}

\begin{table}[!ht]
\centering\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}rrll@{\hspace{1.4em}}rrll@{\hspace{1.4em}}rrll@{}}
\toprule
key & no. & left & right & key & no. & left & right & key & no. & left & right\\
\midrule
1 & 112 & -- & $21,22,31,32$ & 27 & 146 & $11,22$ & $21,31$ & 53 & 172 & $11,22,31$ & $21$\\
2 & 113 & -- & $21,31,22,32$ & 28 & 147 & $11,22$ & $22,31$ & 54 & 173 & $11,22,31$ & $22$\\
3 & 114 & $11$ & $21,22,31$ & 29 & 148 & $11,22$ & $31,22$ & 55 & 174 & $11,22,31$ & $31$\\
4 & 115 & $11$ & $21,22,32$ & 30 & 149 & $11,31$ & $21,22$ & 56 & 175 & $11,22,32$ & $21$\\
5 & 116 & $11$ & $21,31,22$ & 31 & 150 & $11,31$ & $21,31$ & 57 & 176 & $11,31,22$ & $21$\\
6 & 117 & $11$ & $21,31,32$ & 32 & 151 & $11,31$ & $22,31$ & 58 & 177 & $11,31,22$ & $22$\\
7 & 118 & $11$ & $22,31,32$ & 33 & 152 & $11,31$ & $31,22$ & 59 & 178 & $11,31,22$ & $31$\\
8 & 119 & $11$ & $31,22,32$ & 34 & 153 & $21,22$ & $21,22$ & 60 & 179 & $11,31,32$ & $21$\\
9 & 120 & $21$ & $21,22,31$ & 35 & 154 & $21,22$ & $21,31$ & 61 & 180 & $21,22,31$ & $21$\\
10 & 121 & $21$ & $21,22,32$ & 36 & 155 & $21,22$ & $22,31$ & 62 & 181 & $21,22,31$ & $22$\\
11 & 122 & $21$ & $21,31,22$ & 37 & 156 & $21,22$ & $31,22$ & 63 & 182 & $21,22,31$ & $31$\\
12 & 123 & $21$ & $21,31,32$ & 38 & 157 & $21,31$ & $21,22$ & 64 & 183 & $21,22,32$ & $21$\\
13 & 124 & $21$ & $22,31,32$ & 39 & 158 & $21,31$ & $21,31$ & 65 & 184 & $21,31,22$ & $21$\\
14 & 125 & $21$ & $31,22,32$ & 40 & 159 & $21,31$ & $22,31$ & 66 & 185 & $21,31,22$ & $22$\\
15 & 126 & $22$ & $21,22,31$ & 41 & 160 & $21,31$ & $31,22$ & 67 & 186 & $21,31,22$ & $31$\\
16 & 127 & $22$ & $21,31,22$ & 42 & 161 & $22,31$ & $21,22$ & 68 & 187 & $21,31,32$ & $21$\\
17 & 128 & $31$ & $21,22,31$ & 43 & 162 & $22,31$ & $21,31$ & 69 & 188 & $22,31,32$ & $21$\\
18 & 129 & $31$ & $21,31,22$ & 44 & 163 & $31,22$ & $21,22$ & 70 & 189 & $31,22,32$ & $21$\\
19 & 130 & $11,21$ & $21,22$ & 45 & 164 & $31,22$ & $21,31$ & 71 & 190 & $11,21,22,31$ & --\\
20 & 131--139 & $11,21$ & $21,31$ & 46 & 165 & $11,21,22$ & $21$ & 72 & 191 & $11,21,22,32$ & --\\
21 & 140 & $11,21$ & $21,32$ & 47 & 166 & $11,21,22$ & $22$ & 73 & 192 & $11,21,31,22$ & --\\
22 & 141 & $11,21$ & $22,31$ & 48 & 167 & $11,21,22$ & $31$ & 74 & 193 & $11,21,31,32$ & --\\
23 & 142 & $11,21$ & $22,32$ & 49 & 168 & $11,21,31$ & $21$ & 75 & 194 & $11,22,31,32$ & --\\
24 & 143 & $11,21$ & $31,22$ & 50 & 169 & $11,21,31$ & $22$ & 76 & 195 & $11,31,22,32$ & --\\
25 & 144 & $11,21$ & $31,32$ & 51 & 170 & $11,21,31$ & $31$ & 77 & 196 & $21,22,31,32$ & --\\
26 & 145 & $11,22$ & $21,22$ & 52 & 171 & $11,21,32$ & $21$ & 78 & 197 & $21,31,22,32$ & --\\
\bottomrule
\end{tabular}
\medskip
\caption{The $78$ pairs of lists of payments for Proposition~\ref{fourmoved}, in the order $M$. The columns are those of Table~\ref{keys}.}\label{keystwo}
\end{table}

\emph{The names.} There are $48$ names: the four payments, the points of the six paths, and $B,b,w,p,H$ and $a,u,P$. The point $A$ is not one of them. Ranks and labels are those of $M$, and only the variables for chains of named points are restricted. We do not use the reflection here, because the two sides are different.

Suppose that there is a payment on the left. By Lemma~\ref{movedfacts}(iii) none of the names is a crossed point. By Lemma~\ref{pointq}(ii), a six-cup of $M$ whose points are payments or points of paths is in $\cJ'$ if its labels in $M$ are positive. So \eqref{closedp} and, if there are payments on both sides, \eqref{residual} hold.

If there is no payment on the left, that is, in the formulas $112$ and $113$, a path may contain crossed points. By Lemma~\ref{movedfacts}(iii) the paths start at $p$, at $H$ or after $H$ in $Y$, and at most one of them starts at $p$. This is the first path, since $p$ comes before $H$. A path that does not start at $p$ contains no crossed point. For a path that starts at $H$ this holds for the second point, because the first two points of a path are those of a member of $F$, and no member of $F$ contains $H$ and a crossed point. All later points come after the second one, and every edge of a path is an edge of a member of $F$. In $Y$ and in $M$ the crossed points come before all other points after $H$ in $Y$. So no crossed point follows a point after $H$ in $Y$ that is not crossed. This also covers the paths that start after $H$ in $Y$. The last points of the paths are not crossed. All this is about the paths before the exchanges of Section~\ref{pairs}. The exchange of last points changes only last points. The exchange of starts concerns only starts of height $3$. As $p$ and $H$ have height $1$, these starts come after $H$ in $Y$, and so do the second points of their paths. So the exchanges do not change what we have shown. Hence in the formulas $112$ and $113$ \emph{only the second to the fifth point of the first path can be crossed.}

\emph{The clauses.} The program \texttt{moved} writes the clauses (1) to (6) of Section~\ref{budgetformulas} without the names $w_1,w_2$ and $w_1',w_2'$ and with the lists of Table~\ref{keystwo}. On the right the label $11$ is forbidden at the payments and at the paths, and the last statement in (2) is written for the $11$ labels. By Lemma~\ref{movedchord} the families $J_0,\dots,J_3$ lie below their chords in $M$, so the proof of Lemma~\ref{paymentclauses} applies. If there is no payment on one of the sides, the clauses (4) and (5) are left out. The additional clauses are these. The labels, ranks and heights are those of $M$.
\begin{enumerate}
\item[(7)] $B<b<w<p<H$. If there is a payment on the left, $p$ comes before the first one, which is not before $H$. If there is none, $w$ comes before the start of the first path, this start is not before $p$, and the other paths do not start before $H$. In $\rev M$ we have $a<u<P$, and $P$ comes before the first payment on the right or, if there is none, before all last points of paths. This is Lemma~\ref{movedfacts}(i) to (iii).
\item[(8)] $[B,b,w]=-$, and $h(B)=0$, $h(b)=1$, $h(w)=2$, and the three points are low. $B$ and $b$ are starts, so $\pi'(\cdot;5,1)$ holds for them, and $W(i,b)\ge2$ for $i<b$, by nonextension. Dually, $a,u,P$ are ends of six-cups in $M$, hence starts of six-cups in $\rev M$. For $w$ no clause of the last kind is written. This is Lemma~\ref{movedfacts}(i).
\item[(9)] $L(p)=L(H)=11$. All pairs of the points $B,b,w$ turn positively into $p$, and all pairs of the points $B,b,w,p$ turn positively into $H$. This is Lemma~\ref{movedfacts}(ii).
\item[(10)] For every name $i>H$: $A(i)\ge2$, or $\pi(i;4,1)$ and $I(p,i)\ge3$. This is Lemma~\ref{movedlabels}(iv), because a named point after $H$ in $M$ that is not crossed comes after $H$ in $Y$. In the formulas $112$ and $113$ this clause is not written for the second to the fifth point of the first path.
\item[(11)] For every name $i$ with $H<i<P$: $g(i)\ge2$, and if $R(i)=21$, then the pair $a,u$ turns negatively and the pairs $a,P$ and $u,P$ turn positively into $i$ in $\rev M$. This is Lemma~\ref{movedfacts}(iv). The exception for the formulas $112$ and $113$ is the same as in (10).
\end{enumerate}
The mask of \texttt{moved} is $1422=1438-16$, since there are no names $w_1,w_2$.

\emph{The pair 20.} For the lists $11,21$ and $21,31$ the program \texttt{moved\_split} writes the same clauses, the clauses (R1) to (R21) of Section~\ref{further}, and
\begin{enumerate}
\item[(12)] $[B,p',e]=[b,p',e]=+$ for the last two points $p',e$ of each path, and $[s,t,a]=[s,t,u]=[s,t,P]=+$ for the first two points $s,t$ of each path.
\end{enumerate}
This is Lemma~\ref{movedfacts}(v). There are nine formulas, for the cases that are described at the end of Section~\ref{further}. In (R1), (R3), (R7) and (R10) to (R12) some statements are written for all names, also for the names $B,b,w,p,H$ and $a,u,P$. For (R7) and (R10) to (R12) this is correct, because these statements are true for all points of $M$ in the respective position. In (R1) and (R3) the name has to lie between two points of the same path. As there are payments on both sides, none of these names does.

The $86$ formulas are unsatisfiable, and Proposition~\ref{fourmoved} is proved.

\FloatBarrier
\subsection{The files}
Table~\ref{ledgerone} lists the formulas with the parameters of the programs and the length of the certificates, and Table~\ref{ledgertwo} gives the SHA-256 of the formulas. The first parameter of \texttt{five} and of the related programs is the number of the pair in Table~\ref{keys}, that of \texttt{moved} and \texttt{moved\_split} the number in Table~\ref{keystwo}. The parameters of \texttt{corners\_tail} and \texttt{corners} are explained with the formulas $108$ to $111$. Those of the other programs are the numbers of paths and, in some cases, a mask for the names and the groups of clauses. For \texttt{cycle} the digits \texttt{555} and \texttt{55} stand for the three paths on the left and the two on the right, and \texttt{7} in the place of \texttt{5} for a path that starts at a low point with the label $30$, where the last digit belongs to the first path. The masks \texttt{6} and \texttt{3} mean that (i) and (ii) of Proposition~\ref{middle} and the additional names are written. The mask \texttt{2} of \texttt{obstruct} stands for the edge rule, the mask \texttt{1} of \texttt{closed} for clause (3), and \texttt{7} for the same clause and three more names. For \texttt{removable} the digits \texttt{33} stand for seven paths, \texttt{6} means that all points of a path have names, and \texttt{194} that all clauses (1) to (8) are written, and the parameter \texttt{1} adds the names $u,v$. Together the $197$ formulas have $3{,}059{,}014{,}706$ clauses, and the shortened certificates have $7{,}859{,}850$ steps. A certificate from a new run can have another length. Without formula $4$ these numbers are $3{,}058{,}280{,}522$ and $7{,}850{,}295$.

{\footnotesize
\begin{longtable}{@{}rlrrr@{}}
\caption{The $197$ formulas.}\label{ledgerone}\\
\toprule
& program and parameters & variables & clauses & steps\\
\midrule
\endfirsthead
\toprule
& program and parameters & variables & clauses & steps\\
\midrule
\endhead
\bottomrule
\endfoot
1 & \texttt{sides 61 1} & 150{,}608 & 13{,}027{,}175 & 11{,}338\\
2 & \texttt{sides 52 1} & 124{,}365 & 8{,}914{,}731 & 15{,}873\\
3 & \texttt{sides 43 1} & 111{,}344 & 6{,}956{,}371 & 6{,}299\\
4 & \texttt{last\_pairs 11} & 26{,}557 & 734{,}184 & 9{,}555\\
5 & \texttt{cycle 555 55 6 3} & 73{,}373 & 2{,}974{,}962 & 35{,}371\\
6 & \texttt{cycle30 755 55 6 3} & 74{,}981 & 3{,}108{,}025 & 34{,}675\\
7 & \texttt{obstruct 6 2} & 137{,}269 & 9{,}314{,}891 & 56{,}427\\
8 & \texttt{closed 1 5 1} & 130{,}058 & 9{,}020{,}518 & 15{,}002\\
9 & \texttt{closed\_extra 2 4 7} & 148{,}530 & 10{,}339{,}183 & 68{,}781\\
10 & \texttt{closed 3 3 1} & 97{,}608 & 4{,}952{,}389 & 8{,}932\\
11 & \texttt{closed 4 2 1} & 96{,}608 & 4{,}838{,}325 & 5{,}925\\
12 & \texttt{closed 5 1 1} & 105{,}758 & 5{,}945{,}228 & 7{,}289\\
13 & \texttt{removable 336194 1} & 224{,}007 & 24{,}954{,}280 & 17{,}840\\
14 & \texttt{one\_side 7 6} & 181{,}941 & 6{,}597{,}430 & 52{,}936\\
15 & \texttt{five 1 1438} & 150{,}425 & 13{,}028{,}561 & 40{,}032\\
16 & \texttt{five 2 1438} & 150{,}425 & 13{,}028{,}561 & 33{,}690\\
17 & \texttt{five 3 1438} & 163{,}903 & 14{,}055{,}391 & 133{,}436\\
18 & \texttt{five 4 1438} & 163{,}903 & 14{,}055{,}391 & 8{,}947\\
19 & \texttt{five\_basis 5 63} & 209{,}916 & 14{,}411{,}042 & 141{,}645\\
20 & \texttt{five 6 1438} & 163{,}903 & 14{,}055{,}391 & 10{,}102\\
21 & \texttt{five 7 1438} & 163{,}903 & 14{,}055{,}391 & 12{,}453\\
22 & \texttt{five 8 1438} & 163{,}903 & 14{,}055{,}391 & 19{,}239\\
23 & \texttt{five 9 1438} & 163{,}903 & 14{,}055{,}387 & 12{,}323\\
24 & \texttt{five 10 1438} & 163{,}903 & 14{,}055{,}387 & 13{,}874\\
25 & \texttt{five 11 1438} & 163{,}903 & 14{,}055{,}387 & 74{,}156\\
26 & \texttt{five 12 1438} & 163{,}903 & 14{,}055{,}387 & 6{,}078\\
27 & \texttt{five 13 1438} & 163{,}903 & 14{,}055{,}387 & 68{,}535\\
28 & \texttt{five 14 1438} & 163{,}903 & 14{,}055{,}387 & 7{,}380\\
29 & \texttt{five 15 1438} & 163{,}903 & 14{,}055{,}387 & 6{,}404\\
30 & \texttt{five 16 1438} & 163{,}903 & 14{,}055{,}387 & 6{,}589\\
31 & \texttt{five 17 1438} & 163{,}903 & 14{,}055{,}383 & 9{,}338\\
32 & \texttt{five 18 1438} & 163{,}903 & 14{,}055{,}383 & 7{,}458\\
33 & \texttt{five 19 1438} & 163{,}903 & 14{,}055{,}387 & 15{,}738\\
34 & \texttt{five 20 1438} & 163{,}903 & 14{,}055{,}387 & 16{,}875\\
35 & \texttt{five 21 1438} & 163{,}903 & 14{,}055{,}387 & 38{,}317\\
36 & \texttt{five 22 1438} & 163{,}903 & 14{,}055{,}387 & 40{,}899\\
37 & \texttt{five\_basis 23 63} & 209{,}928 & 14{,}408{,}352 & 131{,}178\\
38 & \texttt{five\_overlap 24 0} & 218{,}158 & 14{,}446{,}808 & 6{,}193\\
39 & \texttt{five\_touch 24 1} & 223{,}731 & 14{,}658{,}329 & 9{,}029\\
40 & \texttt{five\_apart 24 11} & 248{,}551 & 14{,}799{,}026 & 44{,}214\\
41 & \texttt{five\_apart 24 16} & 248{,}551 & 14{,}799{,}025 & 45{,}539\\
42 & \texttt{five\_apart 24 61} & 248{,}551 & 14{,}799{,}025 & 73{,}237\\
43 & \texttt{five\_apart 24 22} & 248{,}551 & 14{,}799{,}026 & 79{,}566\\
44 & \texttt{five\_apart 24 27} & 248{,}551 & 14{,}799{,}025 & 108{,}313\\
45 & \texttt{five\_apart 24 72} & 248{,}551 & 14{,}799{,}025 & 142{,}990\\
46 & \texttt{five\_apart 24 33} & 248{,}551 & 14{,}799{,}026 & 175{,}358\\
47 & \texttt{five\_apart 24 34} & 248{,}551 & 14{,}799{,}026 & 132{,}068\\
48 & \texttt{five\_apart 24 35} & 248{,}551 & 14{,}799{,}026 & 88{,}813\\
49 & \texttt{five\_apart 24 43} & 248{,}551 & 14{,}799{,}026 & 116{,}242\\
50 & \texttt{five\_apart 24 44} & 248{,}551 & 14{,}799{,}026 & 121{,}296\\
51 & \texttt{five\_apart 24 45} & 248{,}551 & 14{,}799{,}026 & 39{,}550\\
52 & \texttt{five\_apart 24 53} & 248{,}551 & 14{,}799{,}026 & 54{,}212\\
53 & \texttt{five\_apart 24 54} & 248{,}551 & 14{,}799{,}026 & 60{,}261\\
54 & \texttt{five\_apart 24 55} & 248{,}551 & 14{,}799{,}026 & 23{,}328\\
55 & \texttt{five 25 1438} & 163{,}915 & 14{,}052{,}701 & 6{,}189\\
56 & \texttt{five 26 1438} & 163{,}915 & 14{,}052{,}701 & 74{,}546\\
57 & \texttt{five 27 1438} & 163{,}915 & 14{,}052{,}701 & 7{,}708\\
58 & \texttt{five 28 1438} & 163{,}915 & 14{,}052{,}701 & 67{,}868\\
59 & \texttt{five 29 1438} & 163{,}915 & 14{,}052{,}701 & 6{,}880\\
60 & \texttt{five 30 1438} & 163{,}915 & 14{,}052{,}697 & 72{,}336\\
61 & \texttt{five 31 1438} & 163{,}915 & 14{,}052{,}697 & 6{,}286\\
62 & \texttt{five 32 1438} & 163{,}915 & 14{,}052{,}697 & 70{,}519\\
63 & \texttt{five 33 1438} & 163{,}915 & 14{,}052{,}697 & 7{,}814\\
64 & \texttt{five 34 1438} & 163{,}915 & 14{,}052{,}697 & 8{,}869\\
65 & \texttt{five 35 1438} & 163{,}915 & 14{,}052{,}697 & 6{,}211\\
66 & \texttt{five 36 1438} & 163{,}915 & 14{,}052{,}701 & 29{,}625\\
67 & \texttt{five 37 1438} & 163{,}915 & 14{,}052{,}701 & 70{,}124\\
68 & \texttt{five 38 1438} & 163{,}915 & 14{,}052{,}701 & 12{,}352\\
69 & \texttt{five 39 1438} & 163{,}915 & 14{,}052{,}701 & 18{,}454\\
70 & \texttt{five 40 1438} & 163{,}915 & 14{,}052{,}697 & 20{,}794\\
71 & \texttt{five 41 1438} & 163{,}915 & 14{,}052{,}697 & 18{,}717\\
72 & \texttt{five 42 1438} & 163{,}915 & 14{,}052{,}701 & 57{,}077\\
73 & \texttt{five\_six 43 1} & 249{,}109 & 14{,}718{,}446 & 1{,}487\\
74 & \texttt{five\_six 43 11} & 249{,}243 & 14{,}718{,}839 & 5{,}475\\
75 & \texttt{five\_six 43 16} & 249{,}243 & 14{,}718{,}838 & 10{,}793\\
76 & \texttt{five\_six 43 61} & 249{,}243 & 14{,}718{,}838 & 11{,}804\\
77 & \texttt{five\_six 43 22} & 249{,}243 & 14{,}718{,}839 & 29{,}819\\
78 & \texttt{five\_six 43 27} & 249{,}243 & 14{,}718{,}838 & 63{,}000\\
79 & \texttt{five\_six 43 72} & 249{,}243 & 14{,}718{,}838 & 64{,}914\\
80 & \texttt{five\_six 43 77} & 249{,}243 & 14{,}718{,}837 & 181{,}061\\
81 & \texttt{five 44 1438} & 163{,}915 & 14{,}052{,}701 & 42{,}367\\
82 & \texttt{five 45 1438} & 163{,}915 & 14{,}052{,}701 & 36{,}002\\
83 & \texttt{five 46 1438} & 163{,}915 & 14{,}052{,}697 & 39{,}329\\
84 & \texttt{five 47 1438} & 163{,}915 & 14{,}052{,}697 & 38{,}370\\
85 & \texttt{five 48 1438} & 163{,}915 & 14{,}052{,}697 & 24{,}394\\
86 & \texttt{five 49 1438} & 163{,}915 & 14{,}052{,}697 & 57{,}776\\
87 & \texttt{five 50 1438} & 163{,}915 & 14{,}052{,}697 & 13{,}408\\
88 & \texttt{five 51 1438} & 163{,}915 & 14{,}052{,}697 & 12{,}220\\
89 & \texttt{five 52 1438} & 163{,}915 & 14{,}052{,}693 & 13{,}817\\
90 & \texttt{five 53 1438} & 163{,}915 & 14{,}052{,}693 & 17{,}704\\
91 & \texttt{five 54 1438} & 163{,}915 & 14{,}052{,}697 & 54{,}985\\
92 & \texttt{five\_six 55 1} & 250{,}126 & 14{,}814{,}422 & 2{,}069\\
93 & \texttt{five\_six 55 11} & 250{,}260 & 14{,}814{,}815 & 4{,}771\\
94 & \texttt{five\_six 55 16} & 250{,}260 & 14{,}814{,}814 & 9{,}200\\
95 & \texttt{five\_six 55 61} & 250{,}260 & 14{,}814{,}814 & 10{,}924\\
96 & \texttt{five\_six 55 22} & 250{,}260 & 14{,}814{,}815 & 32{,}779\\
97 & \texttt{five\_six 55 27} & 250{,}260 & 14{,}814{,}814 & 60{,}142\\
98 & \texttt{five\_six 55 72} & 250{,}260 & 14{,}814{,}814 & 67{,}115\\
99 & \texttt{five\_six 55 77} & 250{,}260 & 14{,}814{,}813 & 163{,}695\\
100 & \texttt{five 56 1438} & 163{,}915 & 14{,}052{,}697 & 42{,}142\\
101 & \texttt{five 57 1438} & 163{,}915 & 14{,}052{,}697 & 45{,}312\\
102 & \texttt{five 58 1438} & 163{,}915 & 14{,}052{,}693 & 40{,}154\\
103 & \texttt{five 59 1438} & 163{,}915 & 14{,}052{,}693 & 38{,}194\\
104 & \texttt{five 60 1438} & 163{,}915 & 14{,}052{,}697 & 11{,}553\\
105 & \texttt{five 61 1438} & 163{,}915 & 14{,}052{,}697 & 46{,}716\\
106 & \texttt{five 62 1438} & 163{,}915 & 14{,}052{,}697 & 9{,}687\\
107 & \texttt{five 63 1438} & 163{,}915 & 14{,}052{,}697 & 47{,}702\\
108 & \texttt{corners\_tail 111 33} & 559{,}330 & 55{,}082{,}380 & 1{,}816\\
109 & \texttt{corners\_tail 112 13} & 334{,}577 & 26{,}489{,}253 & 146\\
110 & \texttt{corners 122 0} & 252{,}814 & 17{,}868{,}042 & 3{,}840\\
111 & \texttt{corners 222 0} & 252{,}814 & 17{,}868{,}049 & 3{,}029\\
112 & \texttt{moved 1 1422} & 200{,}360 & 18{,}963{,}229 & 23{,}698\\
113 & \texttt{moved 2 1422} & 200{,}360 & 18{,}963{,}229 & 17{,}911\\
114 & \texttt{moved 3 1422} & 192{,}386 & 17{,}336{,}132 & 69{,}292\\
115 & \texttt{moved 4 1422} & 192{,}386 & 17{,}336{,}132 & 10{,}428\\
116 & \texttt{moved 5 1422} & 192{,}386 & 17{,}336{,}132 & 94{,}849\\
117 & \texttt{moved 6 1422} & 192{,}386 & 17{,}336{,}132 & 11{,}118\\
118 & \texttt{moved 7 1422} & 192{,}386 & 17{,}336{,}132 & 11{,}748\\
119 & \texttt{moved 8 1422} & 192{,}386 & 17{,}336{,}132 & 12{,}998\\
120 & \texttt{moved 9 1422} & 192{,}386 & 17{,}336{,}132 & 56{,}664\\
121 & \texttt{moved 10 1422} & 192{,}386 & 17{,}336{,}132 & 5{,}171\\
122 & \texttt{moved 11 1422} & 192{,}386 & 17{,}336{,}132 & 55{,}565\\
123 & \texttt{moved 12 1422} & 192{,}386 & 17{,}336{,}132 & 7{,}664\\
124 & \texttt{moved 13 1422} & 192{,}386 & 17{,}336{,}132 & 7{,}568\\
125 & \texttt{moved 14 1422} & 192{,}386 & 17{,}336{,}132 & 5{,}633\\
126 & \texttt{moved 15 1422} & 192{,}386 & 17{,}336{,}132 & 23{,}297\\
127 & \texttt{moved 16 1422} & 192{,}386 & 17{,}336{,}132 & 18{,}695\\
128 & \texttt{moved 17 1422} & 192{,}386 & 17{,}336{,}132 & 28{,}302\\
129 & \texttt{moved 18 1422} & 192{,}386 & 17{,}336{,}132 & 29{,}189\\
130 & \texttt{moved 19 1422} & 192{,}386 & 17{,}333{,}412 & 78{,}937\\
131 & \texttt{moved\_split 20 0} & 278{,}183 & 18{,}111{,}098 & 3{,}511\\
132 & \texttt{moved\_split 20 1} & 278{,}183 & 18{,}111{,}098 & 7{,}250\\
133 & \texttt{moved\_split 20 11} & 278{,}317 & 18{,}111{,}491 & 28{,}411\\
134 & \texttt{moved\_split 20 16} & 278{,}317 & 18{,}111{,}490 & 36{,}071\\
135 & \texttt{moved\_split 20 61} & 278{,}317 & 18{,}111{,}490 & 40{,}584\\
136 & \texttt{moved\_split 20 22} & 278{,}317 & 18{,}111{,}491 & 62{,}919\\
137 & \texttt{moved\_split 20 27} & 278{,}317 & 18{,}111{,}490 & 80{,}254\\
138 & \texttt{moved\_split 20 72} & 278{,}317 & 18{,}111{,}490 & 99{,}949\\
139 & \texttt{moved\_split 20 77} & 278{,}317 & 18{,}111{,}489 & 197{,}023\\
140 & \texttt{moved 21 1422} & 192{,}386 & 17{,}333{,}412 & 5{,}247\\
141 & \texttt{moved 22 1422} & 192{,}386 & 17{,}333{,}412 & 53{,}282\\
142 & \texttt{moved 23 1422} & 192{,}386 & 17{,}333{,}412 & 5{,}155\\
143 & \texttt{moved 24 1422} & 192{,}386 & 17{,}333{,}412 & 48{,}536\\
144 & \texttt{moved 25 1422} & 192{,}386 & 17{,}333{,}412 & 6{,}242\\
145 & \texttt{moved 26 1422} & 192{,}386 & 17{,}333{,}412 & 24{,}620\\
146 & \texttt{moved 27 1422} & 192{,}386 & 17{,}333{,}412 & 77{,}605\\
147 & \texttt{moved 28 1422} & 192{,}386 & 17{,}333{,}412 & 14{,}290\\
148 & \texttt{moved 29 1422} & 192{,}386 & 17{,}333{,}412 & 14{,}515\\
149 & \texttt{moved 30 1422} & 192{,}386 & 17{,}333{,}412 & 49{,}705\\
150 & \texttt{moved 31 1422} & 192{,}386 & 17{,}333{,}412 & 161{,}998\\
151 & \texttt{moved 32 1422} & 192{,}386 & 17{,}333{,}412 & 27{,}265\\
152 & \texttt{moved 33 1422} & 192{,}386 & 17{,}333{,}412 & 33{,}888\\
153 & \texttt{moved 34 1422} & 192{,}386 & 17{,}333{,}412 & 22{,}726\\
154 & \texttt{moved 35 1422} & 192{,}386 & 17{,}333{,}412 & 61{,}623\\
155 & \texttt{moved 36 1422} & 192{,}386 & 17{,}333{,}412 & 14{,}238\\
156 & \texttt{moved 37 1422} & 192{,}386 & 17{,}333{,}412 & 14{,}294\\
157 & \texttt{moved 38 1422} & 192{,}386 & 17{,}333{,}412 & 36{,}349\\
158 & \texttt{moved 39 1422} & 192{,}386 & 17{,}333{,}412 & 116{,}289\\
159 & \texttt{moved 40 1422} & 192{,}386 & 17{,}333{,}412 & 42{,}567\\
160 & \texttt{moved 41 1422} & 192{,}386 & 17{,}333{,}412 & 24{,}535\\
161 & \texttt{moved 42 1422} & 192{,}386 & 17{,}333{,}412 & 14{,}928\\
162 & \texttt{moved 43 1422} & 192{,}386 & 17{,}333{,}412 & 57{,}902\\
163 & \texttt{moved 44 1422} & 192{,}386 & 17{,}333{,}412 & 10{,}903\\
164 & \texttt{moved 45 1422} & 192{,}386 & 17{,}333{,}412 & 54{,}367\\
165 & \texttt{moved 46 1422} & 192{,}374 & 17{,}330{,}682 & 93{,}086\\
166 & \texttt{moved 47 1422} & 192{,}374 & 17{,}330{,}682 & 21{,}824\\
167 & \texttt{moved 48 1422} & 192{,}374 & 17{,}330{,}682 & 67{,}837\\
168 & \texttt{moved 49 1422} & 192{,}374 & 17{,}330{,}682 & 156{,}207\\
169 & \texttt{moved 50 1422} & 192{,}374 & 17{,}330{,}682 & 54{,}033\\
170 & \texttt{moved 51 1422} & 192{,}374 & 17{,}330{,}682 & 72{,}518\\
171 & \texttt{moved 52 1422} & 192{,}374 & 17{,}330{,}682 & 11{,}080\\
172 & \texttt{moved 53 1422} & 192{,}374 & 17{,}330{,}682 & 70{,}277\\
173 & \texttt{moved 54 1422} & 192{,}374 & 17{,}330{,}682 & 12{,}943\\
174 & \texttt{moved 55 1422} & 192{,}374 & 17{,}330{,}682 & 48{,}148\\
175 & \texttt{moved 56 1422} & 192{,}374 & 17{,}330{,}682 & 9{,}049\\
176 & \texttt{moved 57 1422} & 192{,}374 & 17{,}330{,}682 & 69{,}593\\
177 & \texttt{moved 58 1422} & 192{,}374 & 17{,}330{,}682 & 13{,}821\\
178 & \texttt{moved 59 1422} & 192{,}374 & 17{,}330{,}682 & 45{,}117\\
179 & \texttt{moved 60 1422} & 192{,}374 & 17{,}330{,}682 & 7{,}495\\
180 & \texttt{moved 61 1422} & 192{,}374 & 17{,}330{,}682 & 70{,}427\\
181 & \texttt{moved 62 1422} & 192{,}374 & 17{,}330{,}682 & 17{,}867\\
182 & \texttt{moved 63 1422} & 192{,}374 & 17{,}330{,}682 & 51{,}748\\
183 & \texttt{moved 64 1422} & 192{,}374 & 17{,}330{,}682 & 8{,}691\\
184 & \texttt{moved 65 1422} & 192{,}374 & 17{,}330{,}682 & 64{,}557\\
185 & \texttt{moved 66 1422} & 192{,}374 & 17{,}330{,}682 & 12{,}447\\
186 & \texttt{moved 67 1422} & 192{,}374 & 17{,}330{,}682 & 47{,}301\\
187 & \texttt{moved 68 1422} & 192{,}374 & 17{,}330{,}682 & 10{,}493\\
188 & \texttt{moved 69 1422} & 192{,}374 & 17{,}330{,}682 & 9{,}947\\
189 & \texttt{moved 70 1422} & 192{,}374 & 17{,}330{,}682 & 9{,}617\\
190 & \texttt{moved 71 1422} & 190{,}831 & 17{,}318{,}584 & 75{,}852\\
191 & \texttt{moved 72 1422} & 190{,}831 & 17{,}318{,}584 & 16{,}245\\
192 & \texttt{moved 73 1422} & 190{,}831 & 17{,}318{,}584 & 87{,}739\\
193 & \texttt{moved 74 1422} & 190{,}831 & 17{,}318{,}584 & 9{,}896\\
194 & \texttt{moved 75 1422} & 190{,}831 & 17{,}318{,}584 & 12{,}827\\
195 & \texttt{moved 76 1422} & 190{,}831 & 17{,}318{,}584 & 9{,}882\\
196 & \texttt{moved 77 1422} & 190{,}831 & 17{,}318{,}584 & 15{,}326\\
197 & \texttt{moved 78 1422} & 190{,}831 & 17{,}318{,}584 & 14{,}974\\
\end{longtable}
}

{\footnotesize
\begin{longtable}{@{}rl@{}}
\caption{The SHA-256 of the formulas.}\label{ledgertwo}\\
\toprule
& SHA-256 of the formula\\
\midrule
\endfirsthead
\toprule
& SHA-256 of the formula\\
\midrule
\endhead
\bottomrule
\endfoot
1 & \hash{92424b35726ec1e4017826abf665c2a323e25c7fa615855879fe01ace60f841e}\\
2 & \hash{159fd428b0978cefa4c80d1783ce487d53d0518d6272979672dcf36cd51c0391}\\
3 & \hash{7b113acaa90b4c454a5907049123b48cda340a9da7a556afe74e73b1b80d45bd}\\
4 & \hash{61edaec38e6f5c7b0d6abf4ac07df5083ebe3cebd8592f5f90989d5edfa3f586}\\
5 & \hash{aae7d03fe6671ee3e5c38e20a3a38cfce12858bdf176171be68ed4018ba19cf3}\\
6 & \hash{c75c01defb04020be1bea47e99d3c34a273c474aa0d37b5147f3b6b025a8484d}\\
7 & \hash{62cf64a5211e09227999a937dc52330b010ccd1ed91031c4316144502b82ed16}\\
8 & \hash{a0a80cc4b794027f83738c8cf148e11e432e72a03b9fcafdeaea8dfd39e55c18}\\
9 & \hash{7b337e0bcd8b048911264f9b3b0a82d0010b0721c88166660b78b1b5e15226b3}\\
10 & \hash{60721d82a020d76daeb92442c4353ab572a1cab19e2ddb4ba997d20a8fb94174}\\
11 & \hash{91d21ce84e5633cb4a1bcfc6f96425f73dcd99765fae78b0db93418eb6575680}\\
12 & \hash{d40e3678f0e69cf5f96743f6cb20834d1bcb2b4991d36070f56d8b8838f9d713}\\
13 & \hash{3f90affd9b88447a2d353d1f7c0368381382a58ae6092531b46690aa3bbae5f3}\\
14 & \hash{79cc28ba4bfc19ad79631998ec964878eb57f6f08aa33c2083cf8b25fed714b4}\\
15 & \hash{5938ec060e5619b110ca69e8bab84f8186f14c641509a866c8fe80fbd231a047}\\
16 & \hash{23f5c2bafe0afa03fb441ae66d256cce5711053d490f9ba1d1cd3c8f8e0d9bbb}\\
17 & \hash{b93ece98d38d54c435e735fd0b87ef80eb7c4b51c11053638242787f373d1488}\\
18 & \hash{8155a51274007285b4d7a855b8b4f7f01a4a2b41b7306ad57e1bc441555d7639}\\
19 & \hash{078ecdb6e2b02d66bcce3cc16a54adeeed81fbb3c3d66dfea06410289a616e14}\\
20 & \hash{e7f3d22410268991663c0733578375778051eb29421d0fa872df17abac5be926}\\
21 & \hash{119ac615dac5f5db94960bebf575430336ba05026a37d3f3c4cd4abce4f31712}\\
22 & \hash{63d3f2ecb13a220a22207db44c06c597d356b1ed8f46a9b4577c9b431e08e626}\\
23 & \hash{27ee41bf3de9d86b6181aa471cfb33b6bba2f7e6d20698af145af268a96ebd9b}\\
24 & \hash{4616bb5020315958d936242e34193e5a24debf11b183b5468c3bf71e4df000d2}\\
25 & \hash{ce4bf2a8e7f084495f2f15ee740497b38badcf3408df02d32532804462842544}\\
26 & \hash{24505a54f185eb08e6d84b001829800b4e2aa3adfe7911cb6797650063d399da}\\
27 & \hash{86050bcfe8c722088230890333af47238ef4660dfb7a7aaffec5335b3ae61da3}\\
28 & \hash{3418ae57738810c13bdb9db4ca85d4471c61a95abfac43438329cd5ebab936c6}\\
29 & \hash{6ee4f4e0d00e1faff0244c99f7543e4eb444fe85d8839ce64acf8c61de3aae03}\\
30 & \hash{b4ff4d925e814673916ddaf94a95763b7e75e984589350162e9b98b52b73a0c9}\\
31 & \hash{d3c6b5ebd3d43dcb55d7bee797d335db1def2fd5cb803cc30a61798b8bb33962}\\
32 & \hash{e6051d555d3aa64b96cb1e093ba92489c650bac0b376bd039f7d24f614b749b5}\\
33 & \hash{6fc5b782b55cc7059adfc33dc5f321b2ee074cebff0f206237b45a1507fedb3d}\\
34 & \hash{dc1fd97de487435d8305b8cee00372de4fc8a446a17dc7e99e71a4e8e505457c}\\
35 & \hash{a847ebbb1bb2fadf7177c71da0ed3c62f030bd261425663ac805adfe4a6de9de}\\
36 & \hash{dd820e077048c77d4ecfe76e870104b20d98dc73b487f758232e3429df54d38f}\\
37 & \hash{52b5202869ba1657cbfa6908b4a4e75a6e0699845f34a3ed73a9a1b0dbe37186}\\
38 & \hash{c1196c0da6d85b5e9a93dd915f72e7dc9c3418165486d754b8a7599f651b6337}\\
39 & \hash{5631bb97a3ed9adc5f33c63a23e6d4d2ce5c829db35d7e1e130ac69ba95ef373}\\
40 & \hash{97f22d26891dbef5b05bda54059dbb33ab479344e49f950fcdf3506670d3d12c}\\
41 & \hash{dd49566ef850f1b0795ae638d30affe9a0cfd1e021b6e00401f776b6a9809783}\\
42 & \hash{b0209f6cd2ff88ef8a433673e6e49249a98054e0a16c6cfafcaa86e04dd9494c}\\
43 & \hash{78960c9d141aaaf9de549c822522d7aacc9955f86ee88f48c66ffa7764887270}\\
44 & \hash{772fbde5796360cccaf513fa4ad768d1f0d98812e59f3a8d8b6d9522311da850}\\
45 & \hash{360544e9961c544070e55ba9fa00e18a3bdfa19f6d398ffbb4546e2a39b9e222}\\
46 & \hash{44ff784661ef01b9bc59af1251e8163d4f3e9f68fa0bcf7cba1bc1c6f73215a0}\\
47 & \hash{230c804cb1d8e2a07752e0e343218bf7ba56904e7b7794b2ec21e496d8c6c8be}\\
48 & \hash{760b143b8c7fd114dc5cda9f27775df69b57bbc31d1796310ff6d9987e4a4c0c}\\
49 & \hash{83e4baf7993bd974a7f27a178acec372fc76aa4d462aa21d8e5c884392590d86}\\
50 & \hash{004ba2fbcc17bc9003fe3b27282c5bdbde8fe3d5f3097c732050a53ef71d94f4}\\
51 & \hash{00dd741e8f0e2f210b53fc88445f5fa0193666a82ad170fcb8718d436c478e4c}\\
52 & \hash{f001031133fcb1fcd4ee5f43402fb6112c8c6a912d025a07694ca540afae596f}\\
53 & \hash{d74f73a26ebd89abbd298ec9366d19dfe88107898d9a2683fb5954c3c0aa350c}\\
54 & \hash{1914a46badd59a70ca2c7df9ab053f045f9820f7e556aee31d390b6aec50c165}\\
55 & \hash{069cc898852e39c3b7db769933c9be68f6d22daf6e4030817c66fba520a6661e}\\
56 & \hash{a593cd9796c9c37b37796dd5e25162f9bd87bcaeb3b863dd8ea059fd4ad8f899}\\
57 & \hash{4702cd24615f8883cf32c4049439db41ee02597c71b0c7805ff94c3d4040d856}\\
58 & \hash{29b8a98537afe3430da5a0eb6ee69de1f4a340a1fc37fd7880318173e16a1054}\\
59 & \hash{443d7fcc241a3d557b1e49ce98e32b33c829734088433bae899285a1607bca61}\\
60 & \hash{10b7054eef5d6248d537048bacdde57f69b7379ca03e17ac8f45cabbbc1bc5ca}\\
61 & \hash{8bbc97c25a377092d93027628c4f7a9a9dbd74e20e8dca588a8884e391c14880}\\
62 & \hash{61ebddeb89a4e66133ad71b594a72e30c55245dd46624eaa278984c36d2a2570}\\
63 & \hash{300bd584679c78c8e49e130597467faa5a3736cb3a149fcb930d31ec2f061d2b}\\
64 & \hash{32df1dbc3100cfe132cc4c69a171a1281bc8e6df5c4a8589d62bf2142606835d}\\
65 & \hash{19c0267b9e9b3dfe96b26c73867fe0893051826266d746904c419c7a903a6a69}\\
66 & \hash{0d1d77b699e6ae2a171181ea9dacf7461c9c3bd467dc9991c3b20d47bb4f5086}\\
67 & \hash{babff70d0e0f4010e62bed5074f7ff0fe53b5bfadd5375d85d1f15f690dcacca}\\
68 & \hash{8aef121f76cb08b3f9bf7e8f726178b24ce02b00dd1dbea21848fc7ee69c005c}\\
69 & \hash{54e9eadb6fa55d898ad5b28c1f2d89e2d600847abb5277e167e0df47e970d3e5}\\
70 & \hash{3854394e569e9f6412b810b70548e88adc3dbbd90e9cfb9cde6f555c3717acfa}\\
71 & \hash{fdec7eae5046117bb73f4909c2d4bae691a453b463ed247c60b8ea73d8065756}\\
72 & \hash{580f6b26d7bd3991c6ffccbb5ef1086ed8a16125b226d734146a6c70d954a4a8}\\
73 & \hash{57160f2927e535f054c52a0c5e1182d068827fe15c8e19619e82b6692112c52a}\\
74 & \hash{7c76af71a9456cb1eb95b600a44e416ba8c773765409655823d592dc882b9085}\\
75 & \hash{27df89d2cab46411ee83148412e73b46d827d8b0296676637aaed4bbabd856a4}\\
76 & \hash{86bd88b9488a8b39116589cbcd1858cc86d08ed44521c16eb12f4e121c4513d3}\\
77 & \hash{be36dc6ed67083a597acea8bab9ab354865fb629ebffa9e838465a55baa24546}\\
78 & \hash{9e51878c135af05c737cbef6cd5e189ca6593e91b4fb30b13e9a007ceb644c53}\\
79 & \hash{331d19d6fe1adafa184a59c220deb69d586a0af1f8e15ae5a3b547eec7928b0d}\\
80 & \hash{44f7aff444becca03e16033d409e32ad6652b69a7504e78a1df216a0f54301f5}\\
81 & \hash{f399667349d54720e47f31c99d996c9682a5668f3e96201eec36de6188978617}\\
82 & \hash{b2044ab67f08c9781c5ea0af56c73fc1fb8fcc9547163a28e4160515b5da1e69}\\
83 & \hash{aa981896fcf46c0439f76f093104d8414a13af9b1d1e0eb420856bb9269eda67}\\
84 & \hash{0a16922032761972bb0ac4c1d3ec2e5488c407e7b913d33eedba8ce88b949f1e}\\
85 & \hash{7d168eacac25d7e8f32d3fd3912c5a44f2d407b4ecdcda4ee04d24f5a4a41be0}\\
86 & \hash{aa168fbcb045bfb568ad19844ce7d4ce103b388961010d12b7cc86627ee03101}\\
87 & \hash{9de41250831de6a54bdf6b553ff10863a1c9079226e5749ff880558a2904be55}\\
88 & \hash{6b09c86b77c445b23102512caccdccfb65115bff13efcf22ddd50231e7c12f61}\\
89 & \hash{60b766a8635011bfff6229ea2d43ab4bc881979cfeaa5184800e60d391f0867d}\\
90 & \hash{425a2f04e10098826dac94e00bc9e855bdb5ade1dfe62727ef2893a15e9fc9cf}\\
91 & \hash{d9070efeb8574fa19714dcca9a617648ff3cdd83439ae3763accfaf1560ac143}\\
92 & \hash{ddc4d588c43a534fca27b8c4083d42d354438752ab899ec0246bb27b08a96dd3}\\
93 & \hash{15ec71d681ce29c1c0c73267895a4eec46d477b9e296ba4fac941cd86e163a3e}\\
94 & \hash{9f68aa1a67db082e3da35b053b7ba2f4f1cb895824f73803c0ab169f1696f137}\\
95 & \hash{5bec39626d0f5aaf4533003a3287e1d4a1b5103e58bb5f00a6ce6afed6d1d6fb}\\
96 & \hash{da41231bab74195d92dbc6fb0417f7b1cc2ee06d6e369ebac3f6cdd667d4a03f}\\
97 & \hash{19a4553fbc367882373700d7f32df049357c5c4728d0341e9c41506b5970124e}\\
98 & \hash{f90b83999b516c1c962efaa06e6950a409c67c9f6128653430a15ed60d0f74bd}\\
99 & \hash{9349062057bc30e7587b0b3387931622c6d37ec50c0d358c8e78cef733199ea1}\\
100 & \hash{288ae1956c5d5f5a915bc48cac04963b75f09170f33032e4658e6708403e4c60}\\
101 & \hash{3ef2128e7abeb24054693be3695b56f8f7983deed3c1d592e7e1ee533f9143af}\\
102 & \hash{4aad29f421776adce0f435597050dd932a4a168a67a3e19f745a659c0b67f4c0}\\
103 & \hash{4f0f6b9cce5cb87aafae1613e2bd8fa634aaeed93c0eff63dcea16ab4a435654}\\
104 & \hash{ec4339b24453d5191a758223f1e6bc8f238383ed743931477896422a17a2d97f}\\
105 & \hash{c5ee881a7bc1415a79cc1ff45d9fe4c36cc729918da03b7fc22a9eaeb1d02ee7}\\
106 & \hash{68d02fe508139a6346625c541304d635fea40074c8508f2083fa1b522068214c}\\
107 & \hash{9aa2c54507f5c7a5704fc0f4c1372d9b0923ca48dbef7a3efb81b9fdd1add620}\\
108 & \hash{38fba1e113aeb537cca23656ec6ccc3473cde5e7a481a2f11dc3d7d303a21c3d}\\
109 & \hash{6c25b328327f8abc7f03cf7d842a157a35a905b3a6e355ab57bc54164f7c794f}\\
110 & \hash{e5f1a5c80d42f631d7f5b440d2e5a7293983057c8ae172b134f1bfbca1223d06}\\
111 & \hash{2df4204e3c7a09bd244d17f2c3af3b63fd2888fe7263a8cc93e8283e4b37be6b}\\
112 & \hash{7617f37bf5b89c386eed786fe6c698271b0d80c269a6f01ff55148b560fcc64d}\\
113 & \hash{f1658b66bc5a8b1c6cddf871d297371bb8a9bde365b84f80ccd1715a886d11c1}\\
114 & \hash{9e22231d3f960a4c7cd65d60da63a34a99aa790eb5815e538e0f712d2c12c7dd}\\
115 & \hash{58019dd94214a9ee869a4b04fef350e2b8a9b3154c387b50e29f612e26d4d090}\\
116 & \hash{b525dd83002de6103e8493a363e210bde159a925e4fc695a4f90f64716d2b4e7}\\
117 & \hash{44a59562be72d5c4498164de8bb80fabaa893e1b20b9322d15696bccb291e637}\\
118 & \hash{0a8d4a37dc510339a599343a1ac440c216887eb6d132806560e6002e0e31fbfb}\\
119 & \hash{490f1eac8841a5168624983e2028f948b5a06773605188581393f04e32da4539}\\
120 & \hash{e3d12c3199d2165fef5b15f46744e8c58b973c9abcdbb92d8cc58ddcfc9dd6c4}\\
121 & \hash{974b1484f4b7d88e9d21a749559b0e574c754acd41bcfc24ec89d08d7f274e3b}\\
122 & \hash{15adb10735a303aabde0a9148904ce5ad9d9464d79c77811d7ca7bd73334e127}\\
123 & \hash{ce8f0d0b3fb24ac70f1c735dc6771db37238a15dcbc7b08a40909316a1d54ca2}\\
124 & \hash{23018f3923bf28922f38cf2642f1e70838d0a5f3c82e91856c2e33fad25b869e}\\
125 & \hash{57e36a3c5c89255609ba77bd33f4e6229b8ce967aa06d076237f9e3f749cc01d}\\
126 & \hash{9a92d166dc282e1f27d02be7341b7844fc6d155cc14649337ecfbb16e9da62e3}\\
127 & \hash{6e4cf2591dd0d619f8c57d590c423b6ef21bcd83a410c94c5b8f705b20c79f04}\\
128 & \hash{13f968b9904a6d263742841d5bf6dccb84fab7446edb39065f3bd1fa61b4ec42}\\
129 & \hash{4c55374e205fc9b087337d2935998d3ebeb73dd9c9ad5bc08b0c891f30e0e9f6}\\
130 & \hash{2d48747a40df50a8cf281b337d5dbfbe18fdf4136f4453380c1395da4b941f34}\\
131 & \hash{848a9ee25cc095a30833c8c90a59e8a2f0d65fb775da7933f48f01f7cf2faaa9}\\
132 & \hash{0b0145d433d8a6ae95870fbc55c6c7088211ed2fc01d83bbb6ae61685b8eb0c4}\\
133 & \hash{411960b64c0c05594b2fc7390743f732ae9ac02a354bee7370db06a6a3dc4cdf}\\
134 & \hash{bb5014ba7a5335f97b29b3dab3a420302bb917da621ec17260d71d162784b32b}\\
135 & \hash{bc27f557a1fabde0bcf1df8d8e370b6d7f44b9af7a781e617ea420b800edf4e2}\\
136 & \hash{d11b31e37ee506e5dd2fa9528e85fdc22ee34a383e3f3862d7de2d030f73da88}\\
137 & \hash{62f23da962bc39d913d7f7ca6b3c90426a7a5f84e89acb8c3052095f9469d9a5}\\
138 & \hash{9a9f166256f6cf6f0454234378e1ff42c2db03098a0bf21713cae67605e11e1f}\\
139 & \hash{7915e2c4763aff3235a95027b343e227b17b0725bf0fd08f2aa704ea2436c48a}\\
140 & \hash{af87a940a83a386a248ebcf7faafbaf59489b81866e8a5d4a4100ccb9d5711d6}\\
141 & \hash{4a58c0210e7b2f5af0cc67f26959c48b6a7184e6e670e65b327b7d63923f07ff}\\
142 & \hash{7708c3e534e3d8db4f7006c116cc82c6cc6abd191b6913b30efbd503f38fa367}\\
143 & \hash{598a63dcab32806faf8710b39fbecf2587f61431e5a1e394bc43476ff7c9d45d}\\
144 & \hash{7764036833a18017d5327491897475279cce5a4a75436283afa36460222c1a1e}\\
145 & \hash{cbe14e2c26d35e9f91aa7fc9b1454d0671d1e239861f39692f90eb63e70b32de}\\
146 & \hash{f2258c1fd0b8413c15ac9fbeb10f9cf0119841ad9d7abbcecc51e7b1159e1bb2}\\
147 & \hash{e8d57931b0cb7855b01ad204072a0ed81c02a14b23ab2a92c7ed9e64af0c1b3c}\\
148 & \hash{8b5bfbdda56d10c1354d80cd5167d20ee201890f71a8608e87e43a1dc845e6ff}\\
149 & \hash{4ab7b784643538d011cc0f8fa86548ebb95c48eb48e938dfdbcc580849910edb}\\
150 & \hash{46a55e35404a993264229faaf2236a9224a57d7221f414ac15ec4339d1697f71}\\
151 & \hash{35826a2d2a5d1d4cd909d810761a60c09edf481fff8d7a286e0f6693c8b41571}\\
152 & \hash{be239960f238a9e203b68d7032bcb6c8184867d428025aa01a057935620504e5}\\
153 & \hash{257ef1d98566e8088c5a44b7ec66478ef0fa549af48ff8f52edfe1528efdece3}\\
154 & \hash{e95e45ff101e418b60d21fe94cef12f9696ddecd21046cfdc126f5352a2b224e}\\
155 & \hash{78220879c8e8d3f7ac2f169dbf12b269783e7a4055825e6f5020361eabb29a31}\\
156 & \hash{b46cb33c922930ba23fc7f38ac82139ecba996c342a4a4a706fa10c898451dfa}\\
157 & \hash{5b8fe3f0cb3e732979e7cd7f828c847b193c77497dd61b6f73afe97fcff3f269}\\
158 & \hash{1ca73af3d45829c2e1e126ce1e72cb093e510a90b99170f4ccc9b57dff377bdf}\\
159 & \hash{730b2d90ec92acc97f35d10a3567789fa70118caee87f393537b70be4c77e106}\\
160 & \hash{632ea9be52dfad21826f17e05461ac3864d56fb729acdfc3039b2dd4d26c9eed}\\
161 & \hash{47bb9b3f5589d1c44eab150fce31b80c5e4636a8754b6e516ba536c5582a21cc}\\
162 & \hash{2a3fa66680d8bb3326a5075cd6187f2f5372a67fdd9a3a522bb51cd7f0905491}\\
163 & \hash{b008fd3dc74f87104c2c5bd2852649db808b4304821abde70ce2d0de2010a425}\\
164 & \hash{246375a593fd6e2b303666c598bbf1d566870a313194f70eb650489ffe8e500c}\\
165 & \hash{91a037a73888e064330157e502ffdb5be72ad55ac88dc22ee7dba3de1be07956}\\
166 & \hash{a3c22d372a2b00c674d585e2ff313b6ff0860919b3e60e5d94ccd5a0c065064a}\\
167 & \hash{dbf0461227c35daa1c96ef5bfb671c288a227a15b691cc4d6e31d0cbca23f63c}\\
168 & \hash{a4744194f4f697ff5b83092893e6122f7e913eb71d145247241414a7582e8228}\\
169 & \hash{7d6938c8b5d7cc7e5d6d3a3e0e43c1c5188b5c03c1a24f71fd533c762aa0a3fa}\\
170 & \hash{7b176f58d5557c08c950966b6653e1e817327249c217a3b8039a1bff082980cc}\\
171 & \hash{642303524396141cf555d677f7bb4be4daddd130f4ccac8dff8fc7ac1c28b0dc}\\
172 & \hash{362d040923641249b9e8ac0583640771049d03a04505e6ca7274e71f59c31cc3}\\
173 & \hash{6ada907dabcfa19d0956e15d7f2353aabcd21f30191463298f368b2fd655457c}\\
174 & \hash{2ef3a7679011bc20fbbfec28e1fad05e9613a49afa99131dcd0a695edd9abaf7}\\
175 & \hash{660f626ea7b6f74965b52bcd456dddd17f1dffa964bea6cb62fbcf6858cfe925}\\
176 & \hash{a91ea0c050b39077e00b3768bac6c8104ce0b3d5e64aef9ac6e49395627ec4b1}\\
177 & \hash{24f96e8ff09c5c47096d04c2f110d160c0b3245e6cf112a5d9356b7fdbfc6f15}\\
178 & \hash{485e8303f3beb5b4a369ac81d282030ca64b93705cf5f9b37f48b1fed9413345}\\
179 & \hash{8b9acbd7f1e8ec4b9db4f0acba7147ea404f09fbd83245f083c29d847f92b1cb}\\
180 & \hash{f7601ecab8b564e3492fa84098af04c26e5810fcf40f6c3850796f4d24db2047}\\
181 & \hash{8cac4e77a314d5f569a1af7cb46e97cbeab04c46855ca74fdee0e88438018692}\\
182 & \hash{96e04231cdc02ebfd5a10202cdc7821314750ef8619b6a570fe8ee9e996aa3c7}\\
183 & \hash{2f95bc5089b5f884fe9e4991d6e753cebdd4d4c1d681df26c282e366d74f12b1}\\
184 & \hash{fd6d19cc7326947e06d14cfef8ed38475f0201edbb4e938462b1e6d3ca2b5b33}\\
185 & \hash{d924dde80d09d167f5824c91de53fa354d6e3158defe75f13a464188667afd01}\\
186 & \hash{ecfd8d0eef0e856d5720d207c661025c093f66a66f5c91c28947e4d90586c24e}\\
187 & \hash{17f6a6cd6d405804a13481b6c6df4ee5e1d7c2e510b7c7f3171ed6a854b1c26b}\\
188 & \hash{c8024c04dca62e427d828867f4ce5fc5e7c25d739ba54b700a71726d7e2c0e0e}\\
189 & \hash{9a92d64a36543bf673e61554d5a1b8dbc64c6d405b4343557cb1fc3488dec768}\\
190 & \hash{33610abfa97ab127ac7ee865e4552b1a749053b66cb4fec67e858924e224c3c6}\\
191 & \hash{30aa6cb050eae937138c7c557efc9fed1211a1a3cfce6a3b91d861af4651f859}\\
192 & \hash{305072c7494b01a7477a81c22bd1c000424b1883395e6197e29a735769a965d6}\\
193 & \hash{31be2b7d330bfbcd9d329de401ed8e1acc1155015398ee8b26b7dccb8bbc55e0}\\
194 & \hash{b0a0234c97f37ec903df561d545d76c30b3dbbef7cc00413a1ac979207ddc3c2}\\
195 & \hash{c6964564e8741bae9e6a8b175745830fcc84fc50c27a64ba111751c2633a972e}\\
196 & \hash{eb36bdb161e51d4e8e755810d88750ca56843c1d3c3ee0bc97e22f2e8e172841}\\
197 & \hash{ec063bfa8faadc5c4d6872c8a483b44b8d3537d6da99b497a40bfe2297db2ec6}\\
\end{longtable}
}

\subsection{Independent encodings}\label{encodings}
Some formulas were encoded a second time from a description in words, without use of the programs above.
\begin{itemize}
\item \emph{Formulas 1 to 13}, by an AI system of James Robert Brisbourne. All are unsatisfiable, and the certificates were replayed. The formulas $5$ and $6$ become satisfiable with one path less on the right, formula $7$ with four paths and formula $9$ without the three additional names. Formula $13$ is unsatisfiable in this encoding already with six paths, and satisfiable with five.
\item \emph{Formulas 1 to 3}, by AI systems of Wilhelm Klopp, without the group on four paths. They proved in Lean that a signed order that violates Proposition~\ref{twosides} gives a satisfying assignment of one of their formulas.
\item \emph{Formula 14.} An AI system of Johann Klopp first proved the bound $6$ in Proposition~\ref{oneside}, with a formula of its own with $8{,}312{,}455$ clauses. An AI system of Wilhelm Klopp wrote another one from the description in words, with $11{,}404{,}740$ clauses. Both are unsatisfiable, and the certificates were replayed. With six or five paths the second one is satisfiable.
\item \emph{Formulas 108 to 111}, by an AI system of Leo Ubbiali. All four are unsatisfiable. They were reduced to $10{,}466$, $69$, $158$ and $336$ clauses, and the certificates were replayed. This encoding does not use the statement in clause (8) on names outside the lists. Without the six-cups $R_A,R_B,R_C$ formula $108$ is satisfiable. The facts on these six-cups and on the six points at each corner were taken from a text and not checked in this encoding.
\item \emph{Formulas 15 to 107 and 112 to 197}, by AI systems of Wilhelm Klopp, with two programs written from a description of the argument in words, one for the $63$ pairs of Table~\ref{keys} and one for the $78$ pairs of Table~\ref{keystwo}. All $141$ pairs are excluded, and the certificates were replayed. For $136$ pairs one formula without any of the clauses (R1) to (R21) is enough. For the pair $5$ of Table~\ref{keys} further clauses of this kind were used, and the pair $24$ was split into $78$ cases. The pairs $31$, $46$ and $49$ of Table~\ref{keystwo} were split into $17$ cases each. A system of another developer compared the two programs with the text and found no clause that asks for too much.
\end{itemize}
For $54$ of these $141$ pairs, $28$ of Table~\ref{keys} and $26$ of Table~\ref{keystwo}, there is a third encoding by an AI system of James Robert Brisbourne, again without the clauses (R1) to (R21). These $54$ formulas are unsatisfiable, and the certificates were replayed. The other pairs were not finished in this encoding.

The two tables of lists, with $63$ and $78$ pairs, were enumerated by several programs that were written independently of each other, with the same result.

\section{The bound \texorpdfstring{$42$}{42} for signed orders without six-cups}\label{bound42}

We prove the bound $b=42$ for signed orders without six-cups. The proof is independent of the rest of this paper. It uses the definitions of Section~\ref{basic} and no statement about transversals.

\begin{theorem}\label{ft:main}
Every signed order without a six-cup has at most $42$ points.
\end{theorem}

By the definition in Section~\ref{basic} such an order has no six-cup, no six-cap, and no cup and cap with the same two ends and at least seven distinct points together. A third common point would give a triple of both signs. Thus the bound of $8$ in (S2) counts the two ends twice and allows at most six distinct points. The statement rests on the unsatisfiability of $4{,}682$ propositional formulas. They were refuted with a SAT solver, $129$ of them in parts that cover all cases (Appendix~\ref{ft:app}). \emph{It is the work of AI systems, and no human has checked it.}

\smallskip\noindent\textbf{Credits.} The bound $42$, the two families of formulas below, the formula for $25$, the runs and the Lean proof are due to AI systems of Wilhelm Klopp. Three known bounds are used as inputs. The formula T24 is due to Uyar \cite{U}. We use the ten formulas of Rey Gonz\'alez for $22$ \cite[Lemma~4.1]{RG}. That paper credits Uyar for Y12 and uses Uyar's family S with one fewer point for the other nine \cite[Section~6.3]{RG}. Michael Schroeder first proved the bound $25$ for points in the plane (\href{https://doi.org/10.5281/zenodo.22842891}{Theorem~5.2}). We use a formula of our own for signed orders. The idea to name points by diagrams, as in Lemma~\ref{ft:diagrams}, is from a description by Jiho Lee, after Schroeder (\href{https://github.com/CuteSurtr/erdos-szekeres-lean/tree/main/archive/es7-2026-10-19/results/ETV7SAT20261113}{\key{ETV7SAT20261113}}). The formulas of the other sections are not used here.

\subsection{Five-chains and diagrams}
Let $Q$ be a signed order without six-cups, and let $S\subseteq Q$. A \emph{five-chain} is a five-cup or a five-cap. A point $p$ \emph{ends} a chain if it is its last point, and \emph{begins} it if it is its first point. We do not use the words start and end of Section~\ref{basic} here. For $x<y$ in $S$ we write $I_S(x,y)$, $D_S(x,y)$, $O_S(x,y)$, $W_S(x,y)$ for the ranks of Section~\ref{basic}, taken for cups and caps inside $S$. All of them are at least $1$ and at most $4$, and \eqref{grow} holds for them. The exchange of all signs turns $Q$ into a signed order without six-cups and exchanges cups and caps. The reversal keeps cups and caps and exchanges ``ends'' and ``begins''.

\begin{lemma}\label{ft:colour}
If a five-chain of $Q$ ends at $p$ and a five-chain of $Q$ begins at $p$, they have the same sign.
\end{lemma}
\begin{proof}
Let a five-cup end with $a,p$ and let a five-cap begin with $p,c$. If $[a,p,c]=+$, the five-cup and $c$ form a six-cup, since all consecutive triples are positive. Otherwise $a$ and the five-cap form a six-cap. The other case follows by the exchange of signs.
\end{proof}

\begin{definition}
The \emph{diagram} $\delta_S(v)$ of a point $v\in S$ is the set of all pairs $(a,b)$ of positive integers such that some $x<v$ in $S$ has $D_S(x,v)\ge a$ and $I_S(x,v)\ge b$. We write it as four digits $f_1f_2f_3f_4$, where $f_a$ is the largest $b$ with $(a,b)\in\delta_S(v)$, and $0$ if there is none.
\end{definition}
So $4\ge f_1\ge f_2\ge f_3\ge f_4\ge0$, and there are $\binom84=70$ diagrams. The point $v$ ends a five-cup of $S$ if and only if $f_1=4$, and a five-cap of $S$ if and only if $f_4\ge1$. A diagram is \emph{small} if $f_1\le3$ and $f_4=0$. There are $\binom63=20$ small diagrams, and $20$ diagrams with $f_1=4$ and $f_4\ge1$. The diagrams are not the labels of Section~\ref{basic}. Some files call them labels or states, and \key{uz} leaves out the last digit $0$ of a small diagram.

\begin{lemma}\label{ft:diagrams}
\textup{(i)} For $x<v$ in $S$ the pair $(D_S(x,v),I_S(x,v))$ lies in $\delta_S(v)$ and not in $\delta_S(x)$. So different points of $S$ have different diagrams.

\noindent\textup{(ii)} At most $20$ points of $S$ end no five-chain of $S$, and at most $20$ begin none.

\noindent\textup{(iii)} If $|S|\ge2$, the first point of $S$ has diagram $0000$ and the second has $1000$.
\end{lemma}
\begin{proof}
(i) The pair lies in $\delta_S(v)$ by definition. If it lies in $\delta_S(x)$, there is $w<x$ in $S$ with $D_S(w,x)\ge D_S(x,v)$ and $I_S(w,x)\ge I_S(x,v)$. By \eqref{grow} we have $I_S(x,v)\ge I_S(w,x)+1$ if $[w,x,v]=+$ and $D_S(x,v)\ge D_S(w,x)+1$ otherwise, a contradiction. (ii) These points have different small diagrams. The second claim follows in $\rev S$. (iii) No edge ends at the first point, and the only edge that ends at the second one has both ranks $1$.
\end{proof}

\subsection{The two statements that rest on the new formulas}
For each of the next three statements we assume the unsatisfiability of the formulas listed for it in Table~\ref{ft:groups}.

For a set $Y\subseteq Q$ let $Y_-$ be the set of points of $Y$ that end no five-cap of $Y$, and $Y_+$ the set of those that end no five-cup of $Y$. We call
\[
w(Y)=|Y_-|+|Y_+|\qquad\text{and}\qquad u(Y)=|Y_-\cap Y_+|
\]
the \emph{weight} of $Y$ and its number of small points. Chains are taken inside $Y$ here. By Lemma~\ref{ft:diagrams}(ii), $u(Y)\le20$.

\begin{proposition}[second family, $4{,}048$ formulas, and Lemma~\ref{ft:tails}]\label{ft:oneside}
Let $Y\subseteq Q$ be a set with last point $y$. Suppose that $y$ begins a five-cup of $Q$, and that no point of $Y$ ends both a five-cup of $Y$ and a five-cap of $Y$. Then
\[
w(Y)\le\max\bigl(42,\;u(Y)+26\bigr).
\]
\end{proposition}
\begin{proposition}[first family, $622$ formulas]\label{ft:twosides}
There is no signed order $S$ without six-cups that consists of $34$ points, $17$ of which end no five-chain of $S$, while the other $17$ begin no five-chain of $S$.
\end{proposition}

The proofs are in Sections~\ref{ft:secone} and~\ref{ft:sectwo}. Proposition~\ref{ft:oneside} uses three known bounds.

\begin{lemma}[\cite{U}, \cite{RG}, Schroeder]\label{ft:tails}
Let $S\subseteq Q$.
\begin{enumerate}
\item[(i)] If $S$ contains no five-cap and its last point begins a five-cup of $Q$, then $|S|\le23$.
\item[(ii)] If $S$ contains no five-cup, then $|S|\le25$.
\item[(iii)] If $S$ contains no five-cup and its last point begins a five-cup of $Q$, then $|S|\le22$.
\end{enumerate}
\end{lemma}
Here (i) rests on the formula T24 of \cite{U}, (iii) on the ten formulas of \cite[Lemma~4.1]{RG}, and (ii) on our formula \key{c26}. It treats $26$ points with no five-cap, no six-cup and no pair forbidden by (S2). Exchange all signs to get (ii). The sources speak about points in the plane. That the same formulas give (i) to (iii) for signed orders is proved in Lean (Section~\ref{ft:lean}); we do not repeat these proofs. The eleven formulas of (i) and (iii) are among the $62$ formulas behind the bound $44$ in \cite[Section~21]{J}.

\subsection{Proof of Theorem~\ref{ft:main} from the two propositions}\label{ft:hand}
Every subset of a signed order without six-cups is one. So suppose that $Q$ has exactly $43$ points. Let $U$ be the set of points that end no five-chain of $Q$, let $Z$ be the set of points that begin none, and let $M$ be the set of the other points. A point may lie in $U$ and in $Z$.

\smallskip\noindent\emph{Step 1.} By Lemma~\ref{ft:diagrams}(ii), $|U|\le20$ and $|Z|\le20$, so $|M|\ge3$. Let $y$ be the last point that begins a five-chain and $x$ the first point that ends one. Every point of $M$ is at or after $x$ and at or before $y$. So $x\le y$.

\smallskip\noindent\emph{Step 2.} Let $U_y$ be the set of points of $U$ at or before $y$, and $Z_x$ the set of points of $Z$ at or after $x$. Put
\[
\ell=2|U_y|+|M|,\qquad r=2|Z_x|+|M| .
\]
Every point of $Q$ is counted at least twice in $\ell+r$. A point of $M$ is counted once in each. A point of $U$ that is not in $Z$ begins a five-chain, so it is at or before $y$ and lies in $U_y$. In the same way a point of $Z$ that is not in $U$ lies in $Z_x$. A point of $U\cap Z$ is at or before $y$, or it is after $y$ and hence after $x$. So $\ell+r\ge86$. The reversal exchanges $U$ and $Z$, $x$ and $y$, $\ell$ and $r$. So we may assume $\ell\ge43$. After an exchange of all signs, which does not change $U$, $Z$, $M$ and $y$, the point $y$ begins a five-cup.

\smallskip\noindent\emph{Step 3.} Let $Y=U_y\cup M$. Since $y$ begins a five-cup of $Q$, it is outside $Z$ and belongs to $U_y$ or $M$. It is the last point of $Y$. No point of $Y$ ends both a five-cup and a five-cap of $Y$: a point of $U_y$ ends no five-chain of $Q$, and a point of $M$ begins a five-chain of $Q$, so by Lemma~\ref{ft:colour} all five-chains of $Q$ that end there have one sign. Hence $Y=Y_-\cup Y_+$ and
\[
w(Y)=|Y|+u(Y).
\]
A point of $U_y$ ends no five-chain of $Y$, since every chain of $Y$ is a chain of $Q$. So $u(Y)\ge|U_y|$, and $w(Y)\ge|U_y|+|M|+|U_y|=\ell\ge43$. The number $u(Y)$ may be larger than $|U_y|$.

\smallskip\noindent\emph{Step 4.} By Proposition~\ref{ft:oneside} and $w(Y)\ge43$ we get $|Y|+u(Y)=w(Y)\le u(Y)+26$. So $|Y|\le26$.

\smallskip\noindent\emph{Step 5.} Let $Z'=Q\setminus Y$. Then $|Z'|\ge43-26=17$. A point outside $Y$ is not in $M$. If it is in $U$, it is after $y$ and begins no five-chain. If it is not in $U$, it is in $Z$. So no point of $Z'$ begins a five-chain of $Q$. Also $|U_y|=\ell-|Y|\ge17$. Choose $17$ points from each of $U_y$ and $Z'$. These sets are disjoint since $U_y\subseteq Y$. The chosen points form an order $S$ of $34$ points. Those from $U_y$ end no five-chain of $S$ and those from $Z'$ begin none. This contradicts Proposition~\ref{ft:twosides}. \qed

\smallskip
With $(u_0,u_1,W)=(u,u,43)$ and no small name last, the solver reported solutions for $u=17,18,19,20$. These are solutions of the formulas, and we do not claim that signed orders belong to them. These tests used a lower weight than the proof. Step~5 deals with the cases left by Proposition~\ref{ft:oneside}.

\subsection{The second family: one side}\label{ft:secone}
We prove Proposition~\ref{ft:oneside}. Let $Y$ and $y$ be as there and suppose that $w(Y)>\max(42,u(Y)+26)$. Write $u=u(Y)$.

\smallskip\noindent\textbf{Bounds for the two parts.} The set $Y_-$ contains no five-cap, since such a cap would be a five-cap of $Y$ that ends at a point of $Y_-$. By Lemma~\ref{ft:colour}, $y$ ends no five-cap of $Q$. So $y$ is the last point of $Y_-$, and Lemma~\ref{ft:tails}(i) gives $|Y_-|\le23$. In the same way $Y_+$ contains no five-cup, and $|Y_+|\le25$ by Lemma~\ref{ft:tails}(ii). If $y$ ends no five-chain of $Y$, then $y$ is the last point of $Y_+$, and $|Y_+|\le22$ by Lemma~\ref{ft:tails}(iii).

\smallskip\noindent\textbf{Names.} Let $y<t_1<t_2<t_3<t_4$ be a five-cup of $Q$, and $Y'=Y\cup\{t_1,\dots,t_4\}$. Here we take the ranks $I,D$ in $Y'$. For an edge inside $Y$ these are the ranks in $Y$, because the four new points come after $Y$. By the assumption on $Y$, the diagram $\delta_Y(v)$ of a point of $Y$ is one of the $50$ diagrams without ``$f_1=4$ and $f_4\ge1$''. The formula has one name for each of these $50$ diagrams and four names $t_1,\dots,t_4$. A name $d$ is \emph{used} if a point of $Y$ has the diagram $d$. By Lemma~\ref{ft:diagrams}(i) this point is unique, and every point of $Y$ has a name. The variables are: $d$ is used; $d$ and $e$ are used and the point of $d$ is before that of $e$; the sign of three names; ``$I(d,e)\ge k$'' and ``$D(d,e)\ge k$'' for $k=2,3,4$; and variables for chains with four and five points. There are also variables for the witnesses in (T3), the pairs of ends in (T7) and the counts in (T9). Use actual chains and witnesses. For the counters use the counts in each initial segment.

Let $c(d)$ count the positive digits of $d$. For diagram names $d<e$ the pair $(a,b)=(D(d,e),I(d,e))$ lies in $e\setminus d$ and satisfies $a\le c(d)+1$ and $b\le f_1(d)+1$. Indeed, apply Lemma~\ref{ft:diagrams}(i) and delete $e$ from a longest cap or cup ending with $de$. What remains ends at $d$ or is $d$ alone. If there is no such pair the program omits the order $d<e$. Otherwise it bounds each rank by the least and greatest values of its coordinate among these pairs.

\smallskip\noindent\textbf{Clauses.} The program \key{term44} writes the following groups.
\begin{enumerate}
\item[(T1)] The used names are linearly ordered, and $t_1<t_2<t_3<t_4$ come after all of them.
\item[(T2)] The rank tests are monotone in $k$ on all edges of $Y'$. The following diagram tests are made only inside $Y$. For used diagram names $d<e$ the pair $(D(d,e),I(d,e))$ lies in $e$ and not in $d$. This is Lemma~\ref{ft:diagrams}(i).
\item[(T3)] For every used name $e$ and every maximal pair $(a,b)$ of $e$ there is a used name $d<e$ with $D(d,e)\ge a$ and $I(d,e)\ge b$. This holds by the definition of the diagram.
\item[(T4)] The names $0000$ and $1000$ are used. This is Lemma~\ref{ft:diagrams}(iii); $Y$ has at least two points, as $w(Y)\ge43$.
\item[(T5)] The inequalities \eqref{grow} for $I$ and $D$, for all three names in increasing order and both signs. No rank is $5$, as there is no six-cup and no six-cap.
\item[(T6)] The four-sign rule (S1) for four names in increasing order.
\item[(T7)] A turn of the same sign extends a chain with three or four points. The extension forces the variable for the longer chain, which requires rank at least $3$ or $4$, respectively, on the last edge. A five-cup and a four-cap do not have the same ends, and neither do a four-cup and a five-cap. For each pair of ends and each choice of lengths the cup forces one variable to be true and the cap forces it to be false. This is consistent by (S2). The two choices suffice since (T5) excludes longer chains and we can delete an interior point of a five-chain.
\item[(T8)] $[t_1,t_2,t_3]=[t_2,t_3,t_4]=+$, and if $d$ is the last used name, then $[d,t_1,t_2]=+$. This says that $y,t_1,\dots,t_4$ is a five-cup.
\item[(T9)] Sequential counters require the following. At least $20$ of the $50$ diagram names are used. The number of used small names is between two given numbers $u_0\le u_1$; at most $23$ used names have $f_4=0$; at most $25$ have $f_1\le3$; and the number of used names with $f_4=0$ plus the number of those with $f_1\le3$ is at least a given number $W$.
\end{enumerate}
The names with $f_4=0$ are those of $Y_-$ and the names with $f_1\le3$ those of $Y_+$. So (T9) holds if $u_0\le u\le u_1$ and $w(Y)\ge W$, by the bounds above. Indeed $Y=Y_-\cup Y_+$ gives $|Y|=w(Y)-u\ge43-20=23$. In fact $w(Y)>u+26$ gives $|Y|\ge27$. Thus we may use the weaker count $20$. The four names after $y$ do not enter the counts. Hence a counterexample satisfies the formula with
\[
(u_0,u_1,W)=(0,16,43),\ (17,17,44),\ (18,18,45)\ \text{or}\ (19,19,46)
\]
if $u\le16$ or $u=17,18,19$. We consider the pieces of these four formulas below. Each uncut formula has about $148{,}500$ variables and $12.57$ million clauses.

\smallskip\noindent\textbf{The case $u=20$.} Here $w(Y)\ge47$. If $y$ ends no five-chain of $Y$, then $w(Y)\le23+22=45$ by the bounds above. Otherwise the formula with $(u_0,u_1,W)=(20,20,47)$ and one more group of clauses holds: no small name is the last used name. The solver found this formula unsatisfiable twice. Both certificates were replayed.

\smallskip\noindent\textbf{The cut.} The first four formulas were not refuted whole. Each was cut into pieces, and a piece is the formula together with some unit clauses ``$d$ is used'' or ``$d$ is not used'' for small names $d$. By (T4) the names $0000$ and $1000$ are used. Fix an order of the other $18$ small names. If at most $u_1$ small names are used, at least $k=20-u_1$ of the $18$ are not used. Let $m_1,\dots,m_k$ be the first $k$ unused ones in the fixed order. The piece for $(m_1,\dots,m_k)$ says: $m_1,\dots,m_k$ are not used, and every other small name before $m_k$ is used. For $u_0=u_1$ it also says that all small names after $m_k$ are used. \emph{Every choice of used small names satisfying (T4) and the bounds on their number in (T9) satisfies the unit clauses of exactly one piece}, namely the one for its first $k$ unused names. The numbers of pieces are
\[
\binom{18}{4}=3{,}060,\qquad\binom{18}{3}=816,\qquad\binom{18}{2}=153,\qquad\binom{18}{1}=18,
\]
together $4{,}047$. Order the $18$ names by increasing sum of digits, breaking ties in lexicographic order. Use this order for weights $44$, $45$ and $46$ and its reverse for $43$.

For $2{,}931$ pieces of weight $43$ the ledger has a line with just the prescribed units. For each of the other $129$ take the next two undecided small names. The four choices of their use give four parts. Repeat on a part as needed. A piece or part is closed if it has a refutation of its own or all four parts are closed. This covers all $4{,}047$ pieces. Together with the case $u=20$ this proves Proposition~\ref{ft:oneside}.

\subsection{The first family: two sides}\label{ft:sectwo}
We prove Proposition~\ref{ft:twosides}. Suppose that $S$ admits a partition into $U'$ and $Z'$ as in the proposition. The $17$ points of $U'$ end no five-chain of $S$ and the $17$ points of $Z'$ begin none. The side is part of the name. A point of $U'$ is named by its diagram $\delta_S(v)$, which is small. A point of $Z'$ is named by its diagram in $\rev S$, which is small as well. So there are $20+20$ names, and by Lemma~\ref{ft:diagrams}(i) different points have different names. The program \key{uz} also uses the ranks $O,W$. It has variables for four-chains and for pairs of ends, but no separate variables for five-chains. Its clauses are:
\begin{enumerate}
\item[(U1)] The used names are linearly ordered. Nothing comes before the name with the empty diagram on the first side and nothing after the one on the second side. For two names on the same side use the order test of Section~\ref{ft:secone} in $S$ on the first side and in $\rev S$ on the second. The program does not shorten the rank intervals by this test.
\item[(U2)] All four rank tests are monotone in $k$ on every edge. At a point of $U'$ the pair $(D,I)$ of each incoming edge lies in its diagram and that of each outgoing edge lies outside it. Each maximal pair has a witness as in (T3). The other point may be on either side in all these tests. At a point of $Z'$ use $\rev S$ and $(W,O)$ instead. An edge that ends at a point of $U'$ has $I,D\le3$, and an edge that begins at a point of $Z'$ has $O,W\le3$.
\item[(U3)] For $x<y<z$ with $[x,y,z]=+$: $I(y,z)\ge I(x,y)+1$, $O(x,y)\ge O(y,z)+1$ and $I(x,y)+O(y,z)\le4$, and the same for caps. For the last inequality, join the two cups at $y$. The result is a cup by (S1), so it has at most four edges. The same holds for caps.
\item[(U4)] Two consecutive turns of the same sign force the variable for a four-chain. It requires rank at least $3$ on the last edge. One more turn of that sign is forbidden if the new last point lies in $U'$. Otherwise the new chain directly forces a value for the variable for its ends. As in (T7), a cup and a cap with $4$ and $5$ points in either order force opposite values.
\item[(U5)] Exactly $17$ names of each side are used. The program also requires at least $34$ in all.
\end{enumerate}
The four-sign rule and the other inequalities of \eqref{grow} are not written. This makes the formula weaker. It has $86{,}030$ variables and $3{,}029{,}142$ clauses.

\smallskip\noindent\textbf{The cut.} Exactly $3$ of the $20$ names of the first side are not used. A piece fixes these three, so it has $20$ unit clauses. There are $\binom{20}{3}=1{,}140$ choices. The exchange of all signs maps $S$ to an order of the same kind, keeps $U'$ and $Z'$, and transposes every diagram by exchanging the two coordinates. So it is enough to refute one piece of each pair of choices that are transposes of each other. The fixed diagrams are $0000,1000,2100,2200,3110,3210,3320,3330$. The others form six pairs. A fixed choice consists of three fixed diagrams or one fixed diagram and one pair. This gives $\binom83+8\cdot6=104$ fixed choices and $(1{,}140+104)/2=622$ pieces. The solver found all $622$ unsatisfiable. This proves Proposition~\ref{ft:twosides}.

\subsection{What is proved in Lean, and what has to be trusted}\label{ft:lean}
The following is a theorem in Lean~4 with Mathlib, for every linear order with a relation on triples that satisfies (S1):
\begin{quote}
If the $4{,}682$ formulas that Lean defines for the groups of Table~\ref{ft:groups} are unsatisfiable, then every finite set without a six-cup, without a six-cap, and without a cup and a cap with the same two ends and more than $8$ points, the ends counted twice, has at most $42$ points.
\end{quote}
Its name is \key{keptBound\_42\_of\_runs}. The reported axioms are \key{propext}, \key{Classical.choice} and \key{Quot.sound}. The proof includes Section~\ref{ft:hand} and deduces Lemma~\ref{ft:tails} from its twelve formulas. For each proposition it constructs an assignment to the corresponding formula from a counterexample. It proves that the pieces cover all cases, including both orders of the small names. This proves the reduction to the formulas in Lean. The public folder contains the $18$ Lean files that this theorem needs in addition to the public repository \href{https://github.com/macklpgr/convex-heptagon-lean}{\key{convex-heptagon-lean}}, and says how to build them. The bound $b+18$ of this paper is not proved in Lean.

\smallskip\noindent\emph{Lean does not prove that the formulas are unsatisfiable.} CaDiCaL \cite{Cad} found the refutations, in some cases after further cuts. A separate program replayed the certificates. The version was \key{3.1.1} wherever it was recorded. For some of the machines there is no record. The Lean text uses Lean 4.37.1 and Mathlib v4.37.1. A reader has to trust the following.
\begin{enumerate}
\item The kernel of Lean and the definitions of Mathlib. The hypotheses in Lean must agree with Section~\ref{basic}.
\item The replay program \key{es7.py}, used for all replays of the first run. It was read by AI systems and is not proved correct. With the checks below we need not trust the solver or the generators.
\item That the replays took place as the ledger says. A program of Wilhelm Klopp's systems, the \emph{judge}, checked the records of the runs. It did not replay the certificates a second time.
\item The comparison with Lean. For every base formula a program compared clauses by variable names and found no clause missing in Lean. The formulas in Lean contain the clauses of the files and further ones. So a refutation of the files is enough. The lists of unit clauses for the original pieces were compared separately and agreed. For runs on fewer clauses the judge checked inclusion in the base and recomputed the hashes with the units added. At each further cut all four cases must be covered.
\item The judge and the comparison programs themselves. They are not in the public folder.
\end{enumerate}
The judge reported all $4{,}047$ pieces closed, with none missing, refused or satisfiable. The other checks accounted for the $622$ pieces, both runs for $u=20$ and the twelve formulas of Lemma~\ref{ft:tails}. For these $635$ formulas, with $636$ runs, a second program, which is not in the public folder either, took the files as published or wrote them again and found the hash of every one in the records of the replays. In a further check, with the formulas written again, $75$ records of an early run were not accepted, because the auxiliary files of that run had not been kept. Each of these pieces was closed a second time, so the cover does not depend on the $75$ records.

\smallskip\noindent\textbf{What is not checked.}
\begin{itemize}
\item The certificates of the first run were replayed with one program only, and there was no complete second replay of them. They are not stored in the public folder. The later runs by other authors have certificates of their own. Most of these were replayed with the same program, and a part of them also or only with a program of the author in C++.
\item The runs by AI systems of other authors together cover all cases of the two families, but no single author covered all of them. Some cases were checked again only with the original clauses (Appendix~\ref{ft:outside}). So no second encoding covers the two largest groups, $3{,}060+816$ pieces, in full.
\item The Lean text has not been read by a person, and the statement above has not been compared with Section~\ref{basic} by a person. An AI system of Mack Grenfell compared the definitions in the statement of the theorem with (S1) to (S3) and with the definition of a six-cup, and found them equivalent.
\item \emph{No human has checked this}: not the argument, not the programs, not the Lean statements, and not the runs.
\end{itemize}

\section{Remarks on the proof}\label{remarks}

\subsection*{Which six-cups a transversal meets}
It is easy to confuse the family of all six-cups with the family $\cJ_Q$ of those with positive labels. We collect what is proved.
\begin{itemize}
\item The bound $10$ in Proposition~\ref{ten} is for $\cJ_Q$ alone. The points of $Z_Q$ are not needed. If such a transversal is joined with the set $Z_Q$ of at most eight points, all six-cups of $Q$ are met.
\item The set $S$ in Lemma~\ref{release} meets all members of $\cJ_Q$ without the help of the points of $Z_Q$. The sets $S^+$ in Corollary~\ref{witness} and Section~\ref{pivot}, and the sets that we get from them by cleaning up, meet all six-cups of $Q$. After cleaning up the point $\rho$ is missing, and the rest need not meet $\cJ_Q$ without the low points.
\item In Lemma~\ref{compulsory} seven of the eight points of $Z_Q$ are enough together with \emph{any} transversal of $\cJ_Q$. In Lemma~\ref{shape}(iii) such seven points are found.
\item In Section~\ref{right} the bound $10$ for $\cJ'$ is for the members of $F$ whose labels are positive in the order $M$. With the six points of $\cR$ all members of $F$ are met, and with $A$ all six-cups of $Y$.
\end{itemize}

\subsection*{Where there is no slack}
Two bounds are used in orders that need not come from points: $17\le\tau(Q)$ from \eqref{seventeen}, that is, from the bound $b$, and $\tau(F)\le N(F)+1$ from Theorem~\ref{family}. Table~\ref{slack} lists the main places where the count has no slack. In these places the step fails if one of the bounds used there is worse by $1$.

\begin{table}[!ht]
\centering\small
\begin{tabular}{@{}p{.33\textwidth}p{.39\textwidth}l@{}}
\toprule
place & count & uses\\
\midrule
all views, \eqref{seventeen} & $(b+17)-b=17$ & $b$\\
Proposition~\ref{terminates} & $6-3=3$ and $5-3=2$ paths & formulas 5, 6\\
Proposition~\ref{chordseven} & $l+r=6$, one more hit on a closed side & formulas 1--3, 8--12\\
Lemma~\ref{obstructed}(ii) & seven starts against six labels & cost $\ge7$\\
Proposition~\ref{ten} & cost $11,10,9,8,7$ before the five payments & formulas 15--107\\
Lemma~\ref{fivecases} & $5+5=10$ of $12$ labels & $N+1$\\
Lemma~\ref{sevenlow} & $10+7=17$ & both\\
Proposition~\ref{fourlong} & $m+(4-m)+2+10=16$ & both\\
Lemma~\ref{present} & $10-(15-m)=m-5$, $10+8-2=16$, $1+9=10$ & both\\
Lemma~\ref{fullypaid} & $10+7=17$ & both\\
Lemma~\ref{release} & $t+(k-2)+(2+s)=10$ for $s=10-t-k$ & Prop.~\ref{ten}\\
Corollary~\ref{witness} & $10+8-1=17$, with two witnesses $16$ & both\\
Lemma~\ref{allpaid}(iii) & $17-10=7$ & $b$, chord\\
Theorem~\ref{cycle}, one deficient view & $10$ points without five-cup and four-cap & both\\
Proposition~\ref{lsecond} & $17-3+1+2=17$, $17-1=16$ & both\\
Lemma~\ref{compulsory} & $10+7=17$, $17-4-6=7$ & both\\
Corollary~\ref{bothfourth} & $10+6=16=17-1$ & both\\
Lemma~\ref{movedfacts}(v) & $16-4-5=7$ & both\\
Proposition~\ref{fourmoved} & cost $10,9,8,7$, then $4+5=9$ of $11$ labels & formulas 112--197\\
\bottomrule
\end{tabular}
\medskip
\caption{Places where the count has no slack.}\label{slack}
\end{table}
Other places have some slack. For example, $\tau(F)-1\ge10>6$ in Lemmas~\ref{leftside} and~\ref{rightside}, and the cost in the definition of the two types in Section~\ref{pivot} is at least $9$, where $7$ is needed.

\subsection*{The size of \texorpdfstring{$b$}{b}}
The assumption $b\ge28$ is used only through $n=b+17\ge45$. The largest number of points is needed in Proposition~\ref{closedside}, whose formula for $l=2$ has names for the $42$ places on the paths and for three further points. In the second encoding of Section~\ref{encodings} this formula is satisfiable without the three points. The other places need less: in Lemma~\ref{sevenlow}(ii) we need $n-11\ge22$, for the comparison of the first eighteen points at two ends of a view $n\ge36$, and for disjoint fronts $n\ge22$. So $b=28$ is the smallest value for which the proof works as it stands. For $b=42$ we have $n=59$.

\subsection*{How the proof was checked}
AI systems have read the arguments step by step. An earlier version of the first part, $\ES(7)\le b+18$, was read by two systems of different developers, both run by Wilhelm Klopp, each without knowledge of the other. They found four gaps, all in the treatment of type R: the case in which $p$ is the third point, the proof of Lemma~\ref{nolateu}, the transfer of Proposition~\ref{fivepayments} to the moved order, and the reasons for the additional signs in the formulas $131$ to $139$. The gaps were repaired, and both systems read the new version in full. They stated that the argument holds if the $197$ formulas are unsatisfiable. One further system read the places that were changed after that. For this text all steps were derived again. Some arguments are different from the version that was read: the assumption (ii) of Proposition~\ref{fivepayments} takes the place of a special choice of additional names in the order $M$, and Lemma~\ref{tenmoved} is proved for all cases at once. After that two systems of different developers that had no part in writing it, both run by Wilhelm Klopp, read the text of that time in full, each without knowledge of the other. They found no gap in the first part. Four sentences in Section~\ref{further} stated a sign condition that was too strong, and some reasons were too short. These places were corrected, and no formula was affected.

AI systems of Mack Grenfell wrote all $197$ formulas again with the programs, solved them and replayed the certificates with two replay programs. AI systems of Wilhelm Klopp wrote them with the same programs, solved all of them in runs of their own and replayed the certificates, $111$ of them also on a second machine. The hash values agree. Both used the same programs for writing the formulas. So this is a check of the refutations and not of the clauses.

The deduction of $b+18$ has not been formalized. The deduction of the bound $42$ from its formulas has (Section~\ref{ft:lean}). \emph{No person has checked either.}

\subsection*{Data}
The public folder \href{https://github.com/macklpgr/convex-heptagon-60}{\key{convex-heptagon-60}} contains the following.
\begin{itemize}
\item In \key{check}: the programs that write the formulas of Section~\ref{formulas} under the names used here, a table of the $197$ formulas with their sizes and hash values, a table of three satisfiable control formulas, and the program \key{replay.py}. It writes and solves the formulas, replays the certificates with \key{es7.py}, and tests the solutions of the control formulas.
\item In \key{check/bound42}: the programs \key{term44}, \key{uz} and \key{own}, those for the eleven older formulas, the ledger \key{pieces.tsv}, the table \key{uncut.tsv} of the uncut formulas with their hash values, and the program \key{replay42.py}, which does the same for each piece and checks that the pieces cover all cases.
\item In \key{check/bound42/outside}: two tables of the runs by other authors, one for each family, and two programs that check what the runs of the second family cover.
\item In \key{check/bound42/second}: programs of James Robert Brisbourne, Dave Askey, Josh McStay and Mack Grenfell for the bound $42$, and the one of James Robert Brisbourne for $54$ pairs of lists in Section~\ref{encodings}.
\item In \key{lean}: the Lean files for the bound $42$ (Section~\ref{ft:lean}).
\end{itemize}
The folder does not contain the certificates, the other encodings of Section~\ref{encodings}, the program of Leo Ubbiali, the judge and the comparison programs of Section~\ref{ft:lean}, or the $168$ formulas of \cite{I}.

\section*{Contributions and use of AI}
The mathematics and the text were produced by AI systems run by the authors. AI systems found the proof and carried out the readings, encodings and replays that are described above. No person has checked the proof, and the paper has not been peer reviewed.

\begin{itemize}
\item \emph{Mack Grenfell}: GPT-6 Codex, with critiques and ideas from Claude Fable and Gemini~4 Neon, found the proof of $\ES(7)\le b+18$ and produced the $197$ formulas and the programs used here. The formulas $1$ to $13$ and $108$ to $111$ are from \cite{K}, and formula $14$ is from \cite{J}. Claude Opus~5.6 wrote this text and derived the steps again. Checks of the cover and of the files for the bound $42$, another encoding of weight $45$, the runs for $56$ pieces of the first family, and runs for $\piecesMack$ positions of the weights $43$ and $44$, some of them with the programs of James Robert Brisbourne.
\item \emph{Wilhelm Klopp} (Claude Opus~5.6 and other systems): the bound $42$ of Section~\ref{bound42}, with its two families of formulas, the formula for $25$, the cut into pieces, the runs and their replay, the Lean proof that reduces the bound to the formulas, and the first version of that section. Readings of the proof of $b+18$, the replay of all $197$ formulas with their own solver runs, and independent encodings of the formulas $1$ to $3$ and $14$ and of all $141$ pairs of lists. For their encoding of the formulas $1$ to $3$ they proved the reduction in Lean.
\item \emph{James Robert Brisbourne} (Claude Opus~5.6): independent encodings of the formulas $1$ to $13$, a second encoding of the $18$ pieces of weight $46$ and of $\piecesJames$ positions of the weights $43$, $44$ and $45$ for the bound $42$, an encoding for $54$ of the pairs of lists in Section~\ref{formulas}, and a reading of Section~\ref{ft:hand}.
\item \emph{Dave Askey} (GPT-6 Codex and Claude Fable): a reading of Section~\ref{ft:hand}, and a second program for the files for the bound $42$, runs for $\piecesDave$ positions of its second family, and an encoding of the first family, with the runs for $566$ of its $622$ pieces.
\item \emph{Leo Ubbiali} (Claude Opus~5.5 and~5.6): an independent encoding of the formulas $108$ to $111$, and an encoding of the second family for the bound $42$, with $\piecesLeo$ positions finished.
\item \emph{Josh McStay} (Claude Opus~5 and~5.6): another encoding for the bound $42$, with $\piecesJosh$ positions finished, and an independent encoding of the four last cases in an earlier version of the argument, which is not in this paper.
\item \emph{Johann Klopp} (Claude Opus~5.6): the bound of six points on one side in Proposition~\ref{oneside}, with the first formula for it.
\item \emph{Lorenz K\"obis} and \emph{Lukas Koebis}: the joint work of 24 and 25 December 2026 from which \cite{G}, \cite{H}, \cite{I}, \cite{J}, \cite{K} and this paper came. Their parts are described in \cite{G}.
\end{itemize}

The authors are grateful to Carlos Rey Gonz\'alez and Ali Uyar, whose public work the bounds $44$ and $42$ depend on, and to Michael Schroeder, who first proved the bound $25$ for points in the plane. The formulas T24 and Y12 are Uyar's. The reduction for the bound $22$ is Rey Gonz\'alez's. It uses Y12 and nine formulas of Uyar's family S with one fewer point.

\appendix
\section{The formulas behind the bound \texorpdfstring{$42$}{42}}\label{ft:app}

This appendix lists the formulas of Section~\ref{bound42}, says how one piece can be done again, and names the checks by other authors that are finished. \emph{No human has checked any of it.}

\subsection{The groups}
Table~\ref{ft:groups} lists the groups of the $4{,}682$ formulas, with the sizes of the uncut files. Lean has its own definition of the formulas, and programs compared the two (Section~\ref{ft:lean}). A \emph{piece} is an uncut formula with unit clauses added. The program \key{term44} is called with the parameters \key{4 4 7 20 OUT CUP SIG2 NOBOTH W $W$ U $u_0$ $u_1$ RC 23 RA 25}, and for $u=20$ with \key{YP} in addition. The program \key{uz} is called with \key{17 17 OUT SIG0 TOT 34 EXACT}. For \key{c26} we use \key{own 3 4 7 26 OUT SIG0}.

\begin{table}[!ht]
\centering\footnotesize
\begin{tabular}{@{}l@{\ \ }l@{\ \ }r@{\ \ }r@{\ \ }r@{\ \ }l@{}}
\toprule
group & program, $(u_0,u_1,W)$ & formulas & variables & clauses & used for\\
\midrule
first family & \key{uz}, $17+17$ & $622$ & $86{,}030$ & $3{,}029{,}142$ & Prop.~\ref{ft:twosides}\\
weight $43$ & \key{term44}, $(0,16,43)$ & $3{,}060$ & $148{,}496$ & $12{,}572{,}845$ & Prop.~\ref{ft:oneside}\\
weight $44$ & \key{term44}, $(17,17,44)$ & $816$ & $148{,}513$ & $12{,}572{,}893$ & Prop.~\ref{ft:oneside}\\
weight $45$ & \key{term44}, $(18,18,45)$ & $153$ & $148{,}453$ & $12{,}572{,}775$ & Prop.~\ref{ft:oneside}\\
weight $46$ & \key{term44}, $(19,19,46)$ & $18$ & $148{,}390$ & $12{,}572{,}651$ & Prop.~\ref{ft:oneside}\\
weight $47$ & \key{term44}, $(20,20,47)$ & $1$ & $148{,}114$ & $12{,}572{,}141$ & Prop.~\ref{ft:oneside}\\
the bound $25$ & \key{c26} & $1$ & $28{,}812$ & $332{,}944$ & Lemma~\ref{ft:tails}(ii)\\
T24 & \cite{U} & $1$ & $89{,}233$ & $2{,}491{,}155$ & Lemma~\ref{ft:tails}(i)\\
the bound $22$ & \cite[Lemma~4.1]{RG} & $10$ & & & Lemma~\ref{ft:tails}(iii)\\
\midrule
sum & & $4{,}682$ & & &\\
\bottomrule
\end{tabular}
\medskip
\caption{The formulas behind the bound $42$. The rows ``weight $W$'' are the second family; in the row for weight $47$ the point $y$ ends a five-chain of $Y$. Each of the five uncut formulas of the second family has about $466$ MB.}\label{ft:groups}
\end{table}

Table~\ref{ft:replay} counts runs. The ledger in the public folder has a line for each of them, except for the second run for weight $47$. We omit T24 and the ten formulas for $22$. Their hashes are in the table \key{uncut.tsv} of the folder. The ten are \key{S23\_3} to \key{S23\_11} and \key{Y0\_12}.

\begin{table}[!ht]
\centering\footnotesize
\begin{tabular}{@{}l@{\ \ }r@{\ \ }r@{\ \ }l@{}}
\toprule
group & runs & derived clauses & SHA-256 of the uncut formula\\
\midrule
first family & $622$ & $958{,}339{,}251$ & \hash{0c35e89cad0a3844780294570486ed58802835d289bd4bbab53c99c04b1035b6}\\
weight $43$ & $4{,}243$ & $7{,}321{,}276{,}938$ & \hash{207a9db2956c618b87982666f9933a4e6b9f868773174a77e2c7794deee00361}\\
weight $44$ & $816$ & $1{,}394{,}948{,}785$ & \hash{6ec4c874e2aa3787fa7d541d6732d394b4f9994c94a90cf4e4c2da7a592f3efb}\\
weight $45$ & $153$ & $147{,}605{,}956$ & \hash{31d995505aecc2b6082b2e3cd97e7b94b50888bc26014a2119318916dee0af7f}\\
weight $46$ & $18$ & $103{,}629{,}675$ & \hash{becf0c186b113cf402422d2680e343abd6071e2e22e5b5615b3ce8f8b59f034b}\\
weight $47$ & $2$ & $22{,}832{,}466$ & \hash{90c813ce869c1e31d0bd8d277de13322c07958c67a553c03cc29369b822a6341}\\
the bound $25$ & $1$ & $1{,}090{,}060$ & \hash{77e826e3240050a4f86dbe268b659115ac140ae087118213d52452409c2910a4}\\
\bottomrule
\end{tabular}
\medskip
\caption{Replays. The two runs for weight $47$ have $11{,}194{,}472$ and $11{,}637{,}994$ derived clauses.}\label{ft:replay}
\end{table}

For weight $43$ there are $2{,}931$ lines for original pieces in the chosen order, $1{,}247$ for parts and $65$ for the earlier order. This gives $4{,}243$ lines. For the cover we omit the $65$ and stop whenever a piece or part has a line of its own. Of the $129$ original pieces without such a line, $69$ need one level of cuts, $36$ need two and $24$ need three. We use $867$ lines for their parts. Other lines go down to level seven.

The $129$ pieces, $83$ parts at level one and $34$ at level two are split again in this cover, so it has $129+3\cdot(129+83+34)=867$ parts. The program \key{replay42.py} in the public folder uses the parts of seven further pieces, which were also refuted whole. Its cover has $2{,}924$ pieces and $934$ parts, that is, $3{,}858$ formulas. Seven of these pieces are lines for the earlier order. They fix all $18$ names, so they are the same in both orders. The two covers must not be mixed.

\subsection{How to do one piece again}
\begin{enumerate}
\item Write the uncut formula with \key{term44} or \key{uz} and the parameters above. This takes seconds. Compare its SHA-256 with Table~\ref{ft:replay}.
\item Add the unit clauses of the piece from the ledger, one per line. For a piece closed in parts start afresh with the uncut formula and the full list of units of each part. The first line is \key{p cnf V C} with single spaces, where $V$ is copied and $C$ is the new number of clauses. A unit clause is the number, a space and \key{0}. With this the SHA-256 is that of the ledger.
\item Solve the formula with any solver that writes a certificate, and replay the certificate with a checker of your own.
\end{enumerate}
A solution of the whole piece would contradict the claimed refutation. A solution of just a part of its clauses need not do so. Most pieces were solved on a part of the clauses of the uncut formula together with the unit clauses. So the hash of the solved formula in the ledger is in general not the hash of the formula of step~2. A refutation of a part refutes the whole. After the runs the two programs were compiled again from their printed sources, by the AI system that had run them, and the hash values of the uncut formulas of the first five rows of Table~\ref{ft:replay} agree.

\subsection{The ledger}
The ledger is the table \key{pieces.tsv} in the public folder. It has $5{,}853$ lines for the two families and for weight $47$, and one line for \key{c26}. Each line has the group, the unused names, a mark that says whether \key{replay42.py} needs it for the cover, the unit clauses, the SHA-256 of the whole formula, that is, of the uncut formula with these unit clauses, the first eight digits of the hash of the formula that was solved, and the number of derived clauses in the run of Wilhelm Klopp's systems. Most of these runs used only a part of the clauses. The program \key{replay42.py} checks that the lines cover all cases, and it writes, solves and replays any single line.

\subsection{Checks by other authors}\label{ft:outside}
All of these are the work of AI systems. We state only what is finished. The certificates were not exchanged. So every number of steps is a statement of the system that made the run. The same holds for the comparisons and tests for which the folder has no table.
\begin{itemize}
\item \emph{The argument by hand.} AI systems of Mack Grenfell, James Robert Brisbourne and Dave Askey read Section~\ref{ft:hand} in its first form and found no false step. At least two of them also recomputed the numbers of pieces $3{,}060$, $816$, $153$ and $18$.
\item \emph{The cuts.} An AI system of Mack Grenfell computed the cover again from the unit clauses of the ledger. The $622$ pieces of the first family cover all $1{,}140$ choices of three unused names. The lines of weight $43$ cover each of the $261{,}156$ sets of used small names with $0000$, $1000$ and at least four unused names. For the weights $44$, $45$ and $46$ every set is covered exactly once. This is a check of the cover only.
\item \emph{The files.} An AI system of Mack Grenfell wrote a second program for the uncut formulas of the weights $43$ to $46$, with the same order of the variables. The hash values of the four uncut formulas agree with Table~\ref{ft:replay}. The two programs also give the same hash values for the $5{,}230$ formulas that consist of an uncut formula and the unit clauses of a line of the ledger for these weights. (The comparison is about the column \key{sha256} of the ledger, not about \key{solved}.) An AI system of Dave Askey, after reading \key{term44}, wrote another program with the same order of variables. It gives the same hash values for the uncut formulas of the weights $43$ and $44$ and for a sample of $354$ formulas. These checks compare the input. They are not replays.
\item \emph{Weight $46$ in a second encoding}, by an AI system of James Robert Brisbourne. The system had read \key{term44} and then wrote a program of its own. The names are the same diagrams, and many clauses state the same conditions. All $18$ pieces are unsatisfiable, and the certificates, with $129{,}086{,}924$ steps, were replayed. One of these pieces is satisfiable with weight $43$ in place of $46$.
\item \emph{All pieces of the weights $43$ to $46$.} AI systems of five other authors made runs of their own and replayed the certificates. Together the refuted formulas cover all cases of the $4{,}047$ pieces. Some cases need several formulas, the parts of a further split. Most of weight $45$ rests on the joint argument below. None of these runs is a run of Wilhelm Klopp's systems.

The table \key{outside.tsv} in the public folder has $\runsAll$ lines, one for each run, with the names, the author, the encoding, the hash and the number of steps. The sum of the steps is $\stepsAll$. Some formulas occur more than once. For $\runsShort$ lines we have only the first $16$ digits of the hash. For two lines by Leo Ubbiali we have no hash and no number of steps, and other lines cover their cases too.

The shares are as follows. A \emph{position} is given by the unused names of a piece. It counts for an author if the runs of this author cover it completely, in one of the two cuts described below. Several authors can have the same position. One position of weight $43$ is covered only by the runs of two authors together. The numbers of steps also contain unfinished positions.
\begin{itemize}
\item James Robert Brisbourne: $\piecesJames$ positions of the weights $43$ to $45$, in the second encoding above, with $\stepsJames$ steps.
\item Mack Grenfell: $\piecesMack$ positions of the weights $43$ and $44$, with $\stepsMack$ steps. The formulas are those of Table~\ref{ft:groups} or a part of their clauses, with the same unit clauses, except for $\runsBorrowed$ formulas of weight $43$. Those were written with the programs of James Robert Brisbourne and run on the machine of Mack Grenfell. They belong to the second encoding above and are not another one, and they are not counted as runs of James Robert Brisbourne.
\item Dave Askey: $\piecesDave$ positions, with $\stepsDave$ steps. Most of the formulas are those of Table~\ref{ft:groups} or a part of their clauses. For $24$ positions of weight $44$ and $3$ of weight $45$ the encoding is a new one.
\item Leo Ubbiali: $\piecesLeo$ positions in an encoding that was written from the text of the argument, without the source of \key{term44}.
\item Josh McStay: $\piecesJosh$ positions in an encoding of its own. The system had seen the source of \key{term44}.
\end{itemize}
So some cases were refuted again only with the original clauses, and others in a new encoding.
\item \emph{Two ways to cut the weight $43$.} More than four names can be unused in weight $43$, but a piece names only four. Our pieces name the first four unused ones in the fixed order of Section~\ref{ft:secone}, which begins with the largest names. In some of the other runs the four smallest unused names were taken. Each way covers all cases, but the same four names mean different cases in the two ways. The table says for each formula which names are open before a further split: in weight $43$ the smaller ones for $\cutlargest$ formulas, the larger ones for $\cutsmallest$ and none for $\cutfixed$. Two programs in the folder, written separately, go through all $261{,}156$ sets of unused names. For each set they check that the refuted formulas cover it. They also count the pieces with an uncovered set.
\item \emph{Tests on sets of points} for the encoding of James Robert Brisbourne: $1{,}346$ subsets of real point sets were tested with its present form, without the counts, and none violated a clause. With one sign changed, $1{,}284$ of them were rejected. The counts and the bounds $23$ and $25$ are not tested in this way.
\item \emph{Weight $45$ in a different encoding}, by an AI system of Mack Grenfell, with $27$ points. In weight $45$ we have $|Y|=w(Y)-18\ge27$. Keep $27$ points of $Y$, among them $y$, the first two points and all $18$ small ones, and the four points after $y$. A small point stays small, and no point ends five-chains of both signs. The diagrams can change, and more points can become small. The $153$ formulas exclude every such set with at least $18$ small points. So they count only together, and they do not belong to single pieces. All $153$ are unsatisfiable, and the certificates, with $19{,}054{,}520$ steps, were replayed by two programs. A control with $23$ points and weight $43$ is satisfiable. This encoding uses the bounds of Lemma~\ref{ft:tails}(i) and~(ii) too. The program and the argument are in \key{second/grenfell} in the folder.
\item \emph{The first family.} An AI system of Dave Askey wrote its own formula for Proposition~\ref{ft:twosides}, after it had read \key{uz}. It has $554{,}589$ variables and $8{,}637{,}929$ clauses. It solved $566$ of the $622$ pieces and replayed the certificates, with $1{,}039{,}971{,}544$ steps. An AI system of Mack Grenfell did this for the other $56$ pieces, with a program of its own that writes the formula of Table~\ref{ft:groups}. All $622$ are unsatisfiable. A program compared the two lists and found every piece exactly once. They are the table \key{first.tsv} in the public folder.
\item \emph{Two single formulas.} Weight $47$ and \key{c26} were written, solved and replayed again by an AI system of Mack Grenfell, with the programs above. The hash values agree with Table~\ref{ft:replay}.
\end{itemize}

\end{document}